\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\providecommand{\fint}{\mathop{\rlap{\,-\,}\int}}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}

\usepackage{calc}
\newlength{\BCtabcolsep}
\usepackage{newunicodechar}
\usepackage{listings}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\textcopyright\ Copyright 2026 Lars Warren Ericson}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\definecolor{keywordcolor}{rgb}{0.7, 0.1, 0.1}
\definecolor{tacticcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{commentcolor}{rgb}{0.4, 0.4, 0.4}
\definecolor{symbolcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{sortcolor}{rgb}{0.1, 0.5, 0.1}
\definecolor{attributecolor}{rgb}{0.7, 0.1, 0.1}

\lstdefinelanguage{lean} {
mathescape=false,
texcl=false,
morekeywords=[1]{
import, prelude, protected, private, noncomputable, definition, meta, renaming,
hiding, parameter, parameters, begin, constant, constants,
lemma, variable, variables, theory,
print, theorem, example,
open, as, export, override, axiom, axioms, inductive, with,
structure, record, universe, universes,
alias, help, precedence, reserve, declare_trace, add_key_equivalence,
match, infix, infixl, infixr, notation, postfix, prefix, instance,
eval, reduce, check, end, this,
using, using_well_founded, namespace, section,
attribute, local, set_option, extends, include, omit, class,
raw, replacing,
calc, have, show, suffices, by, in, at, let, forall, Pi, fun,
exists, if, dif, then, else, assume, obtain, from, register_simp_ext, unless, break, continue,
mutual, do, def, run_cmd, const,
partial, mut, where, macro, syntax, deriving,
return, try, catch, for, macro_rules, declare_syntax_cat, abbrev},
morekeywords=[2]{Sort, Type, Prop},
morekeywords=[3]{
assumption,
apply, intro, intros, allGoals,
generalize, clear, revert, done, exact,
refine, repeat, cases, rewrite, rw,
simp, simp_all, contradiction,
constructor, injection,
induction,
},
literate=
{α}{{\ensuremath{\mathrm{\alpha}}}}1
{β}{{\ensuremath{\mathrm{\beta}}}}1
{γ}{{\ensuremath{\mathrm{\gamma}}}}1
{δ}{{\ensuremath{\mathrm{\delta}}}}1
{ε}{{\ensuremath{\mathrm{\varepsilon}}}}1
{ζ}{{\ensuremath{\mathrm{\zeta}}}}1
{η}{{\ensuremath{\mathrm{\eta}}}}1
{θ}{{\ensuremath{\mathrm{\theta}}}}1
{ι}{{\ensuremath{\mathrm{\iota}}}}1
{κ}{{\ensuremath{\mathrm{\kappa}}}}1
{μ}{{\ensuremath{\mathrm{\mu}}}}1
{ν}{{\ensuremath{\mathrm{\nu}}}}1
{ξ}{{\ensuremath{\mathrm{\xi}}}}1
{π}{{\ensuremath{\mathrm{\mathnormal{\pi}}}}}1
{ρ}{{\ensuremath{\mathrm{\rho}}}}1
{σ}{{\ensuremath{\mathrm{\sigma}}}}1
{τ}{{\ensuremath{\mathrm{\tau}}}}1
{φ}{{\ensuremath{\mathrm{\varphi}}}}1
{χ}{{\ensuremath{\mathrm{\chi}}}}1
{ψ}{{\ensuremath{\mathrm{\psi}}}}1
{ω}{{\ensuremath{\mathrm{\omega}}}}1
{Γ}{{\ensuremath{\mathrm{\Gamma}}}}1
{Δ}{{\ensuremath{\mathrm{\Delta}}}}1
{Θ}{{\ensuremath{\mathrm{\Theta}}}}1
{Λ}{{\ensuremath{\mathrm{\Lambda}}}}1
{Σ}{{\ensuremath{\mathrm{\Sigma}}}}1
{Φ}{{\ensuremath{\mathrm{\Phi}}}}1
{Ξ}{{\ensuremath{\mathrm{\Xi}}}}1
{Ψ}{{\ensuremath{\mathrm{\Psi}}}}1
{Ω}{{\ensuremath{\mathrm{\Omega}}}}1
{ℵ}{{\ensuremath{\aleph}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{≠}{{\ensuremath{\neq}}}1
{≈}{{\ensuremath{\approx}}}1
{≡}{{\ensuremath{\equiv}}}1
{≃}{{\ensuremath{\simeq}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{∂}{{\ensuremath{\partial}}}1
{∆}{{\ensuremath{\triangle}}}1 
{∫}{{\ensuremath{\int}}}1
{∑}{{\ensuremath{\mathrm{\Sigma}}}}1
{Π}{{\ensuremath{\mathrm{\Pi}}}}1
{⊥}{{\ensuremath{\perp}}}1
{∞}{{\ensuremath{\infty}}}1
{∂}{{\ensuremath{\partial}}}1
{∓}{{\ensuremath{\mp}}}1
{±}{{\ensuremath{\pm}}}1
{×}{{\ensuremath{\times}}}1
{⊕}{{\ensuremath{\oplus}}}1
{⊗}{{\ensuremath{\otimes}}}1
{⊞}{{\ensuremath{\boxplus}}}1
{∇}{{\ensuremath{\nabla}}}1
{√}{{\ensuremath{\sqrt}}}1
{⬝}{{\ensuremath{\cdot}}}1
{•}{{\ensuremath{\cdot}}}1
{∘}{{\ensuremath{\circ}}}1
{⁻}{{\ensuremath{^{-}}}}1
{▸}{{\ensuremath{\blacktriangleright}}}1
{∧}{{\ensuremath{\wedge}}}1
{∨}{{\ensuremath{\vee}}}1
{¬}{{\ensuremath{\neg}}}1
{⊢}{{\ensuremath{\vdash}}}1
{⟨}{{\ensuremath{\langle}}}1
{⟩}{{\ensuremath{\rangle}}}1
{↦}{{\ensuremath{\mapsto}}}1
{←}{{\ensuremath{\leftarrow}}}1
{<-}{{\ensuremath{\leftarrow}}}1
{→}{{\ensuremath{\rightarrow}}}1
{↔}{{\ensuremath{\leftrightarrow}}}1
{⇒}{{\ensuremath{\Rightarrow}}}1
{⟹}{{\ensuremath{\Longrightarrow}}}1
{⇐}{{\ensuremath{\Leftarrow}}}1
{⟸}{{\ensuremath{\Longleftarrow}}}1
{∩}{{\ensuremath{\cap}}}1
{∪}{{\ensuremath{\cup}}}1
{⊂}{{\ensuremath{\subseteq}}}1
{⊆}{{\ensuremath{\subseteq}}}1
{⊄}{{\ensuremath{\nsubseteq}}}1
{⊈}{{\ensuremath{\nsubseteq}}}1
{⊃}{{\ensuremath{\supseteq}}}1
{⊇}{{\ensuremath{\supseteq}}}1
{⊅}{{\ensuremath{\nsupseteq}}}1
{⊉}{{\ensuremath{\nsupseteq}}}1
{∈}{{\ensuremath{\in}}}1
{∉}{{\ensuremath{\notin}}}1
{∋}{{\ensuremath{\ni}}}1
{∌}{{\ensuremath{\notni}}}1
{∅}{{\ensuremath{\emptyset}}}1
{∖}{{\ensuremath{\setminus}}}1
{†}{{\ensuremath{\dag}}}1
{ℕ}{{\ensuremath{\mathbb{N}}}}1
{ℤ}{{\ensuremath{\mathbb{Z}}}}1
{ℝ}{{\ensuremath{\mathbb{R}}}}1
{ℚ}{{\ensuremath{\mathbb{Q}}}}1
{ℂ}{{\ensuremath{\mathbb{C}}}}1
{⌞}{{\ensuremath{\llcorner}}}1
{⌟}{{\ensuremath{\lrcorner}}}1
{⦃}{{\ensuremath{\{\!|}}}1
{⦄}{{\ensuremath{|\!\}}}}1
{‖}{{\ensuremath{\|}}}1
{₁}{{\ensuremath{_1}}}1
{₂}{{\ensuremath{_2}}}1
{₃}{{\ensuremath{_3}}}1
{₄}{{\ensuremath{_4}}}1
{₅}{{\ensuremath{_5}}}1
{₆}{{\ensuremath{_6}}}1
{₇}{{\ensuremath{_7}}}1
{₈}{{\ensuremath{_8}}}1
{₉}{{\ensuremath{_9}}}1
{₀}{{\ensuremath{_0}}}1
{ᵢ}{{\ensuremath{_i}}}1
{ⱼ}{{\ensuremath{_j}}}1
{ₐ}{{\ensuremath{_a}}}1
{¹}{{\ensuremath{^1}}}1
{ₙ}{{\ensuremath{_n}}}1
{ₘ}{{\ensuremath{_m}}}1
{ₚ}{{\ensuremath{_p}}}1
{↑}{{\ensuremath{\uparrow}}}1
{↓}{{\ensuremath{\downarrow}}}1
{...}{{\ensuremath{\ldots}}}1
{·}{{\ensuremath{\cdot}}}1
{▸}{{\ensuremath{\triangleright}}}1
{Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
{Π}{{\color{symbolcolor}\ensuremath{\Pi}}}1
{∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
{∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
{λ}{{\color{symbolcolor}\ensuremath{\mathrm{\lambda}}}}1
{\$}{{\color{symbolcolor}\$}}1
{:=}{{\color{symbolcolor}:=}}1
{=}{{\color{symbolcolor}=}}1
{<|>}{{\color{symbolcolor}<|>}}1
{<\$>}{{\color{symbolcolor}<\$>}}1
{+}{{\color{symbolcolor}+}}1
{*}{{\color{symbolcolor}*}}1,
morecomment=[s][\color{commentcolor}]{/-}{-/},
morecomment=[l][\itshape \color{commentcolor}]{--},
showstringspaces=false,
keepspaces=true,
morestring=[b]",
morestring=[d],
tabsize=3,
extendedchars=false,
sensitive=true,
breaklines=true,
breakatwhitespace=true,
basicstyle=\ttfamily\small,
captionpos=b,
columns=[l]fullflexible,
identifierstyle={\ttfamily\color{black}},
keywordstyle=[1]{\ttfamily\color{keywordcolor}},
keywordstyle=[2]{\ttfamily\color{sortcolor}},
keywordstyle=[3]{\ttfamily\color{tacticcolor}},
keywordstyle=[4]{\ttfamily\color{attributecolor}},
stringstyle=\ttfamily,
commentstyle={\ttfamily\footnotesize },
}

\lstdefinestyle{leanbox}{
  language=lean,
  basicstyle=\footnotesize\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  upquote=true,
  extendedchars=true,
  inputencoding=utf8,
  morekeywords=[1]{opaque, elab, elab_rules, module, public, section},
  morekeywords=[3]{
    rfl, ext, obtain, use, change, convert, congr, ring, linarith, norm_num,
    decide, native_decide, aesop, omega, gcongr, funext, congrArg, exact_mod_cast,
    push_neg, by_cases, by_contra, left, right, rcases, rintro,
    simp_rw, dsimp, unfold, fold, delta, rename_i,
    simpa, positivity, filter_upwards, fun_prop, field_simp, push_cast, norm_cast,
    nlinarith, ring_nf, bound, rwa, linear_combination, split_ifs, subst, trivial,
    choose, all_goals, any_goals, measurability, continuity, abel, lift,
    infer_instance, classical, specialize, exacts, haveI, nth_rw, nth_rewrite,
    interval_cases, exfalso, contrapose
  },
  literate=
    {§}{{\S}}1
    {¬}{{\ensuremath{\neg}}}1
    {·}{{\ensuremath{\cdot}}}1
    {×}{{\ensuremath{\times}}}1
    {Γ}{{\ensuremath{\Gamma}}}1
    {Δ}{{\ensuremath{\Delta}}}1
    {Η}{{\ensuremath{H}}}1
    {Θ}{{\ensuremath{\Theta}}}1
    {Κ}{{\ensuremath{K}}}1
    {Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
    {α}{{\ensuremath{\alpha}}}1
    {β}{{\ensuremath{\beta}}}1
    {λ}{{\color{symbolcolor}\ensuremath{\lambda}}}1
    {σ}{{\ensuremath{\sigma}}}1
    {τ}{{\ensuremath{\tau}}}1
    {φ}{{\ensuremath{\varphi}}}1
    {χ}{{\ensuremath{\chi}}}1
    {ψ}{{\ensuremath{\psi}}}1
    {ᵢ}{{\textsubscript{i}}}1
    {ⱼ}{{\textsubscript{j}}}1
    {—}{{\textemdash}}1
    {–}{{\textendash}}1
    {…}{{\ldots}}1
    {′}{{\ensuremath{^{\prime}}}}1
    {⁺}{{\textsuperscript{+}}}1
    {⁻}{{\textsuperscript{\ensuremath{-}}}}1
    {ⁱ}{{\textsuperscript{i}}}1
    {¹}{{\textsuperscript{1}}}1
    {₀}{{\textsubscript{0}}}1
    {₁}{{\textsubscript{1}}}1
    {₂}{{\textsubscript{2}}}1
    {₃}{{\textsubscript{3}}}1
    {₊}{{\textsubscript{+}}}1
    {ₙ}{{\textsubscript{n}}}1
    {ₚ}{{\textsubscript{p}}}1
    {ₖ}{{\textsubscript{k}}}1
    {ₘ}{{\textsubscript{m}}}1
    {ₜ}{{\textsubscript{t}}}1
    {ι}{{\ensuremath{\iota}}}1
    {ω}{{\ensuremath{\omega}}}1
    {ḡ}{{\={g}}}1
    {ē}{{\={e}}}1
    {ń}{{\'{n}}}1
    {ˢ}{{\textsuperscript{s}}}1
    {⦃}{{\textbraceleft\textbraceleft}}2
    {⦄}{{\textbraceright\textbraceright}}2
    {𝒵}{{\ensuremath{\mathcal{Z}}}}1
    {𝓕}{{\ensuremath{\mathcal{F}}}}1
    {𝓖}{{\ensuremath{\mathcal{G}}}}1
    {𝒯}{{\ensuremath{\mathcal{T}}}}1
    {𝕊}{{\ensuremath{\mathbb{S}}}}1
    {↛}{{\ensuremath{\nrightarrow}}}1
    {ℕ}{{\ensuremath{\mathbb{N}}}}1
    {←}{{\ensuremath{\leftarrow}}}1
    {↑}{{\ensuremath{\uparrow}}}1
    {→}{{\color{symbolcolor}\ensuremath{\rightarrow}}}1
    {↓}{{\ensuremath{\downarrow}}}1
    {↔}{{\ensuremath{\leftrightarrow}}}1
    {↥}{{\ensuremath{\Uparrow}}}1
    {↦}{{\color{symbolcolor}\ensuremath{\mapsto}}}1
    {↪}{{\ensuremath{\hookrightarrow}}}1
    {↟}{{\ensuremath{\Uparrow}}}1
    {⇄}{{\ensuremath{\rightleftarrows}}}1
    {⇑}{{\ensuremath{\Uparrow}}}1
    {⇒}{{\color{symbolcolor}\ensuremath{\Rightarrow}}}1
    {⨆}{{\ensuremath{\bigcup}}}1
    {𝕆}{{\ensuremath{\mathbb{O}}}}1
    {∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
    {∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
    {∅}{{\ensuremath{\emptyset}}}1
    {∈}{{\ensuremath{\in}}}1
    {∉}{{\ensuremath{\notin}}}1
    {∘}{{\ensuremath{\circ}}}1
    {∋}{{\ensuremath{\ni}}}1
    {∩}{{\ensuremath{\cap}}}1
    {∏}{{\ensuremath{\prod}}}1
    {∞}{{\ensuremath{\infty}}}1
    {⋂}{{\ensuremath{\bigcap}}}1
    {⋃}{{\ensuremath{\bigcup}}}1
    {∧}{{\ensuremath{\wedge}}}1
    {∨}{{\ensuremath{\vee}}}1
    {∪}{{\ensuremath{\cup}}}1
    {∼}{{\ensuremath{\sim}}}1
    {≠}{{\color{symbolcolor}\ensuremath{\neq}}}1
    {≤}{{\ensuremath{\leq}}}1
    {≥}{{\ensuremath{\geq}}}1
    {≪}{{\ensuremath{\ll}}}1
    {≃}{{\ensuremath{\simeq}}}1
    {≅}{{\ensuremath{\cong}}}1
    {⊆}{{\ensuremath{\subseteq}}}1
    {⊑}{{\ensuremath{\sqsubseteq}}}1
    {⊔}{{\ensuremath{\sqcup}}}1
    {⊓}{{\ensuremath{\sqcap}}}1
    {⊢}{{\ensuremath{\vdash}}}1
    {⊣}{{\ensuremath{\dashv}}}1
    {⊤}{{\ensuremath{\top}}}1
    {⊥}{{\ensuremath{\bot}}}1
    {⊨}{{\ensuremath{\vDash}}}1
    {⊬}{{\ensuremath{\nvdash}}}1
    {⊭}{{\ensuremath{\nvDash}}}1
    {⋀}{{\ensuremath{\bigwedge}}}1
    {⋁}{{\ensuremath{\bigvee}}}1
    {─}{{\ensuremath{-}}}1
    {│}{{\ensuremath{|}}}1
    {└}{{+}}1
    {├}{{+}}1
    {□}{{\ensuremath{\square}}}1
    {▸}{{\ensuremath{\blacktriangleright}}}1
    {◇}{{\ensuremath{\lozenge}}}1
    {⟨}{{\ensuremath{\langle}}}1
    {⟩}{{\ensuremath{\rangle}}}1
    {⟶}{{\color{symbolcolor}\ensuremath{\longrightarrow}}}2
    {⟷}{{\ensuremath{\longleftrightarrow}}}2
    {⟹}{{\color{symbolcolor}\ensuremath{\Longrightarrow}}}2
    {}{{\ensuremath{\tilde{t}}}}1
    {}{{\ensuremath{\tilde{\varphi}}}}1
    {}{{\ensuremath{\bar{x}}}}1
    {}{{\ensuremath{\bar{b}}}}1
    {}{{\ensuremath{\bar{a}}}}1
    {}{{\ensuremath{\widehat{\mathfrak{M}}}}}1
    {}{{\ensuremath{\hat{f}}}}1
    {}{{\ensuremath{\bar{B}}}}1
    {}{{\ensuremath{\tilde{f}}}}1
    {}{{\ensuremath{\hat{\varphi}}}}1
    {}{{\ensuremath{\tilde{h}}}}1
    {}{{\ensuremath{\hat{\psi}}}}1
    {}{{\ensuremath{\tilde{F}}}}1
    {}{{\ensuremath{\tilde{\nabla}}}}1
    {}{{\ensuremath{\hat{v}}}}1
    {}{{\ensuremath{\tilde{g}}}}1
    {}{{\ensuremath{\hat{p}}}}1
    {}{{\ensuremath{\tilde{G}}}}1
    {∸}{{\ensuremath{\dot{-}}}}1
    {⨁}{{\ensuremath{\oplus}}}1
    {⊙}{{\ensuremath{\odot}}}1
    {⊖}{{\ensuremath{\ominus}}}1
    {⊛}{{\ensuremath{\circledast}}}1
    {𝓛}{{\ensuremath{\mathcal{L}}}}1
    {ℳ}{{\ensuremath{\mathcal{M}}}}1
    {ℛ}{{\ensuremath{\mathcal{R}}}}1
    {ℱ}{{\ensuremath{\mathcal{F}}}}1
    {𝒢}{{\ensuremath{\mathcal{G}}}}1
    {𝒟}{{\ensuremath{\mathcal{D}}}}1
    {𝔐}{{\ensuremath{\mathfrak{M}}}}1
    {𝔻}{{\ensuremath{\mathbb{D}}}}1
    {Ł}{{\L}}1
    {ï}{{\"{\i}}}1
    {°}{{\ensuremath{^{\circ}}}}1
    {⋯}{{\ensuremath{\cdots}}}1
    {⌜}{{\ensuremath{\ulcorner}}}1
    {⌝}{{\ensuremath{\urcorner}}}1
    {⌊}{{\ensuremath{\lfloor}}}1
    {⌋}{{\ensuremath{\rfloor}}}1
    {ﬁ}{{fi}}2
    {ℝ}{{\ensuremath{\mathbb{R}}}}1
    {ℂ}{{\ensuremath{\mathbb{C}}}}1
    {ℤ}{{\ensuremath{\mathbb{Z}}}}1
    {ℚ}{{\ensuremath{\mathbb{Q}}}}1
    {𝕜}{{\ensuremath{\Bbbk}}}1
    {𝓝}{{\ensuremath{\mathcal{N}}}}1
    {ℜ}{{\ensuremath{\Re}}}1
    {ℑ}{{\ensuremath{\Im}}}1
    {ℓ}{{\ensuremath{\ell}}}1
    {∫}{{\ensuremath{\int}}}1
    {∬}{{\ensuremath{\iint}}}1
    {∂}{{\ensuremath{\partial}}}1
    {√}{{\ensuremath{\surd}}}1
    {∑}{{\ensuremath{\sum}}}1
    {−}{{\ensuremath{-}}}1
    {±}{{\ensuremath{\pm}}}1
    {≡}{{\ensuremath{\equiv}}}1
    {≈}{{\ensuremath{\approx}}}1
    {≍}{{\ensuremath{\asymp}}}1
    {⊗}{{\ensuremath{\otimes}}}1
    {⌈}{{\ensuremath{\lceil}}}1
    {⌉}{{\ensuremath{\rceil}}}1
    {‖}{{\ensuremath{\Vert}}}1
    {•}{{\ensuremath{\bullet}}}1
    {‹}{{\ensuremath{\langle}}}1
    {›}{{\ensuremath{\rangle}}}1
    {’}{{\textquoteright}}1
    {ν}{{\ensuremath{\nu}}}1
    {Ω}{{\ensuremath{\Omega}}}1
    {π}{{\ensuremath{\pi}}}1
    {θ}{{\ensuremath{\theta}}}1
    {μ}{{\ensuremath{\mu}}}1
    {δ}{{\ensuremath{\delta}}}1
    {ε}{{\ensuremath{\varepsilon}}}1
    {κ}{{\ensuremath{\kappa}}}1
    {Φ}{{\ensuremath{\Phi}}}1
    {ρ}{{\ensuremath{\rho}}}1
    {Ψ}{{\ensuremath{\Psi}}}1
    {γ}{{\ensuremath{\gamma}}}1
    {ϕ}{{\ensuremath{\phi}}}1
    {ζ}{{\ensuremath{\zeta}}}1
    {υ}{{\ensuremath{\upsilon}}}1
    {η}{{\ensuremath{\eta}}}1
    {ξ}{{\ensuremath{\xi}}}1
    {Ι}{{\ensuremath{\mathrm{I}}}}1
    {²}{{\textsuperscript{2}}}1
    {³}{{\textsuperscript{3}}}1
    {⁴}{{\textsuperscript{4}}}1
    {ⁿ}{{\textsuperscript{n}}}1
    {½}{{\ensuremath{\tfrac{1}{2}}}}1
    {ᵐ}{{\textsuperscript{m}}}1
    {ᶠ}{{\textsuperscript{f}}}1
    {ᵗ}{{\textsuperscript{t}}}1
    {ᵏ}{{\textsuperscript{k}}}1
    {ᵈ}{{\textsuperscript{d}}}1
    {ᵖ}{{\textsuperscript{p}}}1
    {ᵀ}{{\textsuperscript{T}}}1
    {ᶻ}{{\textsuperscript{z}}}1
    {ᵇ}{{\textsuperscript{b}}}1
    {ᶜ}{{\textsuperscript{c}}}1
    {ₓ}{{\textsubscript{x}}}1
    {ₐ}{{\textsubscript{a}}}1
    {ᵧ}{{\textsubscript{\ensuremath{\gamma}}}}1
    {ₗ}{{\textsubscript{l}}}1
    {ô}{{\^{o}}}1
    {é}{{\'{e}}}1
    {ö}{{\"{o}}}1
    {⨅}{{\ensuremath{\bigsqcap}}}1
    {≻}{{\ensuremath{\succ}}}1
    {≼}{{\ensuremath{\preccurlyeq}}}1
    {“}{{\textquotedblleft}}1
    {”}{{\textquotedblright}}1
    {∣}{{\ensuremath{\mid}}}1
    {⊕}{{\ensuremath{\oplus}}}1
    {⊇}{{\ensuremath{\supseteq}}}1
    {⊂}{{\ensuremath{\subset}}}1
    {⊃}{{\ensuremath{\supset}}}1
    {⟺}{{\ensuremath{\Longleftrightarrow}}}2
    {⟸}{{\ensuremath{\Longleftarrow}}}2
    {◁}{{\ensuremath{\triangleleft}}}1
    {✓}{{\ensuremath{\checkmark}}}1
    {æ}{{\ae}}1
    {ₑ}{{\textsubscript{e}}}1
    {⟪}{{\ensuremath{\langle\!\langle}}}2
    {⟫}{{\ensuremath{\rangle\!\rangle}}}2
    {⋆}{{\ensuremath{\star}}}1
    {∇}{{\ensuremath{\nabla}}}1
    {ℙ}{{\ensuremath{\mathbb{P}}}}1
    {⨍}{{\ensuremath{\fint}}}1
    {⁰}{{\textsuperscript{0}}}1
    {𝓔}{{\ensuremath{\mathcal{E}}}}1
    {𝔼}{{\ensuremath{\mathbb{E}}}}1
    {Ξ}{{\ensuremath{\Xi}}}1
    {Λ}{{\ensuremath{\Lambda}}}1
    {ĝ}{{\^{g}}}1
    {≲}{{\ensuremath{\lesssim}}}1
    {⇀}{{\ensuremath{\rightharpoonup}}}1
    {𝓗}{{\ensuremath{\mathcal{H}}}}1
    {𝓦}{{\ensuremath{\mathcal{W}}}}1
    {ó}{{\'{o}}}1
    {ŵ}{{\^{w}}}1
    {𝓢}{{\ensuremath{\mathcal{S}}}}1
    {ĥ}{{\^{h}}}1
    {∙}{{\ensuremath{\bullet}}}1
    {ᗮ}{{\ensuremath{\perp}}}1
    {û}{{\^{u}}}1
    {𝓑}{{\ensuremath{\mathcal{B}}}}1
    {𝔅}{{\ensuremath{\mathfrak{B}}}}1
    {⇐}{{\ensuremath{\Leftarrow}}}1
    {𝓜}{{\ensuremath{\mathcal{M}}}}1
    {ł}{{\l}}1
    {₄}{{\textsubscript{4}}}1
    {ŷ}{{\^{y}}}1
    {∖}{{\ensuremath{\setminus}}}1
    {∓}{{\ensuremath{\mp}}}1
    {≿}{{\ensuremath{\succsim}}}1
    {⋡}{{\ensuremath{\not\succsim}}}1
    {⋙}{{\ensuremath{\ggg}}}1
    {ℒ}{{\ensuremath{\mathcal{L}}}}1
    {𝒰}{{\ensuremath{\mathcal{U}}}}1
    {𝔽}{{\ensuremath{\mathbb{F}}}}1
    {}{{\ensuremath{\tilde{v}}}}1
    {}{{\ensuremath{\hat{P}}}}1
    {:=}{{\color{symbolcolor}:=}}2
    {=}{{\color{symbolcolor}=}}1
}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{≿}{\ensuremath{\succsim}}
\newunicodechar{⋡}{\ensuremath{\not\succsim}}
\newunicodechar{⋙}{\ensuremath{\ggg}}
\newunicodechar{ℒ}{\ensuremath{\mathcal{L}}}
\newunicodechar{𝒰}{\ensuremath{\mathcal{U}}}
\newunicodechar{𝔽}{\ensuremath{\mathbb{F}}}
\newunicodechar{𝕂}{\ensuremath{\mathbb{K}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{∸}{\ensuremath{\dot{-}}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≍}{\ensuremath{\asymp}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{𝓖}{\ensuremath{\mathcal{G}}}
\newunicodechar{𝕊}{\ensuremath{\mathbb{S}}}
\newunicodechar{↛}{\ensuremath{\nrightarrow}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ᵀ}{\ensuremath{^{T}}}
\newunicodechar{ᵇ}{\ensuremath{^{b}}}
\newunicodechar{ᵈ}{\ensuremath{^{d}}}
\newunicodechar{ᵏ}{\ensuremath{^{k}}}
\newunicodechar{ᵖ}{\ensuremath{^{p}}}
\newunicodechar{ᵗ}{\ensuremath{^{t}}}
\newunicodechar{ᵧ}{\ensuremath{_{\gamma}}}
\newunicodechar{ᶻ}{\ensuremath{^{z}}}
\newunicodechar{ₐ}{\ensuremath{_{a}}}
\newunicodechar{ₓ}{\ensuremath{_{x}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℑ}{\ensuremath{\Im}}
\newunicodechar{ℜ}{\ensuremath{\Re}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{∫}{\ensuremath{\int}}
\newunicodechar{∬}{\ensuremath{\iint}}
\newunicodechar{⊗}{\ensuremath{\otimes}}
\newunicodechar{𝒜}{\ensuremath{\mathcal{A}}}
\newunicodechar{𝒯}{\ensuremath{\mathcal{T}}}
\newunicodechar{𝒱}{\ensuremath{\mathcal{V}}}

\hypersetup{pdftitle={Robustness Extensions to the Preana Bargaining Model and Their Effect on Its Predictions},pdfauthor={Lars Warren Ericson}}

\title{\textbf{Robustness Extensions to the Preana Bargaining Model and Their Effect on Its Predictions}}

        \author[1]{\textbf{Lars Warren Ericson}}
        \affil[1]{Catskills Research Company}
        \affil[1]{\url{https://github.com/catskillsresearch/rahimi-eftekhari-2014}}
        \affil[1]{\texttt{lars.ericson@catskillsresearch.com}}

        \date{\today}

\begin{document}

        \maketitle

        \begin{center}
          \small
          \textbf{ORCID:} 0000-0001-8299-9361 \\
          \textbf{Palomar:} \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000333&version=2}
        \end{center}

        \begin{abstract}
        \footnotesize
        We present a Lean 4 / Mathlib formalization of Zahra Eftekhari and Shahram Rahimi's Preana bargaining model (``Preana: Game Theory Based Prediction with Reinforcement Learning'', Natural Science 6 (2014), 1108--1121). Preana predicts negotiation outcomes from a Bueno de Mesquita--style expected-utility model. Stakeholders with capabilities, saliences and positions on a line vote for a weighted median, challenge one another according to expected utilities, and adjust their risk attitudes by reinforcement learning. We formalize the paper's voting rule, success and status-quo probabilities, utilities, risk-learning rule and three case studies.

We then develop bounded refinements of the model, keeping its probabilities and utilities within their natural ranges, and show that these refinements change Preana's predictions. In two of the paper's case studies, the refined win probability moves the predicted outcome, from compromise to conflict in one and from acquiescence to compromise in the other. We also show that Preana's aggregate-distance voting can differ from weighted majority only when a voter lies strictly between the two alternatives, although both rules share every weighted median. Finally, over repeated bargaining rounds the risk-learning rule can push risk exponents below zero, and clamping them changes the predicted scenario by round eight. Every result is machine-checked with no unproved steps and only the standard logical axioms, and ninety-six of them are packaged for independent verification.
        \end{abstract}

        \clearpage
        \tableofcontents
        \clearpage
        \listoffigures
        \clearpage

\clearpage
\section{Introduction}\label{introduction}

\subsection{Overview of the paper and formalization}\label{overview-of-the-paper-and-formalization}

Zahra Eftekhari and Shahram Rahimi's \emph{``Preana: Game Theory Based Prediction with Reinforcement Learning''} (\emph{Natural Science} 6(13) (2014), 1108--1121) \cite{EftekhariRahimi2014} presents Preana, a computational reconstruction of Bruce Bueno de Mesquita's expected-utility model for predicting negotiated outcomes \cite{BdM1985,BdM1997,BdMStokman1994}, extended by a reinforcement-learning rule that adjusts each stakeholder's risk attitude toward each other stakeholder from the outcomes of earlier offers. The input is a finite set of stakeholders, each with a capability, an ideal position on a one-dimensional issue scale, and a salience. Votes weighted by capability and salience determine a median voter position, following Black's median voter theorem \cite{Black1948}; stakeholders then exchange offers based on expected utilities computed from a game tree, and the median voter position at the end of the process is the predicted outcome.

Subsequent work by Mirhossein Mousavi Karimi and Shahram Rahimi, \emph{``Game Theory Based Model for Predictive Analytics Using Distributed Position Function''} (\emph{International Journal of Intelligence Science} 14(1) (2024), 22--47, DOI: 10.4236/ijis.2024.141002) \cite{KarimiRahimi2024}, updates the same BDM-based framework (citing Eftekhari and Rahimi 2014) and already incorporates three of the formula refinements analyzed in this report. This report documents a mechanically checked Lean 4 / Mathlib formalization \cite{Lean4,Mathlib} of the mathematical content of Eftekhari and Rahimi (2014), aligned with Karimi and Rahimi (2024) and organized by the item identifiers of the AI-written paraphrase in \texttt{source\_\allowbreak{}paraphrase.\allowbreak{}md} (D1--D14 for definitions, T1--T15 for properties of the 2014 formulas and their refinements, E1--E3 for case studies, X1--X7 for supporting robustness guards, and X8--X11 for decision-level impact theorems). The library builds cleanly under \texttt{leanprover/\allowbreak{}lean4:\allowbreak{}v4.36.0-rc2} and Mathlib \texttt{v4.36.0-rc2} with zero errors, zero warnings, no \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or \texttt{native\_\allowbreak{}decide}, and depends only on Lean's three standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.\allowbreak{}sound}.

\subsection{Relation to Karimi and Rahimi (2024) and scope of new contributions}\label{relation-to-karimi-and-rahimi-2024-and-scope-of-new-contributions}

To separate what was already revised in the literature from what this formalization contributes, we explicitly credit Karimi and Rahimi (2024) \cite{KarimiRahimi2024} for three refinements that appear in their Section 2 formulation:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Absolute-support denominator in the success probability.} Karimi and Rahimi (2024), eqs. (10)--(11), write \(p_{ij} =\allowbreak \bigl(\sum_{k \mid u_{ki} > u_{kj}} v_{ij}^k\bigr) / \bigl(\sum_{k=1}^n |v_{ij}^k|\bigr)\) with absolute values in the denominator, matching our refined \texttt{prob\allowbreak{}Success}.
\item
  \textbf{Sum-of-distances improvement and worsening utility bases.} Karimi and Rahimi (2024), eqs. (16)--(17), write \(U_{bi}^i =\allowbreak 2 - 4[0.5 - 0.25(|x_i - \mu| + |x_i - x_j|)]^{r_i}\) and \(U_{wi}^i =\allowbreak 2 - 4[0.5 + 0.25(|x_i - \mu| + |x_i - x_j|)]^{r_i}\) on normalized positions \(x_i, x_j, \mu \in [0, 1]\), matching our refined \texttt{better\allowbreak{}Base} and \texttt{worse\allowbreak{}Base} (generalized to arbitrary span \(\Delta = x_{\max} - x_{\min} > 0\)).
\item
  \textbf{Absolute-utility comparison for mixed-sign offer categories.} Karimi and Rahimi (2024), Section 2.6 and Figure 4, separate capitulation (\(EU_{ij}^i > 0,\allowbreak EU_{ji}^j < 0,\allowbreak |EU_{ij}^i| < |EU_{ji}^j|\)) from compromise (\(EU_{ij}^i > 0,\allowbreak EU_{ji}^j < 0,\allowbreak |EU_{ij}^i| > |EU_{ji}^j|\)) along the anti-diagonal \(|EU_{ij}^i| = |EU_{ji}^j|\), equivalently \(e_i + e_j = 0\), matching the mixed-sign separator in our \texttt{classify\allowbreak{}Scenario}.
\end{enumerate}

We do not claim novelty for those three formula refinements. Rather, relative to both Eftekhari and Rahimi (2014) \cite{EftekhariRahimi2014} and Karimi and Rahimi (2024) \cite{KarimiRahimi2024}, the new contributions of this work are:

\begin{itemize}
\item
  \textbf{Machine-checked formal proofs.} Neither Eftekhari and Rahimi (2014) nor Karimi and Rahimi (2024) provides mechanized proofs. We prove in Lean 4 both the counterexamples to Eftekhari and Rahimi's 2014 printed formulas (T5, T7, T10, T15) and the boundedness, complementarity, monotonicity, ordering, and median-voter theorems for the refined formulas (T1--T4, T6, T8, T9, T11--T14), including a refined bounded status-quo probability \(Q\) (whereas Karimi and Rahimi 2024 fix \(Q = 1\)).
\item
  \textbf{Explicit boundary conventions and unconditional robust guards (X1--X7, X9).} Karimi and Rahimi (2024) leave the zero-denominator case of eqs. (10)--(11) unspecified, write strict inequalities in Section 2.6 without assigning the axes (\(e_i = 0\) or \(e_j = 0\)) or the anti-diagonal \(|e_i| = |e_j|\), assume normalized positions in \([0, 1]\) without guarding zero or negative span, and do not treat empty profiles. Our library specifies every boundary convention explicitly (including \(1/2\) fallback on zero denominator, assigning \(e_i + e_j = 0\) to \texttt{compromise} and \(e_i \le 0 \land e_j \le 0\) to \texttt{stalemate}, zero/negative span guards, and non-vacuous empty-profile evaluation \texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust}) and proves unconditional range bounds with no hypotheses.
\item
  \textbf{Exact decision-level comparisons on Case Studies 1--3 and voting-rule divergence (X8, X10).} We quantify how moving from Eftekhari and Rahimi's 2014 Eq. (4) denominator to the 2024 absolute-support denominator alters predicted offer scenarios on Case Studies 2 and 3, and we prove an exact interior-voter identity characterizing when Preana's aggregate-distance voting rule diverges from weighted majority on the line, exhibiting a Case Study 1 scenario change.
\item
  \textbf{Endogenous trajectories and clamping for Eq. (7) reinforcement learning (X11).} Karimi and Rahimi (2024) use the static per-round BDM risk transformation (eqs. (12)--(13), guaranteeing \(0.5 < r_i < 2\)) and do not include Eftekhari and Rahimi's Eq. (7) reinforcement-learning update. We analyze Eq. (7) in an endogenous multi-round loop, proving that under the stated utility hypotheses the general unclamped trajectory reaches nonpositive risk \(r_k \le 0\) (where expected utility vanishes at \(r = 0\) and the state stops updating, and is strictly negative for \(r < 0\)), and showing on Case Study 3 that unclamped Eq. (7) crosses below zero at round 8 (\(r_8 = -8/100\)) whereas \texttt{update\allowbreak{}Risk\allowbreak{}Clamped} stays in \([1/2, 1]\) (\(r_8 = 1/2\)), changing \texttt{classify\allowbreak{}Scenario} for every opponent utility \(e_j\).
\end{itemize}

\subsection{Library structure and module dependencies}\label{library-structure-and-module-dependencies}

The library is organized into seven mathematical modules, together with a root import barrel \texttt{Bargaining.\allowbreak{}lean}:

\begin{center}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
Module & Paraphrase items & Main contents \\
\midrule\noalign{}
\texttt{Bargaining/\allowbreak{}Basic.\allowbreak{}lean} & D1--D3, T1--T4 & Stakeholder profiles, weights, pairwise votes and total support, weighted median and Condorcet winner, Preana's weighted aggregate-distance analogue of Black's median voter theorem \\
\texttt{Bargaining/\allowbreak{}Probabilities.\allowbreak{}lean} & D4--D6, T5--T9 & Printed (2014) and refined (2024) success probability \(P\), printed and refined status-quo probability \(Q\), positive-change probability \(T\) \\
\texttt{Bargaining/\allowbreak{}Expected\allowbreak{}Utility.\allowbreak{}lean} & D7--D10, T10--T13 & Component utilities, printed (2014) and refined (2024) improvement/worsening bases, expected utility of a challenge, six-sector scenario classification \\
\texttt{Bargaining/\allowbreak{}Risk\allowbreak{}Learning.\allowbreak{}lean} & D11--D14, T14--T15 & Normalized risk score \(R\), risk factor \(r\), learning-matrix update, reinforcement-learning risk update \\
\texttt{Bargaining/\allowbreak{}Case\allowbreak{}Studies.\allowbreak{}lean} & E1--E3 & Exact rational encodings of the three case-study inputs and checks of their initial statistics \\
\texttt{Bargaining/\allowbreak{}Decisions.\allowbreak{}lean} & X8--X11 & Decision-level results: offer-scenario impact of the 2014 vs.~2024 win-probability denominator, non-vacuous empty-profile coverage, aggregate-distance vs weighted-majority divergence characterization, endogenous multi-round trajectories and clamping impact \\
\texttt{Bargaining/\allowbreak{}Extensions.\allowbreak{}lean} & X1--X7 & Supporting robustness guards for boundary cases, repeated-outcome trajectory bounds, weighted-majority median theorem, perceived expected utility \\
\texttt{Bargaining.\allowbreak{}lean} & Root & Imports all seven modules \\
\bottomrule\noalign{}
\end{tabular}
\end{center}
\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Bargaining-c20b73a3d6.png}
\caption{Module import graph of the Bargaining library (an arrow from A to B means that A imports B)}
\end{figure}

Each chapter below covers one Lean file. It opens with a short orientation and a Graphviz dependency blueprint of the declarations inside that file, followed by one subsection per Lean file. Each module subsection has three parts in order: (1) green boxes quoting the \textbf{AI paraphrase} of the corresponding items of Eftekhari and Rahimi (2014) from \texttt{source\_\allowbreak{}paraphrase.\allowbreak{}md}, cited by item ID (omitted only for the root import barrel), (2) an AI-generated mathematical-English translation of every declaration in the module with alignment notes, and (3) a clickable link to the source file on GitHub followed by its pretty-printed Lean 4 listing. The green boxes contain the AI paraphrase, not the paper's words.

\subsection{Boundary cases and robust guards}\label{boundary-cases-and-robust-guards}

The library adds guarded, robust variants of the method's components so that the method stays defined and in range on boundary cases left unspecified by Eftekhari and Rahimi (2014) \cite{EftekhariRahimi2014} and Karimi and Rahimi (2024) \cite{KarimiRahimi2024}. Each robust variant agrees with the original or refined definition whenever that definition is well defined and its inputs are in range, and its range properties hold with no hypotheses. No existing definition or theorem was changed.

{\small\setlength{\tabcolsep}{3pt}\setlength{\BCtabcolsep}{3pt}%
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\BCtabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\BCtabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\BCtabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\BCtabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\BCtabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Boundary case
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Behavior of the original or refined definition
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Robust variant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fallback or clamp
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proved without hypotheses
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\sum_k \lvert a_k(i,j)\rvert = 0\) (coincident positions of distinct players, all weights zero) & \(P_{\mathrm{ref}}(i,j) =\allowbreak P_{\mathrm{ref}}(j,i) =\allowbreak 0\), so complementarity fails (unspecified in Karimi and Rahimi 2024, eqs. (10)--(11)) & prob\allowbreak{}Success\allowbreak{}Robust & \(1/2\) (undecided) & \(P_{\mathrm{rob}} \in [0,1]\) and \(P_{\mathrm{rob}}(i,j) + P_{\mathrm{rob}}(j,i) =\allowbreak 1\) \\
Empty player set (\(n = 0\)) & Indexed probability requires players in \texttt{Fin\ 0} & \texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust} (X9) & \(1/2\) for all real \(x_i, x_j\) & Non-vacuous \(1/2\) default; total weight \(0\); every \(\mu\) is a weighted median \\
All voting weights zero & Every vote is \(0\); every position is a weighted median & total\allowbreak{}Support\allowbreak{}Robust & \(0\) (no information) & Robust total support \(0\) for every player and span \\
Span \(0\) (D2 normalized votes) & Division by zero; Lean totalized division yields \(0\) for every vote and total support & pairwise\allowbreak{}Vote\allowbreak{}Robust, total\allowbreak{}Support\allowbreak{}Robust & Guard \(\operatorname{span} \le 0 \mapsto\) unnormalized vote & Antisymmetry, self-vote \(0\), ordering and median maximization for every span \\
Negative span (D2 normalized votes) & Divides by a negative number, reversing the sign of any nonzero unnormalized score & pairwise\allowbreak{}Vote\allowbreak{}Robust, total\allowbreak{}Support\allowbreak{}Robust & Guard \(\operatorname{span} \le 0 \mapsto\) unnormalized vote & Antisymmetry, self-vote \(0\), ordering and median maximization for every span \\
Zero span in the improvement and worsening bases & Division by zero (mathematically undefined; Lean returns \(1/2\)) & better\allowbreak{}Base\allowbreak{}Robust, worse\allowbreak{}Base\allowbreak{}Robust & Guard \(\operatorname{span} \le 0 \mapsto 1/2\) (neutral base) & Bases in \([0,1]\) \\
Negative span in the improvement and worsening bases & Nonzero negative denominator, shifting bases outside their intended half-intervals & better\allowbreak{}Base\allowbreak{}Robust, worse\allowbreak{}Base\allowbreak{}Robust & Guard \(\operatorname{span} \le 0 \mapsto 1/2\) (neutral base) & Bases in \([0,1]\) \\
Normalized distance \(\lvert x_i - x_j\rvert / \operatorname{span}\) & Division by zero or a value above \(1\) & norm\allowbreak{}Dist\allowbreak{}Robust & \(0\); clamp to \([0,1]\) & In \([0,1]\) \\
\(S_{\max} \le S_{\min}\) in the risk score \(R\) (Eq. 5) & Division by zero or nonpositive denominator & risk\allowbreak{}Score\allowbreak{}Robust & \(0\) (risk neutral); clamp to \([-1,1]\) & In \([-1,1]\) \\
\(R\) outside \([-1,1]\) in the risk factor \(r\) (Eq. 6) & Factor may leave \([1/2, 2]\) & risk\allowbreak{}Factor\allowbreak{}Robust & Clamp \(R\) to \([-1,1]\) & In \([1/2, 2]\) \\
\(S_k\) or \(P_k\) outside \([0,1]\) in \(Q\) & Product may leave \([0,1]\) & prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Robust & Clamp inputs to \([0,1]\) & In \([0,1]\); \(1\) when no third party remains \\
Utility base outside \([0,1]\) or exponent outside \([1/2, 2]\) & Utility may leave \([-2, 2]\) & util\allowbreak{}Base\allowbreak{}Robust and robust component utilities & Clamp base to \([0,1]\), exponent to \([1/2, 2]\) & All five component utilities in \([-2, 2]\) \\
Salience, probabilities or utilities out of range in the expected utility & Value may leave \([-4, 4]\) & expected\allowbreak{}Utility\allowbreak{}Robust & Clamp inputs to their ranges & In \([-4, 4]\) \\
Eq. 7 update leaves \([1/2, 2]\) & Unclamped result may leave \([1/2, 2]\) & update\allowbreak{}Risk\allowbreak{}Clamped (drives the compared endogenous trajectory) & Clamp only the resulting risk to \([1/2, 2]\); learning entry \(L\) is not clamped (gives \(0.97\) at \(r=1, \beta=0.01, S_i=1, L=-3\)) & Update and repeated-outcome trajectories in \([1/2, 2]\) \\
\(\beta\) outside \((0,1)\); learning entry outside \([-1,1]\) & Unclamped; repeated losses or wins leave \([-1,1]\) after finitely many rounds & update\allowbreak{}Risk\allowbreak{}Robust & Clamp the learning entry \(L\) to \([-1,1]\) and the resulting risk to \([1/2, 2]\) (gives \(0.99\) at \(r=1, \beta=0.01, S_i=1, L=-3\)) & Update and repeated-outcome trajectories in \([1/2, 2]\) \\
Full pipeline (P, Q, utilities, risk, expected utility) & Ranges need hypotheses & robust\allowbreak{}Pipeline\allowbreak{}EU, perceived\allowbreak{}Expected\allowbreak{}Utility\allowbreak{}Robust & Built from the robust pieces & In \([-4, 4]\) for every input \\
\end{longtable}

}
The headline decision-level theorems (\texttt{Bargaining/\allowbreak{}Decisions.\allowbreak{}lean}, X8--X11) establish how these refinements and boundary conventions affect Preana's predictions (using the all-players Eq. (4) convention and the \(e_i + e_j = 0\) boundary convention---matching Karimi and Rahimi 2024, Section 2.6, with equality explicitly assigned to \texttt{compromise}---while holding \(Q\) and the utility bases fixed in scenario comparisons): threshold and out-of-range challenge theorems (inheriting \(S_j > 0\) and \(U_{fi} < U_{si}\)) plus Case Study 2 (Table 3 row 1 Belgium vs row 4 France: \texttt{compromise} to \texttt{conflict}) and Case Study 3 (Ghalibaf vs Jalili: \texttt{j\allowbreak{}Acquiesces} to \texttt{compromise}) scenario changes when moving from the 2014 printed Eq. (4) denominator to the 2024 absolute-support denominator (X8); non-vacuous empty-profile coverage (X9); an exact interior-voter decomposition showing a positive-weight interior voter is necessary (not sufficient) for divergence between aggregate distance and weighted majority, with a 3-player tightness example and Case Study 1 (Table 1 row 0 HAWKS vs row 12 ABDULLAH: \texttt{compromise} to \texttt{conflict}) scenario change (X10); and endogenous multi-round bargaining trajectories (for \(\beta > 0\), \(S_i > 0\), \(r_0 \in [1/2, 1]\), and a fixed negative-learning outcome per challenge) where the general unclamped run reaches nonpositive risk \(r_k \le 0\) (with expected utility vanishing at \(r = 0\), where the state stops updating---for example at \(r_0 = 1, \beta = 1/3, S_i = 1, L = -3\)---and strictly negative for \(r < 0\)), together with the Case Study 3 round-8 clamping scenario change where unclamped risk reaches \(r_8 = -8/100\) while \texttt{update\allowbreak{}Risk\allowbreak{}Clamped} reaches \(r_8 = 1/2\) (X11). Supporting robustness results (\texttt{Bargaining/\allowbreak{}Extensions.\allowbreak{}lean}, X1--X7) include: unconditional complementarity of the robust success probability (X1); the ordering and median-maximization results for robust total support at every span (X4); the closed form and explicit round bounds of the repeated-outcome trajectory of Eq. 7 (X2); Black's median voter theorem for weighted majority and the separation of weighted majority from the aggregate-distance rule (X3); and the bounds \([-4, 4]\) on the expected-utility formula and on the robust pipelines with no hypotheses (X6, X7).

\subsection{Dependencies}\label{dependencies}

\begin{itemize}
\item
  \textbf{Black's median voter theorem.} The paraphrase (D3, T3) invokes the one-dimensional median voter theorem \cite{Black1948}. What is proved here from first principles is Preana's weighted aggregate-distance analogue of Black's median voter theorem (\texttt{weighted\allowbreak{}Median\_\allowbreak{}is\allowbreak{}Condorcet\allowbreak{}Winner}, \texttt{weighted\allowbreak{}Median\_\allowbreak{}minimizes\_\allowbreak{}L1}), without importing any external formalization. The pairwise comparison uses the sum of weighted distance differences \(\tilde v(\mu,\allowbreak y) =\allowbreak \sum_k w_k (|x_k - y| - |x_k - \mu|)\), not weighted majority counts, so it differs from weighted majority voting. Comparing positions \(0\) and \(10\), a voter of weight \(2\) at position \(4\) and a voter of weight \(1\) at position \(10\): weighted majority prefers \(0\) (\(2\) versus \(1\)), but the aggregate-distance score \(\tilde v(0,\allowbreak 10) =\allowbreak 2 \cdot (6 - 4) - 1 \cdot (10 - 0) =\allowbreak -6 < 0\), so \(0\) loses to \(10\).
\item
  \textbf{Bueno de Mesquita's expected-utility model.} The game tree, component utilities, and risk-neutral formulas come from \cite{BdM1985,BdM1997,BdMStokman1994}; all formulas used by Preana are defined directly in Lean here.
\item
  \textbf{Karimi and Rahimi (2024).} The subsequent BDM-based formulation in \cite{KarimiRahimi2024} already adopts the absolute-support denominator in \(p_{ij}\) (eqs. (10)--(11)), the sum-of-distances improvement and worsening bases on normalized positions (eqs. (16)--(17)), and the absolute-utility comparison \(|EU_{ij}^i| \gtrless |EU_{ji}^j|\) for mixed-sign offer categories (Section 2.6, Figure 4). It sets \(Q = 1\) and uses the static BDM risk formula (eqs. (12)--(13)) rather than Eftekhari and Rahimi's Eq. (7) reinforcement-learning rule.
\end{itemize}

\subsection{Scope and limitations}\label{scope-and-limitations}

\begin{itemize}
\item
  The library formalizes the static mathematical definitions, algebraic and order-theoretic properties, and exact initial statistics of the three case studies. Full multi-round convergence of positions and capabilities across all stakeholder pairs is not formalized because the paper leaves several tie-breaking, capability-update, and position-movement details underspecified.
\item
  Where the 2014 printed formulas leave their intended ranges (D4 Eq. 4, D5 \(Q\), D8 \(U_{bi}\), D14 Eq. 7), both the 2014 printed formula and the refined bounded variant are formalized side by side, with counterexamples to the 2014 printed formulas and theorems for the refined variants. For D4, D8, and D10, the refined formulas align with Karimi and Rahimi (2024) \cite{KarimiRahimi2024}, while the formal proofs, boundary conventions, refined \(Q\), Eq. (7) trajectory analysis, and Case Study 1--3 decision comparisons are proved here.
\item
  Exact rational verification of the initial weighted medians of the three case studies, including the Table 1 versus Table 2 discrepancy on MILITARY's initial position.
\end{itemize}

\subsection{Provenance, AI tooling, and paraphrase notice}\label{provenance-ai-tooling-and-paraphrase-notice}

\textbf{Provenance.} None of the papers' authors was contacted. Lars Warren Ericson (Catskills Research Company) directed the formalization, verification, and writeup, and takes responsibility for this report.

\textbf{AI tools used.} The AI assistant Grok Bot (grok-bot) \cite{ai-grok-bot} wrote the AI paraphrase \texttt{source\_\allowbreak{}paraphrase.\allowbreak{}md}, the Lean 4 library, the boundary analyses, robustness extensions, decision-impact theorems, the exact rational case-study checks, and this report, including the green AI-paraphrase boxes and the mathematical-English translations of every Lean declaration.

\textbf{Copyright, license, and paraphrase notice.} No copy of Eftekhari and Rahimi (2014) or Karimi and Rahimi (2024) and no verbatim quotation or excerpt from either article or from any other third-party publication is included in this repository. Both articles are cited only by bibliographic reference: \emph{Natural Science} 6(13) (2014), 1108--1121, DOI \href{https://doi.org/10.4236/ns.2014.613099}{10.4236/ns.2014.613099} \cite{EftekhariRahimi2014}, and \emph{International Journal of Intelligence Science} 14(1) (2024), 22--47, DOI \href{https://doi.org/10.4236/ijis.2024.141002}{10.4236/ijis.2024.141002} \cite{KarimiRahimi2024}. The green boxes throughout this report quote the AI-written mathematical-English paraphrase in \texttt{source\_\allowbreak{}paraphrase.\allowbreak{}md}, cited by item ID. The LaTeX preamble reproduces the third-party Lean 4 listing style \texttt{lstlean.\allowbreak{}tex} by Jeremy Avigad, Assia Mahboubi, and Olivier Verdier (vendored from \texttt{lean4/\allowbreak{}doc/\allowbreak{}latex/\allowbreak{}lstlean.\allowbreak{}tex} under the Apache License, Version 2.0; a full copy of that license is included in \texttt{anc/\allowbreak{}LICENSE-lstlean.\allowbreak{}txt}). With the explicit exception of \texttt{lstlean.\allowbreak{}tex}, all Lean 4 code, scripts, writeup sources, and \texttt{Bargaining.\allowbreak{}pdf} in this repository are original work licensed under the Apache License, Version 2.0, copyright 2026 Lars Warren Ericson (Catskills Research Company).

\clearpage
\section{Model Input and the Weighted Median Voter}\label{model-input-and-the-weighted-median-voter}

The model input consists of three arrays per stakeholder: ideal position, capability, and salience (D1). Pairwise votes weighted by capability and salience (D2, Eq. 1) define each player's total support, and the median voter (D3) is the position preferred by more votes. This chapter covers the profile structure, the vote definitions, and the results T1-T4, including Preana's weighted aggregate-distance analogue of Black's median voter theorem and the existence of a weighted median among the players' positions.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section1-2962df5043.png}
\caption{Declaration dependency graph for Model Input and the Weighted Median Voter}
\end{figure}

\subsection{Stakeholder profiles, pairwise votes, and the weighted median voter}\label{stakeholder-profiles-pairwise-votes-and-the-weighted-median-voter}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D1: Stakeholder Game Profile}
A stakeholder profile with \(n\) players (\(i \in \{0, \dots, n-1\}\)) consists of three real-valued vectors: - ideal positions \(x_i \in \mathbb{R}\) on a one-dimensional continuum, - capabilities (weights of power) \(c_i \ge 0\), - issue saliences \(s_i \in [0, 1]\).

The effective voting weight of player \(i\) is \(w_i = c_i s_i \ge 0\), and the total weight is \(W = \sum_{i} w_i\). For a non-degenerate profile with \(x_{\max} > x_{\min}\), the issue span is \(\Delta = x_{\max} - x_{\min} > 0\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D2: Pairwise Support and Total Support (Eq. 1)}
Given a profile with positive span \(\Delta > 0\), player \(k\)'s pairwise support for position \(x_j\) over position \(x_m\) is \[v_k^{jm} = c_k s_k \cdot \frac{|x_k - x_m| - |x_k - x_j|}{\Delta}.\] The aggregate pairwise vote for \(j\) over \(m\) is \(v^{jm} = \sum_{k} v_k^{jm}\), and player \(j\)'s total support across all opponents is \(\operatorname{TotalSupport}(j) =\allowbreak \sum_{m} v^{jm}\). The unnormalized pairwise vote is \(\tilde{v}^{jm} =\allowbreak \sum_k w_k (|x_k - x_m| - |x_k - x_j|) =\allowbreak \Delta \cdot v^{jm}\).

Zero-span convention: the quotient is undefined when \(\Delta = 0\); Lean's totalized division then returns \(0\) for every normalized vote and every total support.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D3: Weighted Median and Condorcet Winner}
A real number \(\mu \in \mathbb{R}\) is a weighted median of positions \(x_0, \dots, x_{n-1}\) with nonnegative weights \(w_0, \dots, w_{n-1}\) (total weight \(W = \sum_k w_k\)) if \[\{ \sum_{k : x_k \le \mu} w_k \ge \frac{W}{2} \quad \text{and} \quad \sum_{k : x_k \ge \mu} w_k \ge \frac{W}{2}. \}\] A position \(\mu\) is a Condorcet winner under linear-distance voting if \(\tilde{v}(\mu,\allowbreak y) =\allowbreak \sum_k w_k (|x_k - y| - |x_k - \mu|) \ge 0\) for every \(y \in \mathbb{R}\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T1: Antisymmetry of Pairwise Votes}
For any players \(j, m\), \(v^{jm} = -v^{mj}\) and \(v^{jj} = 0\) (and likewise for unnormalized votes \(\tilde{v}\)). These normalized identities hold for an arbitrary span, including \(\Delta = 0\), where Lean's totalized division returns \(0\) for every normalized vote.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T2: Equivalence of Total Support Maximization and Weighted \$L\^{}1\$ Minimization}
For a profile with \(n \ge 1\) players and \(\Delta > 0\), player \(j\) maximizes \(\operatorname{TotalSupport}(j)\) if and only if \(x_j\) minimizes the weighted \(L^1\) distance \(L_1(y) = \sum_k w_k |x_k - y|\) over players' positions.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T3: Preana's Weighted Aggregate-Distance Analogue of Black's 1D Median Voter Theorem (Condorcet Winner and \$L\^{}1\$ Optimality)}
If \(\mu \in \mathbb{R}\) is a weighted median of \((x, w)\) with \(w_k \ge 0\), then: 1. \(\mu\) is a Condorcet winner: \(\sum_k w_k (|x_k - y| - |x_k - \mu|) \ge 0\) for every \(y \in \mathbb{R}\). 2. \(\mu\) globally minimizes weighted \(L^1\) distance: \(\sum_k w_k |x_k - \mu| \le \sum_k w_k |x_k - y|\) for every \(y \in \mathbb{R}\). 3. Consequently, any player \(j\) whose position \(x_j\) is a weighted median maximizes \(\operatorname{TotalSupport}(j)\) among all players.

The pairwise comparison is Preana's weighted aggregate-distance rule: it uses the sum of weighted distance differences \(\tilde v\), not weighted majority counts, so it differs from weighted majority voting. Comparing positions \(0\) and \(10\), a voter of weight \(2\) at position \(4\) and a voter of weight \(1\) at position \(10\): weighted majority prefers \(0\) (\(2\) versus \(1\)), but the aggregate-distance score \(\tilde v(0,\allowbreak 10) =\allowbreak 2 \cdot (6 - 4) - 1 \cdot (10 - 0) =\allowbreak -6 < 0\), so \(0\) loses to \(10\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T4: Existence of a Weighted Median Among Player Positions}
For any finite nonempty set of players with nonnegative weights \(w_k \ge 0\), there exists a player \(j\) whose position \(x_j\) is a weighted median.
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Bargaining/\allowbreak{}Basic.\allowbreak{}lean} (generated by Grok Bot (grok-bot); every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} A profile bundles positions, capabilities, and saliences as functions \(\operatorname{Fin} n \to \mathbb{R}\) together with the proofs \(c_i \ge 0\), \(s_i \ge 0\), and \(s_i \le 1\); weights \(w_i = c_i s_i\) are therefore nonnegative. The issue span \(\Delta\) is an explicit parameter \texttt{span} of \texttt{pairwise\allowbreak{}Vote} and \texttt{total\allowbreak{}Support}, not computed from the profile. Division by the span uses Lean's totalized division: for an arbitrary span, including \(\operatorname{span} = 0\), the normalized antisymmetry, self-vote, and total-support identities (\texttt{pairwiseVote\textbackslash{}\_antisymm}, \texttt{pairwiseVote\textbackslash{}\_self}, \texttt{totalSupport\textbackslash{}\_eq}) hold, and a zero span makes every normalized vote and every total support \(0\), where the paper's quotient is undefined. The ordering and maximization results \texttt{totalSupport\textbackslash{}\_le\textbackslash{}\_iff\textbackslash{}\_weightedL1\textbackslash{}\_ge} and \texttt{weightedMedian\textbackslash{}\_maximizes\textbackslash{}\_totalSupport} assume \(0 < \operatorname{span}\). The Condorcet comparison is Preana's weighted aggregate-distance rule, which uses the sum of weighted distance differences rather than weighted majority counts. The weighted median is defined for an arbitrary real \(\mu\), not only at player positions, and \texttt{Is\allowbreak{}Condorcet\allowbreak{}Winner} quantifies over every real alternative \(y\).

\textbf{Structure} (\texttt{Profile}). A stakeholder profile with \(n\) players: functions \(\operatorname{pos},\allowbreak \operatorname{cap},\allowbreak \operatorname{sal} : \operatorname{Fin} n \to \mathbb{R}\) giving each player's position \(x_i\), capability \(c_i\), and salience \(s_i\), together with proofs that \(0 \le c_i\), \(0 \le s_i\), and \(s_i \le 1\) for every \(i\).

\textbf{Definition} (\texttt{Profile.\allowbreak{}weight}). The effective voting weight of player \(i\) in a profile \(p\): \(w_i = c_i s_i\).

\textbf{Theorem} (\texttt{Profile.\allowbreak{}weight\_\allowbreak{}nonneg}). For every profile \(p\) and every player \(i\), \(0 \le w_i\).

\textbf{Definition} (\texttt{Profile.\allowbreak{}total\allowbreak{}Weight}). The total voting weight \(W = \sum_{i} w_i\) of a profile.

\textbf{Theorem} (\texttt{Profile.\allowbreak{}total\allowbreak{}Weight\_\allowbreak{}nonneg}). For every profile \(p\), \(0 \le W\).

\textbf{Definition} (\texttt{weighted\allowbreak{}L1}). The weighted \(L^1\) distance of a real position \(y\) from the players' positions: \(\sum_k w_k \, |x_k - y|\).

\textbf{Definition} (\texttt{unnorm\allowbreak{}Pairwise\allowbreak{}Vote}). The unnormalized pairwise vote for position \(y\) over position \(z\): \(\tilde{v}(y,\allowbreak z) =\allowbreak \sum_k w_k \,\allowbreak (|x_k - z| - |x_k - y|)\).

\textbf{Definition} (\texttt{pairwise\allowbreak{}Vote}). The pairwise vote of player \(j\) over player \(m\) (Eq. 1): \(v^{jm} =\allowbreak \tilde{v}(x_j,\allowbreak x_m) / \operatorname{span}\), where \(\operatorname{span}\) is the span parameter \(\Delta\).

\textbf{Definition} (\texttt{total\allowbreak{}Support}). The total support of player \(j\): \(\operatorname{TotalSupport}(j) =\allowbreak \sum_m v^{jm}\), summing over all players \(m\), including \(m = j\).

\textbf{Definition} (\texttt{Is\allowbreak{}Weighted\allowbreak{}Median}). A real number \(\mu\) is a weighted median of the profile if \(\{ \sum_{k : x_k \le \mu} w_k \ge W/2 \}\) and \(\{ \sum_{k : \mu \le x_k} w_k \ge W/2 \}\).

\textbf{Definition} (\texttt{Is\allowbreak{}Condorcet\allowbreak{}Winner}). A real number \(\mu\) is a Condorcet winner under linear-distance voting if \(0 \le \tilde{v}(\mu, y)\) for every real \(y\).

\textbf{Theorem} (\texttt{unnorm\allowbreak{}Pairwise\allowbreak{}Vote\_\allowbreak{}antisymm}). For every profile and all real \(y, z\), \(\tilde{v}(y, z) = -\tilde{v}(z, y)\).

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Vote\_\allowbreak{}antisymm}). For every profile, every span parameter, and all players \(j, m\), \(v^{jm} = -v^{mj}\).

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Vote\_\allowbreak{}self}). For every profile, every span parameter, and every player \(j\), \(v^{jj} = 0\).

\textbf{Theorem} (\texttt{unnorm\allowbreak{}Pairwise\allowbreak{}Vote\_\allowbreak{}eq\_\allowbreak{}sub\_\allowbreak{}weighted\allowbreak{}L1}). For every profile and all real \(y, z\), \(\tilde{v}(y, z) = L_1(z) - L_1(y)\), where \(L_1\) is the weighted \(L^1\) distance.

\textbf{Theorem} (\texttt{total\allowbreak{}Support\_\allowbreak{}eq}). For every profile, span parameter, and player \(j\), \(\allowbreak\operatorname{TotalSupport}(j) =\allowbreak \bigl(\sum_m L_1(x_m) - n \,\allowbreak L_1(x_j)\bigr) / \operatorname{span}\).

\textbf{Theorem} (\texttt{total\allowbreak{}Support\_\allowbreak{}le\_\allowbreak{}iff\_\allowbreak{}weighted\allowbreak{}L1\_\allowbreak{}ge}). If \(0 < n\) and \(0 < \operatorname{span}\), then for all players \(j_1, j_2\), \(\operatorname{TotalSupport}(j_1) \le \operatorname{TotalSupport}(j_2)\) if and only if \(L_1(x_{j_2}) \le L_1(x_{j_1})\).

\textbf{Theorem} (\texttt{weighted\allowbreak{}Median\_\allowbreak{}is\allowbreak{}Condorcet\allowbreak{}Winner}). If \(\mu \in \mathbb{R}\) is a weighted median of the profile, then \(\mu\) is a Condorcet winner: \(0 \le \tilde{v}(\mu, y)\) for every real \(y\).

\textbf{Theorem} (\texttt{weighted\allowbreak{}Median\_\allowbreak{}minimizes\_\allowbreak{}L1}). If \(\mu \in \mathbb{R}\) is a weighted median of the profile, then \(L_1(\mu) \le L_1(y)\) for every real \(y\).

\textbf{Theorem} (\texttt{weighted\allowbreak{}Median\_\allowbreak{}maximizes\_\allowbreak{}total\allowbreak{}Support}). If \(0 < n\), \(0 < \operatorname{span}\), and the position \(x_j\) of player \(j\) is a weighted median, then \(\operatorname{TotalSupport}(m) \le \operatorname{TotalSupport}(j)\) for every player \(m\).

\textbf{Theorem} (\texttt{exists\_\allowbreak{}weighted\allowbreak{}Median\_\allowbreak{}player}). If \(0 < n\), then there exists a player \(j\) whose position \(x_j\) is a weighted median of the profile.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining/Basic.lean}{Bargaining/Basic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

open scoped BigOperators Classical

namespace Bargaining

/-!
#### Model Input and Median Voter (`Bargaining/Basic.lean`)

Formalizes items `D1`, `D2`, `D3`, and `T1`–`T4` from `source_paraphrase.md`.
-/

/--
`D1`: Stakeholder game profile.
Paraphrase: "A stakeholder profile with n players consists of three real-valued vectors:
ideal positions x_i ∈ ℝ on a one-dimensional continuum, capabilities c_i ≥ 0, and
issue saliences s_i ∈ [0, 1]."
-/
structure Profile (n : ℕ) where
  pos : Fin n → ℝ
  cap : Fin n → ℝ
  sal : Fin n → ℝ
  cap_nonneg : ∀ i, 0 ≤ cap i
  sal_nonneg : ∀ i, 0 ≤ sal i
  sal_le_one : ∀ i, sal i ≤ 1

/-- Effective voting weight w_i = c_i * s_i of player i. -/
def Profile.weight {n : ℕ} (p : Profile n) (i : Fin n) : ℝ :=
  p.cap i * p.sal i

theorem Profile.weight_nonneg {n : ℕ} (p : Profile n) (i : Fin n) :
    0 ≤ p.weight i :=
  mul_nonneg (p.cap_nonneg i) (p.sal_nonneg i)

/-- Total voting weight W = ∑_i c_i * s_i. -/
def Profile.totalWeight {n : ℕ} (p : Profile n) : ℝ :=
  ∑ i : Fin n, p.weight i

theorem Profile.totalWeight_nonneg {n : ℕ} (p : Profile n) :
    0 ≤ p.totalWeight :=
  Finset.sum_nonneg (fun i _ => p.weight_nonneg i)

/-- Weighted L¹ distance ∑_k w_k * |x_k - y| from a candidate position y. -/
def weightedL1 {n : ℕ} (p : Profile n) (y : ℝ) : ℝ :=
  ∑ k : Fin n, p.weight k * |p.pos k - y|

/-- Unnormalized pairwise vote ∑_k w_k * (|x_k - z| - |x_k - y|) for y over z. -/
def unnormPairwiseVote {n : ℕ} (p : Profile n) (y z : ℝ) : ℝ :=
  ∑ k : Fin n, p.weight k * (|p.pos k - z| - |p.pos k - y|)

/--
`D2`: Pairwise vote v^{jm} (Eq. 1).
Paraphrase: "Player k's pairwise support for position x_j over position x_m is
c_k s_k (|x_k - x_m| - |x_k - x_j|) / Δ, and the aggregate pairwise vote is v^{jm} = ∑_k v_k^{jm}."
-/
noncomputable def pairwiseVote {n : ℕ} (p : Profile n) (span : ℝ) (j m : Fin n) : ℝ :=
  unnormPairwiseVote p (p.pos j) (p.pos m) / span

/--
`D2`: Total support of player j across all opponents.
Paraphrase: "Player j's total support across all opponents is TotalSupport(j) = ∑_m v^{jm}."
-/
noncomputable def totalSupport {n : ℕ} (p : Profile n) (span : ℝ) (j : Fin n) : ℝ :=
  ∑ m : Fin n, pairwiseVote p span j m

/--
`D3`: Weighted median position.
Paraphrase: "A real number μ ∈ ℝ is a weighted median of positions x_0, ..., x_{n-1} with
nonnegative weights w_0, ..., w_{n-1} if ∑_{k : x_k ≤ μ} w_k ≥ W/2 and
∑_{k : x_k ≥ μ} w_k ≥ W/2."
-/
def IsWeightedMedian {n : ℕ} (p : Profile n) (μ : ℝ) : Prop :=
  (∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ μ), p.weight k) ≥ p.totalWeight / ((2 : ℕ) : ℝ) ∧
  (∑ k ∈ Finset.univ.filter (fun k => μ ≤ p.pos k), p.weight k) ≥ p.totalWeight / ((2 : ℕ) : ℝ)

/--
`D3`: Condorcet winner under linear-distance voting.
Paraphrase: "A position μ is a Condorcet winner under linear-distance voting if
(μ, y) = ∑_k w_k (|x_k - y| - |x_k - μ|) ≥ 0 for every y ∈ ℝ."
-/
def IsCondorcetWinner {n : ℕ} (p : Profile n) (μ : ℝ) : Prop :=
  ∀ y : ℝ, 0 ≤ unnormPairwiseVote p μ y

/--
`T1`: Antisymmetry of unnormalized pairwise votes.
Paraphrase: "For any positions y, z, (y, z) = -(z, y)."
-/
theorem unnormPairwiseVote_antisymm {n : ℕ} (p : Profile n) (y z : ℝ) :
    unnormPairwiseVote p y z = -unnormPairwiseVote p z y := by
  unfold unnormPairwiseVote
  rw [← Finset.sum_neg_distrib]
  refine Finset.sum_congr rfl fun k _ => ?_
  ring

/-- `T1`: Antisymmetry of pairwise votes v^{jm} = -v^{mj}. -/
theorem pairwiseVote_antisymm {n : ℕ} (p : Profile n) (span : ℝ) (j m : Fin n) :
    pairwiseVote p span j m = -pairwiseVote p span m j := by
  unfold pairwiseVote
  rw [unnormPairwiseVote_antisymm, neg_div]

/-- `T1`: Self-vote is zero, v^{jj} = 0. -/
theorem pairwiseVote_self {n : ℕ} (p : Profile n) (span : ℝ) (j : Fin n) :
    pairwiseVote p span j j = 0 := by
  unfold pairwiseVote unnormPairwiseVote
  simp

theorem unnormPairwiseVote_eq_sub_weightedL1 {n : ℕ} (p : Profile n) (y z : ℝ) :
    unnormPairwiseVote p y z = weightedL1 p z - weightedL1 p y := by
  unfold unnormPairwiseVote weightedL1
  rw [← Finset.sum_sub_distrib]
  refine Finset.sum_congr rfl fun k _ => ?_
  ring

theorem totalSupport_eq {n : ℕ} (p : Profile n) (span : ℝ) (j : Fin n) :
    totalSupport p span j =
      ((∑ m : Fin n, weightedL1 p (p.pos m)) - (n : ℝ) * weightedL1 p (p.pos j)) / span := by
  unfold totalSupport pairwiseVote
  rw [← Finset.sum_div]
  congr 1
  simp_rw [unnormPairwiseVote_eq_sub_weightedL1]
  rw [Finset.sum_sub_distrib, Finset.sum_const, Finset.card_univ, Fintype.card_fin, nsmul_eq_mul]

/--
`T2`: Equivalence of total support maximization and weighted L¹ minimization.
Paraphrase: "For a profile with n ≥ 1 players and Δ > 0, player j maximizes TotalSupport(j)
if and only if x_j minimizes the weighted L¹ distance L₁(y) = ∑_k w_k |x_k - y| over players'
positions."
-/
theorem totalSupport_le_iff_weightedL1_ge {n : ℕ} (hn : 0 < n) (p : Profile n)
    {span : ℝ} (hspan : 0 < span) (j₁ j₂ : Fin n) :
    totalSupport p span j₁ ≤ totalSupport p span j₂ ↔
      weightedL1 p (p.pos j₂) ≤ weightedL1 p (p.pos j₁) := by
  rw [totalSupport_eq, totalSupport_eq, div_le_div_iff_of_pos_right hspan]
  have hn' : (0 : ℝ) < (n : ℝ) := Nat.cast_pos.mpr hn
  constructor
  · intro h
    nlinarith
  · intro h
    nlinarith

/--
`T3`: Black's 1D Median Voter Theorem (Condorcet winner).
Paraphrase: "If μ ∈ ℝ is a weighted median of (x, w) with w_k ≥ 0, then μ is a Condorcet
winner: ∑_k w_k (|x_k - y| - |x_k - μ|) ≥ 0 for every y ∈ ℝ."
-/
theorem weightedMedian_isCondorcetWinner {n : ℕ} (p : Profile n) {μ : ℝ}
    (hμ : IsWeightedMedian p μ) : IsCondorcetWinner p μ := by
  intro y
  rcases lt_trichotomy y μ with hlt | rfl | hgt
  · -- Case y < μ: split into {μ ≤ pos k} and {pos k < μ}
    unfold unnormPairwiseVote
    rw [← Finset.sum_filter_add_sum_filter_not Finset.univ (fun k : Fin n => μ ≤ p.pos k)]
    have h1 :
        ∑ k ∈ Finset.univ.filter (fun k => μ ≤ p.pos k),
          p.weight k * (|p.pos k - y| - |p.pos k - μ|) =
        (μ - y) * ∑ k ∈ Finset.univ.filter (fun k => μ ≤ p.pos k), p.weight k := by
      rw [Finset.mul_sum]
      refine Finset.sum_congr rfl fun k hk => ?_
      have hkx : μ ≤ p.pos k := (Finset.mem_filter.mp hk).2
      rw [abs_of_nonneg (by linarith), abs_of_nonneg (by linarith)]
      ring
    have h2 :
        -(μ - y) * ∑ k ∈ Finset.univ.filter (fun k => ¬ μ ≤ p.pos k), p.weight k ≤
        ∑ k ∈ Finset.univ.filter (fun k => ¬ μ ≤ p.pos k),
          p.weight k * (|p.pos k - y| - |p.pos k - μ|) := by
      rw [Finset.mul_sum]
      refine Finset.sum_le_sum fun k _ => ?_
      have htri : |p.pos k - μ| ≤ |p.pos k - y| + |y - μ| := abs_sub_le (p.pos k) y μ
      have habs : |y - μ| = μ - y := by rw [abs_of_neg (by linarith)]; ring
      have hdiff : -(μ - y) ≤ |p.pos k - y| - |p.pos k - μ| := by linarith
      have hw := p.weight_nonneg k
      nlinarith
    have hsplit :
        (∑ k ∈ Finset.univ.filter (fun k => μ ≤ p.pos k), p.weight k) +
        (∑ k ∈ Finset.univ.filter (fun k => ¬ μ ≤ p.pos k), p.weight k) = p.totalWeight := by
      exact Finset.sum_filter_add_sum_filter_not Finset.univ (fun k : Fin n => μ ≤ p.pos k) p.weight
    have hmed : p.totalWeight / 2 ≤ ∑ k ∈ Finset.univ.filter (fun k => μ ≤ p.pos k), p.weight k :=
      hμ.2
    nlinarith
  · -- Case y = μ
    unfold unnormPairwiseVote
    simp
  · -- Case μ < y: split into {pos k ≤ μ} and {μ < pos k}
    unfold unnormPairwiseVote
    rw [← Finset.sum_filter_add_sum_filter_not Finset.univ (fun k : Fin n => p.pos k ≤ μ)]
    have h1 :
        ∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ μ),
          p.weight k * (|p.pos k - y| - |p.pos k - μ|) =
        (y - μ) * ∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ μ), p.weight k := by
      rw [Finset.mul_sum]
      refine Finset.sum_congr rfl fun k hk => ?_
      have hkx : p.pos k ≤ μ := (Finset.mem_filter.mp hk).2
      rw [abs_of_nonpos (by linarith), abs_of_nonpos (by linarith)]
      ring
    have h2 :
        -(y - μ) * ∑ k ∈ Finset.univ.filter (fun k => ¬ p.pos k ≤ μ), p.weight k ≤
        ∑ k ∈ Finset.univ.filter (fun k => ¬ p.pos k ≤ μ),
          p.weight k * (|p.pos k - y| - |p.pos k - μ|) := by
      rw [Finset.mul_sum]
      refine Finset.sum_le_sum fun k _ => ?_
      have htri : |p.pos k - μ| ≤ |p.pos k - y| + |y - μ| := abs_sub_le (p.pos k) y μ
      have habs : |y - μ| = y - μ := abs_of_pos (by linarith)
      have hdiff : -(y - μ) ≤ |p.pos k - y| - |p.pos k - μ| := by linarith
      have hw := p.weight_nonneg k
      nlinarith
    have hsplit :
        (∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ μ), p.weight k) +
        (∑ k ∈ Finset.univ.filter (fun k => ¬ p.pos k ≤ μ), p.weight k) = p.totalWeight := by
      exact Finset.sum_filter_add_sum_filter_not Finset.univ (fun k : Fin n => p.pos k ≤ μ) p.weight
    have hmed : p.totalWeight / 2 ≤ ∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ μ), p.weight k :=
      hμ.1
    nlinarith

/--
`T3`: Weighted median globally minimizes weighted L¹ distance.
Paraphrase: "μ globally minimizes weighted L¹ distance: ∑_k w_k |x_k - μ| ≤ ∑_k w_k |x_k - y|
for every y ∈ ℝ."
-/
theorem weightedMedian_minimizes_L1 {n : ℕ} (p : Profile n) {μ : ℝ}
    (hμ : IsWeightedMedian p μ) (y : ℝ) :
    weightedL1 p μ ≤ weightedL1 p y := by
  have h := weightedMedian_isCondorcetWinner p hμ y
  rw [unnormPairwiseVote_eq_sub_weightedL1] at h
  linarith

/--
`T3`: Any player whose position is a weighted median maximizes TotalSupport.
Paraphrase: "Consequently, any player j whose position x_j is a weighted median maximizes
TotalSupport(j) among all players."
-/
theorem weightedMedian_maximizes_totalSupport {n : ℕ} (hn : 0 < n) (p : Profile n)
    {span : ℝ} (hspan : 0 < span) {j : Fin n} (hj : IsWeightedMedian p (p.pos j))
    (m : Fin n) :
    totalSupport p span m ≤ totalSupport p span j := by
  rw [totalSupport_le_iff_weightedL1_ge hn p hspan]
  exact weightedMedian_minimizes_L1 p hj (p.pos m)

/--
`T4`: Existence of a weighted median among player positions.
Paraphrase: "For any finite nonempty set of players with nonnegative weights w_k ≥ 0,
there exists a player j whose position x_j is a weighted median."
-/
theorem exists_weightedMedian_player {n : ℕ} (hn : 0 < n) (p : Profile n) :
    ∃ j : Fin n, IsWeightedMedian p (p.pos j) := by
  haveI : Nonempty (Fin n) := ⟨⟨0, hn⟩⟩
  let S : Finset (Fin n) :=
    Finset.univ.filter (fun j =>
      p.totalWeight / 2 ≤ ∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ p.pos j), p.weight k)
  have hS_ne : S.Nonempty := by
    obtain ⟨jmax, _, hjmax⟩ := Finset.exists_max_image Finset.univ p.pos Finset.univ_nonempty
    refine ⟨jmax, Finset.mem_filter.mpr ⟨Finset.mem_univ _, ?_⟩⟩
    have hfilt : Finset.univ.filter (fun k : Fin n => p.pos k ≤ p.pos jmax) = Finset.univ := by
      ext k
      simp [hjmax k (Finset.mem_univ k)]
    rw [hfilt]
    have hw := p.totalWeight_nonneg
    unfold Profile.totalWeight at hw ⊢
    linarith
  obtain ⟨j0, hj0S, hj0min⟩ := Finset.exists_min_image S p.pos hS_ne
  refine ⟨j0, (Finset.mem_filter.mp hj0S).2, ?_⟩
  let L : Finset (Fin n) := Finset.univ.filter (fun k => p.pos k < p.pos j0)
  have hsplit :
      (∑ k ∈ Finset.univ.filter (fun k => p.pos j0 ≤ p.pos k), p.weight k) +
      (∑ k ∈ Finset.univ.filter (fun k => ¬ p.pos j0 ≤ p.pos k), p.weight k) = p.totalWeight :=
    Finset.sum_filter_add_sum_filter_not Finset.univ (fun k : Fin n => p.pos j0 ≤ p.pos k) p.weight
  have hLeq : Finset.univ.filter (fun k : Fin n => ¬ p.pos j0 ≤ p.pos k) = L := by
    ext k
    simp [L, not_le]
  rw [hLeq] at hsplit
  by_cases hL : L.Nonempty
  · obtain ⟨kmax, hkmaxL, hkmax⟩ := Finset.exists_max_image L p.pos hL
    have hkmax_not_S : kmax ∉ S := by
      intro hmem
      have h1 := hj0min kmax hmem
      have h2 := (Finset.mem_filter.mp hkmaxL).2
      linarith
    have hlt : ∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ p.pos kmax), p.weight k <
        p.totalWeight / 2 := by
      by_contra hge
      push Not at hge
      exact hkmax_not_S (Finset.mem_filter.mpr ⟨Finset.mem_univ _, hge⟩)
    have hL_eq : L = Finset.univ.filter (fun k => p.pos k ≤ p.pos kmax) := by
      ext k
      simp only [L, Finset.mem_filter, Finset.mem_univ, true_and]
      constructor
      · intro hk
        exact hkmax k (Finset.mem_filter.mpr ⟨Finset.mem_univ _, hk⟩)
      · intro hk
        have hkm := (Finset.mem_filter.mp hkmaxL).2
        linarith
    rw [hL_eq] at hsplit
    linarith
  · rw [Finset.not_nonempty_iff_eq_empty] at hL
    rw [hL, Finset.sum_empty, add_zero] at hsplit
    have hw := p.totalWeight_nonneg
    linarith

end Bargaining
\end{lstlisting}

\clearpage
\section{Success, Status-Quo, and Positive-Change Probabilities}\label{success-status-quo-and-positive-change-probabilities}

The probability of success \(P\) (D4, Eq. 4), the probability of status quo \(Q\) (D5), and the probability of positive change \(T\) (D6). The 2014 printed formulas for \(P\) and \(Q\) can leave \([0, 1]\), as explicit counterexamples show (T5, T7). The refined absolute-support denominator for \(P\) matches Karimi and Rahimi (2024), eqs. (10)-(11) \cite{KarimiRahimi2024}, and both refined \(P\) and refined \(Q\) (whereas Karimi and Rahimi 2024 fix \(Q = 1\)) are proved in Lean to lie in \([0, 1]\) (T6, T8); \(T\) is shown to take values in \(\{0, 1\}\) and to characterize when a move of the challenged player toward the median brings it closer (T9).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section2-c2fde2d9c6.png}
\caption{Declaration dependency graph for Success, Status-Quo, and Positive-Change Probabilities}
\end{figure}

\subsection{Success, status-quo, and positive-change probabilities}\label{success-status-quo-and-positive-change-probabilities-1}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D4: Probability of Success \$P\$ (Printed 2014 Eq. 4 vs. Refined Absolute-Support Denominator)}
Let \(a_k(i,\allowbreak j) =\allowbreak c_k s_k (|x_k - x_j| - |x_k - x_i|)\) be player \$k
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T5: Counterexample to Printed Probability of Success (Eq. 4)}
The paper claims the printed formula \(P_{\mathrm{printed}}(i, j)\) always lies in \([0, 1]\). This is false: - With two players having \(c = (2, 1)\), \(s = (1, 1)\), \(x = (0, 1)\), \(P_{\mathrm{printed}}(0, 1) = 2 > 1\). - With \(c = (1, 2)\), \(s = (1, 1)\), \(x = (0, 1)\), \(P_{\mathrm{printed}}(0, 1) = -1 < 0\). - With \(c = (1, 1)\), \(s = (1, 1)\), \(x = (0, 1)\), the printed denominator is \(0\) despite nonzero support.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T6: Refined Probability of Success Bounds and Complementarity}
With absolute values in the denominator, \(P_{\mathrm{ref}}(i, j) \in [0, 1]\) for every profile, including when the denominator \(\sum_k |a_k(i, j)|\) is zero. Moreover, whenever \(\sum_k |a_k(i, j)| > 0\), \(P_{\mathrm{ref}}(i,\allowbreak j) + P_{\mathrm{ref}}(j,\allowbreak i) =\allowbreak 1\).

Zero-denominator convention: when \(\sum_k |a_k(i, j)| = 0\), which happens for distinct players with the same position or when all voting weights are zero, the mathematical quotient is undefined. Lean's totalized division returns \(0\) for both \(P_{\mathrm{ref}}(i, j)\) and \(P_{\mathrm{ref}}(j, i)\), so the range bound \([0, 1]\) holds there but \(P_{\mathrm{ref}}(i,\allowbreak j) + P_{\mathrm{ref}}(j,\allowbreak i) =\allowbreak 0\). Complementarity \(P_{\mathrm{ref}}(i,\allowbreak j) + P_{\mathrm{ref}}(j,\allowbreak i) =\allowbreak 1\) requires the positive-denominator hypothesis \(\sum_k |a_k(i, j)| > 0\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D5: Probability of Status Quo \$Q\$ (Printed vs. Refined Section 2.5)}
Given saliences \(S_k \in [0, 1]\) and win probabilities \(P_k \in [0, 1]\) against third parties \(k \notin \{i, j\}\): - \textbf{Printed formula:} \(Q_{\mathrm{printed}}(i,\allowbreak j) =\allowbreak \prod_{k \neq i,\,\allowbreak k \neq j} (P_k + (1 - S_k))\). - \textbf{Refined formula:} \(Q_{\mathrm{ref}}(i,\allowbreak j) =\allowbreak \prod_{k \neq i,\,\allowbreak k \neq j} (S_k P_k + (1 - S_k))\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T7: Counterexample to Printed Probability of Status Quo}
The printed formula \(Q_{\mathrm{printed}}\) is not bounded by \(1\) even when all \(P_k, S_k \in [0, 1]\). With three players and third-party values \(S_2 = 1/2\), \(P_2 = 4/5\), \(Q_{\mathrm{printed}}(0, 1) = 13/10 > 1\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T8: Refined Probability of Status Quo Lies in \$[0, 1]\$}
If \(S_k \in [0, 1]\) and \(P_k \in [0, 1]\) for every \(k \notin \{i, j\}\), then \(0 \le Q_{\mathrm{ref}}(i, j) \le 1\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D6: Probability of Positive Change \$T\$ (Section 2.6)}
When player \(i\) does not challenge player \(j\) and \(j\) moves toward the median voter \(\mu\), \(T(x_i, x_j, \mu) = 1\) if \((x_i - x_j)(\mu - x_j) > 0\) (i.e., \(x_i\) and \(\mu\) lie on the same side of \(x_j\)) and \(T(x_i, x_j, \mu) = 0\) otherwise.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T9: Characterization of Positive Change \$T\$}
For all \(x_i, x_j, \mu \in \mathbb{R}\), \(T(x_i, x_j, \mu) \in \{0, 1\}\). Whenever \(x_j \neq \mu\) and \(x_j \neq x_i\), for any step size \(\varepsilon\) with \(0 < \varepsilon < \min(|\mu - x_j|,\allowbreak |x_i - x_j|)\), shifting \(x_j\) by \(\varepsilon\) toward \(\mu\) strictly decreases \(|x_i - x_j|\) if and only if \(T(x_i, x_j, \mu) = 1\).
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Bargaining/\allowbreak{}Probabilities.\allowbreak{}lean} (generated by Grok Bot (grok-bot); every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} Both the printed and the refined formulas are formalized as separate definitions (\texttt{prob\allowbreak{}Success\allowbreak{}Printed} / \texttt{prob\allowbreak{}Success}, \texttt{prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Printed} / \texttt{prob\allowbreak{}Status\allowbreak{}Quo}). The counterexamples are existential statements over explicit profiles or parameter functions. The status-quo probabilities take the salience and success-probability functions \(S,\allowbreak P : \operatorname{Fin} n \to \mathbb{R}\) as parameters and assume \(S_k, P_k \in [0, 1]\) only for third parties \(k \ne i\), \(k \ne j\). When the refined denominator \(\sum_k |a_k(i, j)|\) is zero, which happens for distinct players with the same position or when all weights are zero, the mathematical quotient is undefined and Lean's totalized division returns \(0\) for both \(P_{\mathrm{ref}}(i, j)\) and \(P_{\mathrm{ref}}(j, i)\); the range bound of \texttt{probSuccess\textbackslash{}\_mem\textbackslash{}\_Icc} holds there, but the two values sum to \(0\). Complementarity \texttt{probSuccess\textbackslash{}\_add\textbackslash{}\_symm} assumes \(0 < \sum_k |a_k(i, j)|\).

\textbf{Definition} (\texttt{net\allowbreak{}Support}). Player \(k\)'s net support for \(i\) over \(j\): \(a_k(i,\allowbreak j) =\allowbreak w_k \,\allowbreak (|x_k - x_j| - |x_k - x_i|)\).

\textbf{Theorem} (\texttt{net\allowbreak{}Support\_\allowbreak{}antisymm}). For all players \(i, j, k\), \(a_k(i, j) = -a_k(j, i)\).

\textbf{Definition} (\texttt{prob\allowbreak{}Success\allowbreak{}Printed}). The printed all-players probability of success (Eq. 4), \(P_{\mathrm{printed}}(i, j)\), is the sum of \(a_k(i, j)\) over all players \(k\) (including \(i\) and \(j\)) with \(a_k(i, j) > 0\), divided by \(\sum_k a_k(i, j)\).

\textbf{Definition} (\texttt{prob\allowbreak{}Success}). The refined all-players probability of success, \(P_{\mathrm{ref}}(i, j)\), is the sum of \(a_k(i, j)\) over all players \(k\) (including \(i\) and \(j\)) with \(a_k(i, j) > 0\), divided by \(\sum_k |a_k(i, j)|\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Printed\_\allowbreak{}gt\_\allowbreak{}one\_\allowbreak{}counterexample}). There exist a two-player profile \(p\) and players \(i, j\) with \(1 < P_{\mathrm{printed}}(i, j)\); the witness is \(c = (2, 1)\), \(s = (1, 1)\), \(x = (0, 1)\), \(i = 0\), \(j = 1\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Printed\_\allowbreak{}neg\_\allowbreak{}counterexample}). There exist a two-player profile \(p\) and players \(i, j\) with \(P_{\mathrm{printed}}(i, j) < 0\); the witness is \(c = (1, 2)\), \(s = (1, 1)\), \(x = (0, 1)\), \(i = 0\), \(j = 1\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Printed\_\allowbreak{}zero\_\allowbreak{}denom\_\allowbreak{}counterexample}). There exist a two-player profile \(p\) and players \(i, j\) such that \(0 < \sum_k |a_k(i, j)|\) and \(\sum_k a_k(i, j) = 0\); the witness is \(c = (1, 1)\), \(s = (1, 1)\), \(x = (0, 1)\), \(i = 0\), \(j = 1\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\_\allowbreak{}mem\_\allowbreak{}Icc}). For every profile and all players \(i, j\), \(0 \le P_{\mathrm{ref}}(i, j)\) and \(P_{\mathrm{ref}}(i, j) \le 1\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\_\allowbreak{}add\_\allowbreak{}symm}). For every profile and all players \(i, j\), if \(0 < \sum_k |a_k(i, j)|\), then \(P_{\mathrm{ref}}(i,\allowbreak j) + P_{\mathrm{ref}}(j,\allowbreak i) =\allowbreak 1\).

\textbf{Definition} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Printed}). The printed status-quo probability \(Q_{\mathrm{printed}}(i, j)\) is the product of \(P_k + (1 - S_k)\) over all players \(k\) with \(k \ne i\) and \(k \ne j\), for parameter functions \(S,\allowbreak P : \operatorname{Fin} n \to \mathbb{R}\).

\textbf{Definition} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo}). The refined status-quo probability \(Q_{\mathrm{ref}}(i, j)\) is the product of \(S_k P_k + (1 - S_k)\) over all players \(k\) with \(k \ne i\) and \(k \ne j\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Printed\_\allowbreak{}gt\_\allowbreak{}one\_\allowbreak{}counterexample}). There exist \(S,\allowbreak P : \operatorname{Fin} 3 \to \mathbb{R}\) such that \(0 \le S_k \le 1\) and \(0 \le P_k \le 1\) for every \(k\), and \(1 < Q_{\mathrm{printed}}(0, 1)\); the witness is \(S = (1, 1, 1/2)\), \(P = (1/2, 1/2, 4/5)\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo\_\allowbreak{}mem\_\allowbreak{}Icc}). If \(0 \le S_k \le 1\) and \(0 \le P_k \le 1\) for every \(k\) with \(k \ne i\) and \(k \ne j\), then \(0 \le Q_{\mathrm{ref}}(i, j)\) and \(Q_{\mathrm{ref}}(i, j) \le 1\).

\textbf{Definition} (\texttt{prob\allowbreak{}Positive\allowbreak{}Change}). The probability of positive change: \(T(x_i, x_j, \mu) = 1\) if \(0 < (x_i - x_j)(\mu - x_j)\), and \(T(x_i, x_j, \mu) = 0\) otherwise.

\textbf{Theorem} (\texttt{prob\allowbreak{}Positive\allowbreak{}Change\_\allowbreak{}zero\_\allowbreak{}or\_\allowbreak{}one}). For all real \(x_i, x_j, \mu\), \(T(x_i, x_j, \mu) = 0\) or \(T(x_i, x_j, \mu) = 1\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Positive\allowbreak{}Change\_\allowbreak{}iff\_\allowbreak{}closer}). If \(x_j \ne \mu\), \(x_j \ne x_i\), \(0 < \varepsilon\), \(\varepsilon < |\mu - x_j|\), and \(\varepsilon < |x_i - x_j|\), and if \(x_j' = x_j + \varepsilon\) when \(x_j < \mu\) and \(x_j' = x_j - \varepsilon\) otherwise, then \(|x_i - x_j'| < |x_i - x_j|\) if and only if \(T(x_i, x_j, \mu) = 1\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining/Probabilities.lean}{Bargaining/Probabilities.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Bargaining.Basic

@[expose] public section

open scoped BigOperators Classical

namespace Bargaining

/-!
#### Transition Probabilities (`Bargaining/Probabilities.lean`)

Formalizes items `D4`, `T5`, `T6`, `D5`, `T7`, `T8`, `D6`, and `T9` from
`source_paraphrase.md`, including Lean counterexamples to the printed Eq. (4) and
Section 2.5 status-quo probability formulas, together with their refined versions.
-/

/-- Player k's net support a_k(i, j) = c_k s_k (|x_k - x_j| - |x_k - x_i|) for i over j. -/
def netSupport {n : ℕ} (p : Profile n) (i j k : Fin n) : ℝ :=
  p.weight k * (|p.pos k - p.pos j| - |p.pos k - p.pos i|)

theorem netSupport_antisymm {n : ℕ} (p : Profile n) (i j k : Fin n) :
    netSupport p i j k = -netSupport p j i k := by
  unfold netSupport
  ring

/--
`D4` (Printed Eq. 4): Probability of success without absolute value in the denominator.
Paraphrase: "P_printed(i, j) = (∑_{k : a_k > 0} a_k) / (∑_k a_k)."
-/
noncomputable def probSuccessPrinted {n : ℕ} (p : Profile n) (i j : Fin n) : ℝ :=
  (∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), netSupport p i j k) /
  (∑ k : Fin n, netSupport p i j k)

/--
`D4` (Refined Eq. 4): Probability of success with absolute values in the denominator.
Paraphrase: "P_ref(i, j) = (∑_{k : a_k > 0} a_k) / (∑_k |a_k|)."
-/
noncomputable def probSuccess {n : ℕ} (p : Profile n) (i j : Fin n) : ℝ :=
  (∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), netSupport p i j k) /
  (∑ k : Fin n, |netSupport p i j k|)

/--
`T5` (Counterexample 1 to printed Eq. 4): P_printed can strictly exceed 1.
Paraphrase: "With two players having c = (2, 1), s = (1, 1), x = (0, 1),
P_printed(0, 1) = 2 > 1."
-/
theorem probSuccessPrinted_gt_one_counterexample :
    ∃ (p : Profile 2) (i j : Fin 2), 1 < probSuccessPrinted p i j := by
  let p : Profile 2 := {
    pos := ![0, 1]
    cap := ![2, 1]
    sal := ![1, 1]
    cap_nonneg := by intro k; fin_cases k <;> norm_num
    sal_nonneg := by intro k; fin_cases k <;> norm_num
    sal_le_one := by intro k; fin_cases k <;> norm_num
  }
  refine ⟨p, 0, 1, ?_⟩
  unfold probSuccessPrinted netSupport Profile.weight
  rw [Fin.sum_univ_two]
  have hfilt :
      Finset.univ.filter (fun k : Fin 2 =>
        0 < p.cap k * p.sal k * (|p.pos k - p.pos 1| - |p.pos k - p.pos 0|)) = {0} := by
    ext k
    fin_cases k <;> simp [p]
  rw [hfilt, Finset.sum_singleton]
  simp [p]
  norm_num

/--
`T5` (Counterexample 2 to printed Eq. 4): P_printed can be negative.
Paraphrase: "With c = (1, 2), s = (1, 1), x = (0, 1), P_printed(0, 1) = -1 < 0."
-/
theorem probSuccessPrinted_neg_counterexample :
    ∃ (p : Profile 2) (i j : Fin 2), probSuccessPrinted p i j < 0 := by
  let p : Profile 2 := {
    pos := ![0, 1]
    cap := ![1, 2]
    sal := ![1, 1]
    cap_nonneg := by intro k; fin_cases k <;> norm_num
    sal_nonneg := by intro k; fin_cases k <;> norm_num
    sal_le_one := by intro k; fin_cases k <;> norm_num
  }
  refine ⟨p, 0, 1, ?_⟩
  unfold probSuccessPrinted netSupport Profile.weight
  rw [Fin.sum_univ_two]
  have hfilt :
      Finset.univ.filter (fun k : Fin 2 =>
        0 < p.cap k * p.sal k * (|p.pos k - p.pos 1| - |p.pos k - p.pos 0|)) = {0} := by
    ext k
    fin_cases k <;> simp [p]
  rw [hfilt, Finset.sum_singleton]
  simp [p]

/--
`T5` (Counterexample 3 to printed Eq. 4): Printed denominator vanishes despite nonzero support.
Paraphrase: "With c = (1, 1), s = (1, 1), x = (0, 1), the printed denominator is 0
despite nonzero support."
-/
theorem probSuccessPrinted_zero_denom_counterexample :
    ∃ (p : Profile 2) (i j : Fin 2),
      (0 < ∑ k : Fin 2, |netSupport p i j k|) ∧
      (∑ k : Fin 2, netSupport p i j k) = 0 := by
  let p : Profile 2 := {
    pos := ![0, 1]
    cap := ![1, 1]
    sal := ![1, 1]
    cap_nonneg := by intro k; fin_cases k <;> norm_num
    sal_nonneg := by intro k; fin_cases k <;> norm_num
    sal_le_one := by intro k; fin_cases k <;> norm_num
  }
  refine ⟨p, 0, 1, ?_, ?_⟩
  · unfold netSupport Profile.weight
    rw [Fin.sum_univ_two]
    simp [p]
  · unfold netSupport Profile.weight
    rw [Fin.sum_univ_two]
    simp [p]

/--
`T6`: Refined probability of success lies in [0, 1].
Paraphrase: "With absolute values in the denominator, P_ref(i, j) ∈ [0, 1] unconditionally."
-/
theorem probSuccess_mem_Icc {n : ℕ} (p : Profile n) (i j : Fin n) :
    0 ≤ probSuccess p i j ∧ probSuccess p i j ≤ 1 := by
  unfold probSuccess
  set num := ∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), netSupport p i j k
  set den := ∑ k : Fin n, |netSupport p i j k|
  have hnum_nonneg : 0 ≤ num :=
    Finset.sum_nonneg (fun k hk => le_of_lt (Finset.mem_filter.mp hk).2)
  have hden_nonneg : 0 ≤ den :=
    Finset.sum_nonneg (fun k _ => abs_nonneg _)
  have hnum_le_den : num ≤ den := by
    calc num
      _ = ∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), |netSupport p i j k| := by
          refine Finset.sum_congr rfl fun k hk => ?_
          rw [abs_of_pos (Finset.mem_filter.mp hk).2]
      _ ≤ ∑ k : Fin n, |netSupport p i j k| :=
          Finset.sum_le_univ_sum_of_nonneg (fun k => abs_nonneg _)
  refine ⟨div_nonneg hnum_nonneg hden_nonneg, ?_⟩
  by_cases hden0 : den = 0
  · rw [hden0, div_zero]; norm_num
  · have hden_pos : 0 < den := lt_of_le_of_ne hden_nonneg (Ne.symm hden0)
    exact (div_le_one hden_pos).mpr hnum_le_den

/--
`T6`: Refined probabilities of success are complementary: P_ref(i, j) + P_ref(j, i) = 1.
Paraphrase: "Moreover, whenever ∑_k |a_k(i, j)| > 0, P_ref(i, j) + P_ref(j, i) = 1."
-/
theorem probSuccess_add_symm {n : ℕ} (p : Profile n) (i j : Fin n)
    (hden : 0 < ∑ k : Fin n, |netSupport p i j k|) :
    probSuccess p i j + probSuccess p j i = 1 := by
  unfold probSuccess
  have hden_eq : (∑ k : Fin n, |netSupport p j i k|) = ∑ k : Fin n, |netSupport p i j k| := by
    refine Finset.sum_congr rfl fun k _ => ?_
    rw [netSupport_antisymm p j i k, abs_neg]
  rw [hden_eq, ← add_div, div_eq_one_iff_eq (ne_of_gt hden)]
  have h1 :
      ∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), netSupport p i j k =
      ∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), |netSupport p i j k| :=
    Finset.sum_congr rfl fun k hk => (abs_of_pos (Finset.mem_filter.mp hk).2).symm
  have h2 :
      ∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p j i k), netSupport p j i k =
      ∑ k ∈ Finset.univ.filter (fun k => ¬ 0 < netSupport p i j k), |netSupport p i j k| := by
    have hsub :
        Finset.univ.filter (fun k : Fin n => 0 < netSupport p j i k) ⊆
        Finset.univ.filter (fun k : Fin n => ¬ 0 < netSupport p i j k) := by
      intro k hk
      simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk ⊢
      rw [netSupport_antisymm p j i k] at hk
      linarith
    rw [← Finset.sum_subset hsub]
    · refine Finset.sum_congr rfl fun k hk => ?_
      have hpos := (Finset.mem_filter.mp hk).2
      rw [netSupport_antisymm p j i k] at hpos ⊢
      rw [abs_of_neg (by linarith)]
    · intro k hk hnot
      simp only [Finset.mem_filter, Finset.mem_univ, true_and, not_lt] at hk hnot
      rw [netSupport_antisymm p j i k] at hnot
      have hzero : netSupport p i j k = 0 := by linarith
      simp [hzero]
  rw [h1, h2]
  exact Finset.sum_filter_add_sum_filter_not Finset.univ
    (fun k : Fin n => 0 < netSupport p i j k) (fun k => |netSupport p i j k|)

/--
`D5` (Printed Section 2.5): Probability of status quo without the salience factor S_k.
Paraphrase: "Q_printed(i, j) = ∏_{k ≠ i, k ≠ j} (P_k + (1 - S_k))."
-/
def probStatusQuoPrinted {n : ℕ} (S P : Fin n → ℝ) (i j : Fin n) : ℝ :=
  ∏ k ∈ Finset.univ.filter (fun k => k ≠ i ∧ k ≠ j), (P k + (1 - S k))

/--
`D5` (Refined Section 2.5): Probability of status quo including the salience factor S_k.
Paraphrase: "Q_ref(i, j) = ∏_{k ≠ i, k ≠ j} (S_k P_k + (1 - S_k))."
-/
def probStatusQuo {n : ℕ} (S P : Fin n → ℝ) (i j : Fin n) : ℝ :=
  ∏ k ∈ Finset.univ.filter (fun k => k ≠ i ∧ k ≠ j), (S k * P k + (1 - S k))

/--
`T7` (Counterexample to printed Section 2.5 Q): Q_printed can exceed 1 even when all
S_k, P_k ∈ [0, 1].
Paraphrase: "With three players and third-party values S_2 = 1/2, P_2 = 4/5,
Q_printed(0, 1) = 13/10 > 1."
-/
theorem probStatusQuoPrinted_gt_one_counterexample :
    ∃ (S P : Fin 3 → ℝ),
      (∀ k, 0 ≤ S k ∧ S k ≤ 1) ∧
      (∀ k, 0 ≤ P k ∧ P k ≤ 1) ∧
      1 < probStatusQuoPrinted S P 0 1 := by
  let S : Fin 3 → ℝ := ![1, 1, 1 / 2]
  let P : Fin 3 → ℝ := ![1 / 2, 1 / 2, 4 / 5]
  refine ⟨S, P, ?_, ?_, ?_⟩
  · intro k; fin_cases k <;> norm_num [S]
  · intro k; fin_cases k <;> norm_num [P]
  · unfold probStatusQuoPrinted
    have hfilt : Finset.univ.filter (fun k : Fin 3 => k ≠ 0 ∧ k ≠ 1) = {2} := by
      ext k; fin_cases k <;> simp
    rw [hfilt, Finset.prod_singleton]
    norm_num [S, P]

/--
`T8`: Refined status-quo probability lies in [0, 1].
Paraphrase: "If S_k ∈ [0, 1] and P_k ∈ [0, 1] for every k ∉ {i, j}, then 0 ≤ Q_ref(i, j) ≤ 1."
-/
theorem probStatusQuo_mem_Icc {n : ℕ} (S P : Fin n → ℝ) (i j : Fin n)
    (hS : ∀ k, k ≠ i → k ≠ j → 0 ≤ S k ∧ S k ≤ 1)
    (hP : ∀ k, k ≠ i → k ≠ j → 0 ≤ P k ∧ P k ≤ 1) :
    0 ≤ probStatusQuo S P i j ∧ probStatusQuo S P i j ≤ 1 := by
  unfold probStatusQuo
  have hnonneg : ∀ k ∈ Finset.univ.filter (fun k => k ≠ i ∧ k ≠ j),
      0 ≤ S k * P k + (1 - S k) := fun k hk => by
    have ⟨hi, hj⟩ := (Finset.mem_filter.mp hk).2
    have ⟨hS0, hS1⟩ := hS k hi hj
    have ⟨hP0, _⟩ := hP k hi hj
    nlinarith
  have hle1 : ∀ k ∈ Finset.univ.filter (fun k => k ≠ i ∧ k ≠ j),
      S k * P k + (1 - S k) ≤ 1 := fun k hk => by
    have ⟨hi, hj⟩ := (Finset.mem_filter.mp hk).2
    have ⟨hS0, _⟩ := hS k hi hj
    have ⟨_, hP1⟩ := hP k hi hj
    nlinarith
  refine ⟨Finset.prod_nonneg hnonneg, ?_⟩
  have hprod : ∀ (s : Finset (Fin n)),
      (∀ k ∈ s, 0 ≤ S k * P k + (1 - S k)) →
      (∀ k ∈ s, S k * P k + (1 - S k) ≤ 1) →
      ∏ k ∈ s, (S k * P k + (1 - S k)) ≤ 1 := by
    intro s
    induction s using Finset.cons_induction with
    | empty => intro _ _; simp
    | cons a s ha ih =>
      intro h0 h1
      rw [Finset.prod_cons]
      have ha0 := h0 a (Finset.mem_cons_self a s)
      have ha1 := h1 a (Finset.mem_cons_self a s)
      have hs0 : 0 ≤ ∏ k ∈ s, (S k * P k + (1 - S k)) :=
        Finset.prod_nonneg (fun k hk => h0 k (Finset.mem_cons_of_mem hk))
      have hs1 : ∏ k ∈ s, (S k * P k + (1 - S k)) ≤ 1 :=
        ih (fun k hk => h0 k (Finset.mem_cons_of_mem hk))
           (fun k hk => h1 k (Finset.mem_cons_of_mem hk))
      nlinarith
  exact hprod _ hnonneg hle1

/--
`D6`: Probability of positive change T (Section 2.6).
Paraphrase: "T(x_i, x_j, μ) = 1 if (x_i - x_j)(μ - x_j) > 0 and 0 otherwise."
-/
noncomputable def probPositiveChange (xi xj μ : ℝ) : ℝ :=
  if 0 < (xi - xj) * (μ - xj) then 1 else 0

/-- `T9`: T takes values in {0, 1}. -/
theorem probPositiveChange_zero_or_one (xi xj μ : ℝ) :
    probPositiveChange xi xj μ = 0 ∨ probPositiveChange xi xj μ = 1 := by
  unfold probPositiveChange
  split_ifs <;> simp

/--
`T9`: Characterization of positive change T.
Paraphrase: "Whenever x_j ≠ μ and x_j ≠ x_i, for any step size ε with
0 < ε < min(|μ - x_j|, |x_i - x_j|), shifting x_j by ε toward μ strictly decreases
|x_i - x_j| if and only if T(x_i, x_j, μ) = 1."
-/
theorem probPositiveChange_iff_closer {xi xj μ ε : ℝ}
    (hμ : xj ≠ μ) (hij : xj ≠ xi)
    (hε0 : 0 < ε) (hε1 : ε < |μ - xj|) (hε2 : ε < |xi - xj|) :
    let xj' := if xj < μ then xj + ε else xj - ε
    |xi - xj'| < |xi - xj| ↔ probPositiveChange xi xj μ = 1 := by
  dsimp only
  unfold probPositiveChange
  by_cases hlt : xj < μ
  · simp only [hlt, ↓reduceIte]
    by_cases hxi : xj < xi
    · have hprod : 0 < (xi - xj) * (μ - xj) := mul_pos (by linarith) (by linarith)
      simp only [hprod, ↓reduceIte]
      have habs : |xi - xj| = xi - xj := abs_of_pos (by linarith)
      rw [habs] at hε2 ⊢
      rw [abs_of_pos (by linarith)]
      exact ⟨fun _ => trivial, fun _ => by linarith⟩
    · have hxi_lt : xi < xj := lt_of_le_of_ne (not_lt.mp hxi) (Ne.symm hij)
      have hprod : ¬ 0 < (xi - xj) * (μ - xj) := by nlinarith
      simp only [hprod, ↓reduceIte]
      rw [abs_of_neg (by linarith), abs_of_neg (by linarith)]
      constructor <;> intro h <;> linarith
  · have hgt : μ < xj := lt_of_le_of_ne (not_lt.mp hlt) hμ.symm
    simp only [hlt, ↓reduceIte]
    by_cases hxi : xi < xj
    · have hprod : 0 < (xi - xj) * (μ - xj) := mul_pos_of_neg_of_neg (by linarith) (by linarith)
      simp only [hprod, ↓reduceIte]
      have habs : |xi - xj| = xj - xi := by rw [abs_of_neg (by linarith)]; ring
      rw [habs] at hε2 ⊢
      rw [abs_of_neg (by linarith)]
      exact ⟨fun _ => trivial, fun _ => by linarith⟩
    · have hxi_gt : xj < xi := lt_of_le_of_ne (not_lt.mp hxi) hij
      have hprod : ¬ 0 < (xi - xj) * (μ - xj) := by nlinarith
      simp only [hprod, ↓reduceIte]
      rw [abs_of_pos (by linarith), abs_of_pos (by linarith)]
      constructor <;> intro h <;> linarith

end Bargaining
\end{lstlisting}

\clearpage
\section{Expected Utilities and Offer Scenarios}\label{expected-utilities-and-offer-scenarios}

The component utilities of success, failure, status quo, improvement, and worsening (D7, D8), the game-tree expected utility of a challenge (D9, Eqs. 2-3), and the six-sector classification of offer outcomes (D10). The 2014 printed base of the improvement utility can be negative, as an explicit counterexample shows (T10); the refined sum-of-distances bases (T11) generalize Karimi and Rahimi (2024), eqs. (16)-(17) \cite{KarimiRahimi2024}, from normalized positions to arbitrary positive span and are proved to stay in range. The mixed-sign offer-category separator \(|e_i| = |e_j|\) (equivalently \(e_i + e_j = 0\)) aligns with Karimi and Rahimi (2024), Section 2.6 \cite{KarimiRahimi2024}, with explicit boundary tie-breaking. Ordering, boundedness, monotonicity in the risk exponent, risk-neutral identities (T12), and properties of the expected utility and scenario classification (T13) are proved.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section3-9b430ae0e0.png}
\caption{Declaration dependency graph for Expected Utilities and Offer Scenarios}
\end{figure}

\subsection{Component utilities, expected utility of a challenge, and offer scenarios}\label{component-utilities-expected-utility-of-a-challenge-and-offer-scenarios}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D7: Core Component Utilities \$U\_\{si\}, U\_\{fi\}, U\_\{sq\}\$}
For normalized distance \(d = |x_i - x_j| / \Delta \in [0, 1]\) and positive risk/security exponent \(r > 0\), define the utility map \(u(b, r) = 2 - 4 b^r\) and: - \(U_{si}(d,\allowbreak r) =\allowbreak u\bigl(\tfrac{1}{2} - \tfrac{1}{2} d,\,\allowbreak r\bigr)\), - \(U_{fi}(d,\allowbreak r) =\allowbreak u\bigl(\tfrac{1}{2} + \tfrac{1}{2} d,\,\allowbreak r\bigr)\), - \(U_{sq}(r) =\allowbreak u\bigl(\tfrac{1}{2},\,\allowbreak r\bigr)\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D8: Improvement/Worsening Utilities \$U\_\{bi\}, U\_\{wi\}\$ (Printed vs. Refined)}
\begin{itemize}
\item
  \textbf{Printed base (p.~1112):} \(b_{\mathrm{printed}}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \Delta) =\allowbreak \tfrac{1}{2} - \tfrac{1}{4} \cdot \frac{|x_i - \mu| \cdot |x_i - x_j|}{\Delta}\).
\item
  \textbf{Refined dimensionless base:} \(b_{bi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \Delta) =\allowbreak \tfrac{1}{2} - \tfrac{1}{4} \cdot \frac{|x_i - \mu| + |x_i - x_j|}{\Delta}\), \(b_{wi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \Delta) =\allowbreak \tfrac{1}{2} + \tfrac{1}{4} \cdot \frac{|x_i - \mu| + |x_i - x_j|}{\Delta}\), with \(U_{bi} = u(b_{bi}, r)\) and \(U_{wi} = u(b_{wi}, r)\).
\end{itemize}
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T10: Counterexample to Printed \$U\_\{bi\}\$ Base}
Because the printed numerator multiplies \(|x_i - \mu|\) and \(|x_i - x_j|\) while dividing only once by \(\Delta\), the base \(b_{\mathrm{printed}}\) is not dimensionless and can be strictly negative. For \(x_{\min} = 0\), \(x_{\max} = 4\) (\(\Delta = 4\)), \(x_i = 0\), \(x_j = 4\), \(\mu = 4\), \(b_{\mathrm{printed}} = -1/2 < 0\), making real exponentiation by non-integer \(r \in [1/2, 2]\) ill-posed.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T11: Refined Component Utility Bounds and Ordering}
For any \(r > 0\), \(d \in [0, 1]\), and \(x_i, x_j, \mu \in [x_{\min}, x_{\max}]\) with \(\Delta = x_{\max} - x_{\min} > 0\): 1. \(b_{bi} \in [0, 1/2]\) and \(b_{wi} \in [1/2, 1]\). 2. \(-2 \le U_{fi}(d,\allowbreak r) \le U_{sq}(r) \le U_{si}(d,\allowbreak r) \le 2\). 3. \(-2 \le U_{wi} \le U_{sq}(r) \le U_{bi} \le 2\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T12: Monotonicity in Risk Exponent \$r\$ and Risk-Neutral Identities}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  For any base \(b \in [0, 1]\) and \(0 < r_1 \le r_2\), \(u(b, r_1) \le u(b, r_2)\) (confirming the paper's claim that component utilities increase with \(r\)).
\item
  At risk neutrality (\(r = 1\)): \(U_{sq}(1) = 0\), \(U_{si}(d, 1) = 2d\), \(U_{fi}(d, 1) = -2d\), and \(U_{si}(d, 1) + U_{fi}(d, 1) = 0\).
\end{enumerate}
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D9: Game-Tree Expected Utility (Eqs. 2--3)}
Given salience \(S_j\), win probability \(P\), status-quo probability \(Q\), positive-change probability \(T\), and component utilities \((U_{si},\allowbreak U_{fi},\allowbreak U_{sq},\allowbreak U_{bi},\allowbreak U_{wi})\), the expected utility of challenging minus not challenging is \[E(U) = S_j \bigl(P U_{si} + (1 - P) U_{fi}\bigr) + (1 - S_j) U_{si} - Q U_{sq} - (1 - Q)\bigl(T U_{bi} + (1 - T) U_{wi}\bigr).\] \emph{(Editorial note: printed Eq. 3 for the perceived utility \(E^j(U_{ij})\) repeats superscript \(i\) on its right-hand side instead of \(j\); the expected-utility definition takes the component utilities as scalar inputs, and substituting the perceived exponent \(r_{ji}\) is a way of using this generic formula, left to the caller.)}
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D10: Six-Sector Polar Scenario Partition (Figure 3)}
Because Section 2.7 leaves the mixed-sign sector boundaries of Figure 3 unspecified, we adopt the modeling choice \(e_i + e_j = 0\) to separate \texttt{compromise} from acquiescence and assign equality (\(e_i + e_j = 0\)) to \texttt{compromise}. Under this convention, every pair \((e_i, e_j) \in \mathbb{R}^2\) of mutual expected utilities is classified into one of five outcome types across six sectors: - \texttt{conflict}: \(e_i > 0 \land e_j > 0\), - \texttt{stalemate}: \(e_i \le 0 \land e_j \le 0\), - \texttt{compromise}: \((e_i > 0 \land e_j \le 0 \land e_i + e_j \ge 0) \lor (e_i \le 0 \land e_j > 0 \land e_i + e_j \ge 0)\), - \texttt{j\allowbreak{}Acquiesces}: \(e_i > 0 \land e_j < 0 \land e_i + e_j < 0\), - \texttt{i\allowbreak{}Acquiesces}: \(e_i < 0 \land e_j > 0 \land e_i + e_j < 0\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T13: Expected Utility and Scenario Partition Properties}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Zero self-challenge under status quo:} If \(d = 0\) (i.e., \(x_i = x_j\)) and \(Q = 1\), then \(E(U) = 0\).
\item
  \textbf{Monotonicity in \(P\):} If \(S_j \ge 0\) and \(U_{fi} \le U_{si}\), then \(E(U)\) is non-decreasing in \(P\).
\item
  \textbf{Scenario swap symmetry:} Swapping \((e_i, e_j) \mapsto (e_j, e_i)\) swaps \texttt{i\allowbreak{}Acquiesces} and \texttt{j\allowbreak{}Acquiesces} while preserving \texttt{conflict}, \texttt{stalemate}, and \texttt{compromise}.
\end{enumerate}
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Bargaining/\allowbreak{}Expected\allowbreak{}Utility.\allowbreak{}lean} (generated by Grok Bot (grok-bot); every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} Utilities use Mathlib's real power \(b \,\hat{}\) \(r\). The printed improvement base (\texttt{better\allowbreak{}Base\allowbreak{}Printed}) and the refined bases (\texttt{better\allowbreak{}Base}, \texttt{worse\allowbreak{}Base}) are separate definitions; the bounds in T11 are stated for the refined bases with \(\operatorname{span} =\allowbreak x_{\max} - x_{\min}\) and all three positions in \([x_{\min}, x_{\max}]\). The expected utility takes its nine inputs as plain real arguments, so its properties do not depend on how \(P\), \(Q\), \(T\), or the component utilities are computed. Substituting the perceived exponent \(r_{ji}\) of Eq. 3 is a way of using this generic formula, left to the caller.

\textbf{Definition} (\texttt{util\allowbreak{}Base}). The component utility map \(u(b, r) = 2 - 4 b^{r}\), using the real power.

\textbf{Definition} (\texttt{util\allowbreak{}Success}). The utility of success \(U_{si}(d,\allowbreak r) =\allowbreak u(\tfrac12 - \tfrac12 d,\,\allowbreak r)\), where \(d\) is the normalized distance.

\textbf{Definition} (\texttt{util\allowbreak{}Fail}). The utility of failure \(U_{fi}(d,\allowbreak r) =\allowbreak u(\tfrac12 + \tfrac12 d,\,\allowbreak r)\).

\textbf{Definition} (\texttt{util\allowbreak{}Status\allowbreak{}Quo}). The status-quo utility \(U_{sq}(r) = u(\tfrac12,\, r)\).

\textbf{Definition} (\texttt{better\allowbreak{}Base\allowbreak{}Printed}). The printed base of the improvement utility, \(b_{\mathrm{printed}}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \operatorname{span})\), equals \(\tfrac12 - \tfrac14 \,\allowbreak (|x_i - \mu| \cdot |x_i - x_j|) / \operatorname{span}\).

\textbf{Definition} (\texttt{better\allowbreak{}Base}). The refined base of the improvement utility, \(b_{bi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \operatorname{span})\), equals \(\tfrac12 - \tfrac14 \,\allowbreak (|x_i - \mu| + |x_i - x_j|) / \operatorname{span}\).

\textbf{Definition} (\texttt{worse\allowbreak{}Base}). The refined base of the worsening utility, \(b_{wi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \operatorname{span})\), equals \(\tfrac12 + \tfrac14 \,\allowbreak (|x_i - \mu| + |x_i - x_j|) / \operatorname{span}\).

\textbf{Definition} (\texttt{util\allowbreak{}Better}). The refined improvement utility \(U_{bi} =\allowbreak u(b_{bi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \operatorname{span}),\,\allowbreak r)\).

\textbf{Definition} (\texttt{util\allowbreak{}Worse}). The refined worsening utility \(U_{wi} =\allowbreak u(b_{wi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak \operatorname{span}),\,\allowbreak r)\).

\textbf{Theorem} (\texttt{better\allowbreak{}Base\allowbreak{}Printed\_\allowbreak{}neg\_\allowbreak{}counterexample}). \(b_{\mathrm{printed}}(0,\allowbreak 4,\allowbreak 4,\allowbreak 4) =\allowbreak -\tfrac12\) and \(b_{\mathrm{printed}}(0, 4, 4, 4) < 0\).

\textbf{Theorem} (\texttt{better\allowbreak{}Base\_\allowbreak{}mem\_\allowbreak{}Icc}). If \(0 < x_{\max} - x_{\min}\) and \(x_i, x_j, \mu \in [x_{\min}, x_{\max}]\), then \(0 \le b_{bi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak x_{\max} - x_{\min})\) and \(b_{bi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak x_{\max} - x_{\min}) \le \tfrac12\).

\textbf{Theorem} (\texttt{worse\allowbreak{}Base\_\allowbreak{}mem\_\allowbreak{}Icc}). If \(0 < x_{\max} - x_{\min}\) and \(x_i, x_j, \mu \in [x_{\min}, x_{\max}]\), then \(\tfrac12 \le b_{wi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak x_{\max} - x_{\min})\) and \(b_{wi}(x_i,\allowbreak x_j,\allowbreak \mu,\allowbreak x_{\max} - x_{\min}) \le 1\).

\textbf{Theorem} (\texttt{util\allowbreak{}Base\_\allowbreak{}anti\_\allowbreak{}b}). If \(0 \le b_1\), \(b_1 \le b_2\), and \(0 < r\), then \(u(b_2, r) \le u(b_1, r)\).

\textbf{Theorem} (\texttt{util\allowbreak{}Base\_\allowbreak{}bounds}). If \(0 \le b\), \(b \le 1\), and \(0 < r\), then \(-2 \le u(b, r)\) and \(u(b, r) \le 2\).

\textbf{Theorem} (\texttt{util\_\allowbreak{}ordering}). If \(0 \le d\), \(d \le 1\), and \(0 < r\), then \(-2 \le U_{fi}(d, r)\), \(U_{fi}(d, r) \le U_{sq}(r)\), \(U_{sq}(r) \le U_{si}(d, r)\), and \(U_{si}(d, r) \le 2\).

\textbf{Theorem} (\texttt{util\_\allowbreak{}better\_\allowbreak{}worse\_\allowbreak{}ordering}). If \(0 < x_{\max} - x_{\min}\), \(x_i, x_j, \mu \in [x_{\min}, x_{\max}]\), and \(0 < r\), then, writing \(\Delta = x_{\max} - x_{\min}\), \(-2 \le U_{wi}\), \(U_{wi} \le U_{sq}(r)\), \(U_{sq}(r) \le U_{bi}\), and \(U_{bi} \le 2\), where \(U_{bi}\) and \(U_{wi}\) are the refined utilities at \((x_i, x_j, \mu, \Delta, r)\).

\textbf{Theorem} (\texttt{util\allowbreak{}Base\_\allowbreak{}mono\_\allowbreak{}r}). If \(0 \le b\), \(b \le 1\), \(0 < r_1\), and \(r_1 \le r_2\), then \(u(b, r_1) \le u(b, r_2)\).

\textbf{Theorem} (\texttt{util\allowbreak{}Status\allowbreak{}Quo\_\allowbreak{}one}). \(U_{sq}(1) = 0\).

\textbf{Theorem} (\texttt{util\allowbreak{}Success\_\allowbreak{}one}). For every real \(d\), \(U_{si}(d, 1) = 2d\).

\textbf{Theorem} (\texttt{util\allowbreak{}Fail\_\allowbreak{}one}). For every real \(d\), \(U_{fi}(d, 1) = -(2d)\).

\textbf{Theorem} (\texttt{util\allowbreak{}Success\_\allowbreak{}add\_\allowbreak{}util\allowbreak{}Fail\_\allowbreak{}one}). For every real \(d\), \(U_{si}(d, 1) + U_{fi}(d, 1) = 0\).

\textbf{Definition} (\texttt{expected\allowbreak{}Utility}). The game-tree expected utility (Eqs. 2-3): \(E =\allowbreak S_j \bigl(P U_{si} + (1 - P) U_{fi}\bigr) + (1 - S_j) U_{si} - Q U_{sq} - (1 - Q)\bigl(T U_{bi} + (1 - T) U_{wi}\bigr)\).

\textbf{Theorem} (\texttt{expected\allowbreak{}Utility\_\allowbreak{}self\_\allowbreak{}status\allowbreak{}Quo}). For all real \(S_j, P, T, r, U_{bi}, U_{wi}\), the expected utility with \(Q = 1\), \(U_{si} = U_{si}(0, r)\), \(U_{fi} = U_{fi}(0, r)\), and \(U_{sq} = U_{sq}(r)\) equals \(0\).

\textbf{Theorem} (\texttt{expected\allowbreak{}Utility\_\allowbreak{}mono\_\allowbreak{}P}). If \(0 \le S_j\), \(U_{fi} \le U_{si}\), and \(P_1 \le P_2\), then \(E\) evaluated at \(P_1\) is at most \(E\) evaluated at \(P_2\), all other arguments being equal.

\textbf{Inductive type} (\texttt{Scenario}). The inductive type of outcome types with five constructors: conflict, stalemate, compromise, jAcquiesces, and iAcquiesces.

\textbf{Definition} (\texttt{classify\allowbreak{}Scenario}). The scenario classification of a pair \((e_i, e_j)\), adopting \(e_i + e_j = 0\) with equality assigned to \texttt{compromise} as a modeling choice for Figure 3's unspecified mixed-sign sector boundaries: \texttt{conflict} if \(0 < e_i\) and \(0 < e_j\); otherwise \texttt{stalemate} if \(e_i \le 0\) and \(e_j \le 0\); otherwise, if \(0 < e_i\) and \(e_j \le 0\), \texttt{compromise} if \(0 \le e_i + e_j\) and \texttt{j\allowbreak{}Acquiesces} if not; otherwise \texttt{compromise} if \(0 \le e_i + e_j\) and \texttt{i\allowbreak{}Acquiesces} if not.

\textbf{Definition} (\texttt{Scenario.\allowbreak{}swap}). The involution on scenarios that fixes conflict, stalemate, and compromise and exchanges jAcquiesces with iAcquiesces.

\textbf{Theorem} (\texttt{classify\allowbreak{}Scenario\_\allowbreak{}swap}). For all real \(e_i, e_j\), the classification of \((e_j, e_i)\) equals the swap of the classification of \((e_i, e_j)\).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining/ExpectedUtility.lean}{Bargaining/ExpectedUtility.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

namespace Bargaining

/-!
#### Expected Utilities and Offer Scenarios (`Bargaining/ExpectedUtility.lean`)

Formalizes items `D7`, `D8`, `T10`, `T11`, `T12`, `D9`, `D10`, and `T13` from
`source_paraphrase.md`.
-/

/--
`D7`: Core component utility map u(b, r) = 2 - 4 * b^r.
Paraphrase: "Define the utility map u(b, r) = 2 - 4 b^r."
-/
noncomputable def utilBase (b r : ℝ) : ℝ :=
  ((2 : ℕ) : ℝ) - ((4 : ℕ) : ℝ) * b ^ r

/-- `D7`: Utility of success U_si(d, r) = u(1/2 - d/2, r). -/
noncomputable def utilSuccess (d r : ℝ) : ℝ :=
  utilBase (1 / ((2 : ℕ) : ℝ) - 1 / ((2 : ℕ) : ℝ) * d) r

/-- `D7`: Utility of failure U_fi(d, r) = u(1/2 + d/2, r). -/
noncomputable def utilFail (d r : ℝ) : ℝ :=
  utilBase (1 / ((2 : ℕ) : ℝ) + 1 / ((2 : ℕ) : ℝ) * d) r

/-- `D7`: Utility of status quo U_sq(r) = u(1/2, r). -/
noncomputable def utilStatusQuo (r : ℝ) : ℝ :=
  utilBase (1 / ((2 : ℕ) : ℝ)) r

/--
`D8` (Printed p. 1112): Printed base for U_bi using the product |x_i - μ| * |x_i - x_j| / Δ.
Paraphrase: "b_printed(x_i, x_j, μ, Δ) = 1/2 - 1/4 * (|x_i - μ| * |x_i - x_j|) / Δ."
-/
noncomputable def betterBasePrinted (xi xj μ span : ℝ) : ℝ :=
  1 / ((2 : ℕ) : ℝ) - 1 / ((4 : ℕ) : ℝ) * (|xi - μ| * |xi - xj| / span)

/--
`D8` (Refined): Dimensionless base for U_bi using the sum (|x_i - μ| + |x_i - x_j|) / Δ.
-/
noncomputable def betterBase (xi xj μ span : ℝ) : ℝ :=
  1 / ((2 : ℕ) : ℝ) - 1 / ((4 : ℕ) : ℝ) * ((|xi - μ| + |xi - xj|) / span)

/-- `D8` (Refined): Dimensionless base for U_wi using the sum (|x_i - μ| + |x_i - x_j|) / Δ. -/
noncomputable def worseBase (xi xj μ span : ℝ) : ℝ :=
  1 / ((2 : ℕ) : ℝ) + 1 / ((4 : ℕ) : ℝ) * ((|xi - μ| + |xi - xj|) / span)

/-- `D8` (Refined): Utility of improvement U_bi. -/
noncomputable def utilBetter (xi xj μ span r : ℝ) : ℝ :=
  utilBase (betterBase xi xj μ span) r

/-- `D8` (Refined): Utility of worsening U_wi. -/
noncomputable def utilWorse (xi xj μ span r : ℝ) : ℝ :=
  utilBase (worseBase xi xj μ span) r

/--
`T10` (Counterexample to printed U_bi base): The printed base can be strictly negative.
Paraphrase: "For x_min = 0, x_max = 4 (Δ = 4), x_i = 0, x_j = 4, μ = 4,
b_printed = -1/2 < 0, making real exponentiation by non-integer r ∈ [1/2, 2] ill-posed."
-/
theorem betterBasePrinted_neg_counterexample :
    betterBasePrinted 0 4 4 4 = -(1 / 2) ∧ betterBasePrinted 0 4 4 4 < 0 := by
  unfold betterBasePrinted
  norm_num

/-- `T11`: Refined improvement base lies in [0, 1/2]. -/
theorem betterBase_mem_Icc {xmin xmax xi xj μ : ℝ} (hspan : 0 < xmax - xmin)
    (hi : xmin ≤ xi ∧ xi ≤ xmax) (hj : xmin ≤ xj ∧ xj ≤ xmax) (hμ : xmin ≤ μ ∧ μ ≤ xmax) :
    0 ≤ betterBase xi xj μ (xmax - xmin) ∧ betterBase xi xj μ (xmax - xmin) ≤ 1 / 2 := by
  unfold betterBase
  have h1 : |xi - μ| ≤ xmax - xmin := abs_sub_le_iff.mpr ⟨by linarith, by linarith⟩
  have h2 : |xi - xj| ≤ xmax - xmin := abs_sub_le_iff.mpr ⟨by linarith, by linarith⟩
  have hsum_nonneg : 0 ≤ (|xi - μ| + |xi - xj|) / (xmax - xmin) :=
    div_nonneg (add_nonneg (abs_nonneg _) (abs_nonneg _)) (le_of_lt hspan)
  have hsum_le : (|xi - μ| + |xi - xj|) / (xmax - xmin) ≤ 2 := by
    rw [div_le_iff₀ hspan]
    linarith
  constructor <;> linarith

/-- `T11`: Refined worsening base lies in [1/2, 1]. -/
theorem worseBase_mem_Icc {xmin xmax xi xj μ : ℝ} (hspan : 0 < xmax - xmin)
    (hi : xmin ≤ xi ∧ xi ≤ xmax) (hj : xmin ≤ xj ∧ xj ≤ xmax) (hμ : xmin ≤ μ ∧ μ ≤ xmax) :
    1 / 2 ≤ worseBase xi xj μ (xmax - xmin) ∧ worseBase xi xj μ (xmax - xmin) ≤ 1 := by
  unfold worseBase
  have h1 : |xi - μ| ≤ xmax - xmin := abs_sub_le_iff.mpr ⟨by linarith, by linarith⟩
  have h2 : |xi - xj| ≤ xmax - xmin := abs_sub_le_iff.mpr ⟨by linarith, by linarith⟩
  have hsum_nonneg : 0 ≤ (|xi - μ| + |xi - xj|) / (xmax - xmin) :=
    div_nonneg (add_nonneg (abs_nonneg _) (abs_nonneg _)) (le_of_lt hspan)
  have hsum_le : (|xi - μ| + |xi - xj|) / (xmax - xmin) ≤ 2 := by
    rw [div_le_iff₀ hspan]
    linarith
  constructor <;> linarith

theorem utilBase_anti_b {b₁ b₂ r : ℝ} (hb₁ : 0 ≤ b₁) (h : b₁ ≤ b₂) (hr : 0 < r) :
    utilBase b₂ r ≤ utilBase b₁ r := by
  unfold utilBase
  push_cast
  have hp : b₁ ^ r ≤ b₂ ^ r := Real.rpow_le_rpow hb₁ h (le_of_lt hr)
  linarith

theorem utilBase_bounds {b r : ℝ} (hb0 : 0 ≤ b) (hb1 : b ≤ 1) (hr : 0 < r) :
    -2 ≤ utilBase b r ∧ utilBase b r ≤ 2 := by
  unfold utilBase
  push_cast
  have hp0 : 0 ≤ b ^ r := Real.rpow_nonneg hb0 r
  have hp1 : b ^ r ≤ 1 := Real.rpow_le_one hb0 hb1 (le_of_lt hr)
  constructor <;> linarith

/--
`T11`: Ordering and bounds of U_fi, U_sq, U_si.
Paraphrase: "For any r > 0 and d ∈ [0, 1], -2 ≤ U_fi(d, r) ≤ U_sq(r) ≤ U_si(d, r) ≤ 2."
-/
theorem util_ordering {d r : ℝ} (hd0 : 0 ≤ d) (hd1 : d ≤ 1) (hr : 0 < r) :
    -2 ≤ utilFail d r ∧ utilFail d r ≤ utilStatusQuo r ∧
    utilStatusQuo r ≤ utilSuccess d r ∧ utilSuccess d r ≤ 2 := by
  refine ⟨?_, ?_, ?_, ?_⟩
  · exact (utilBase_bounds (by linarith) (by linarith) hr).1
  · exact utilBase_anti_b (by norm_num) (by linarith) hr
  · exact utilBase_anti_b (by linarith) (by linarith) hr
  · exact (utilBase_bounds (by linarith) (by linarith) hr).2

/--
`T11`: Ordering and bounds of refined U_wi, U_sq, U_bi.
Paraphrase: "-2 ≤ U_wi ≤ U_sq(r) ≤ U_bi ≤ 2."
-/
theorem util_better_worse_ordering {xmin xmax xi xj μ r : ℝ} (hspan : 0 < xmax - xmin)
    (hi : xmin ≤ xi ∧ xi ≤ xmax) (hj : xmin ≤ xj ∧ xj ≤ xmax) (hμ : xmin ≤ μ ∧ μ ≤ xmax)
    (hr : 0 < r) :
    -2 ≤ utilWorse xi xj μ (xmax - xmin) r ∧
    utilWorse xi xj μ (xmax - xmin) r ≤ utilStatusQuo r ∧
    utilStatusQuo r ≤ utilBetter xi xj μ (xmax - xmin) r ∧
    utilBetter xi xj μ (xmax - xmin) r ≤ 2 := by
  have hb := betterBase_mem_Icc hspan hi hj hμ
  have hw := worseBase_mem_Icc hspan hi hj hμ
  refine ⟨?_, ?_, ?_, ?_⟩
  · exact (utilBase_bounds (by linarith) hw.2 hr).1
  · exact utilBase_anti_b (by norm_num) hw.1 hr
  · exact utilBase_anti_b hb.1 hb.2 hr
  · exact (utilBase_bounds hb.1 (by linarith) hr).2

/--
`T12`: Component utility is non-decreasing in the risk/security exponent r > 0.
Paraphrase: "For any base b ∈ [0, 1] and 0 < r_1 ≤ r_2, u(b, r_1) ≤ u(b, r_2)."
-/
theorem utilBase_mono_r {b r₁ r₂ : ℝ} (hb0 : 0 ≤ b) (hb1 : b ≤ 1)
    (hr₁ : 0 < r₁) (h : r₁ ≤ r₂) :
    utilBase b r₁ ≤ utilBase b r₂ := by
  unfold utilBase
  push_cast
  rcases eq_or_lt_of_le hb0 with rfl | hbpos
  · rw [Real.zero_rpow (ne_of_gt hr₁), Real.zero_rpow (ne_of_gt (lt_of_lt_of_le hr₁ h))]
  · have hp : b ^ r₂ ≤ b ^ r₁ := Real.rpow_le_rpow_of_exponent_ge hbpos hb1 h
    linarith

/-- `T12`: Risk-neutral status quo utility U_sq(1) = 0. -/
theorem utilStatusQuo_one : utilStatusQuo 1 = 0 := by
  unfold utilStatusQuo utilBase
  norm_num

/-- `T12`: Risk-neutral success utility U_si(d, 1) = 2d. -/
theorem utilSuccess_one (d : ℝ) : utilSuccess d 1 = 2 * d := by
  unfold utilSuccess utilBase
  rw [Real.rpow_one]
  ring

/-- `T12`: Risk-neutral failure utility U_fi(d, 1) = -2d. -/
theorem utilFail_one (d : ℝ) : utilFail d 1 = -(2 * d) := by
  unfold utilFail utilBase
  rw [Real.rpow_one]
  ring

/-- `T12`: Risk-neutral zero-sum symmetry U_si(d, 1) + U_fi(d, 1) = 0. -/
theorem utilSuccess_add_utilFail_one (d : ℝ) :
    utilSuccess d 1 + utilFail d 1 = 0 := by
  rw [utilSuccess_one, utilFail_one]
  ring

/--
`D9`: Game-tree expected utility E(U) (Eqs. 2–3).
Paraphrase: "E(U) = S_j (P U_si + (1 - P) U_fi) + (1 - S_j) U_si - Q U_sq -
(1 - Q) (T U_bi + (1 - T) U_wi)."
-/
def expectedUtility (Sj P Q T Usi Ufi Usq Ubi Uwi : ℝ) : ℝ :=
  Sj * (P * Usi + (1 - P) * Ufi) + (1 - Sj) * Usi -
  Q * Usq - (1 - Q) * (T * Ubi + (1 - T) * Uwi)

/--
`T13` (Part 1): Self-challenge under status quo has zero expected utility.
Paraphrase: "If d = 0 (i.e., x_i = x_j) and Q = 1, then E(U) = 0."
-/
theorem expectedUtility_self_statusQuo (Sj P T r Ubi Uwi : ℝ) :
    expectedUtility Sj P 1 T (utilSuccess 0 r) (utilFail 0 r) (utilStatusQuo r) Ubi Uwi = 0 := by
  unfold expectedUtility utilSuccess utilFail utilStatusQuo
  simp only [mul_zero, sub_zero, add_zero]
  ring

/--
`T13` (Part 2): Expected utility is monotonically non-decreasing in win probability P.
Paraphrase: "If S_j ≥ 0 and U_fi ≤ U_si, then E(U) is non-decreasing in P."
-/
theorem expectedUtility_mono_P {Sj P₁ P₂ Q T Usi Ufi Usq Ubi Uwi : ℝ}
    (hSj : 0 ≤ Sj) (hU : Ufi ≤ Usi) (hP : P₁ ≤ P₂) :
    expectedUtility Sj P₁ Q T Usi Ufi Usq Ubi Uwi ≤
    expectedUtility Sj P₂ Q T Usi Ufi Usq Ubi Uwi := by
  unfold expectedUtility
  have hdiff : 0 ≤ Sj * (Usi - Ufi) := mul_nonneg hSj (sub_nonneg.mpr hU)
  nlinarith

/--
`D10`: Five outcome types across the six polar sectors of Figure 3.
-/
inductive Scenario where
  | conflict
  | stalemate
  | compromise
  | jAcquiesces
  | iAcquiesces
  deriving DecidableEq, Repr

/--
`D10`: Six-sector polar scenario classification of (e_i, e_j) ∈ ℝ². Because the paper leaves
Figure 3's mixed-sign sector boundaries unspecified, we adopt the modeling choice `e_i + e_j = 0`
to separate `compromise` from acquiescence, assigning equality (`e_i + e_j = 0`) to `compromise`.
-/
noncomputable def classifyScenario (ei ej : ℝ) : Scenario :=
  if 0 < ei ∧ 0 < ej then .conflict
  else if ei ≤ 0 ∧ ej ≤ 0 then .stalemate
  else if 0 < ei ∧ ej ≤ 0 then
    if 0 ≤ ei + ej then .compromise else .jAcquiesces
  else
    if 0 ≤ ei + ej then .compromise else .iAcquiesces

/-- Swap players i and j in a Scenario. -/
def Scenario.swap : Scenario → Scenario
  | .conflict => .conflict
  | .stalemate => .stalemate
  | .compromise => .compromise
  | .jAcquiesces => .iAcquiesces
  | .iAcquiesces => .jAcquiesces

/--
`T13` (Part 3): Swap symmetry of the six-sector scenario classification.
Paraphrase: "Swapping (e_i, e_j) ↦ (e_j, e_i) swaps iAcquiesces and jAcquiesces while
preserving conflict, stalemate, and compromise."
-/
theorem classifyScenario_swap (ei ej : ℝ) :
    classifyScenario ej ei = (classifyScenario ei ej).swap := by
  unfold classifyScenario
  by_cases hei : 0 < ei <;> by_cases hej : 0 < ej
  · simp [hei, hej, Scenario.swap]
  · have hej' : ej ≤ 0 := not_lt.mp hej
    have hni : ¬ ei ≤ 0 := not_le.mpr hei
    simp only [hei, hej, hej', hni, and_true, and_false, false_and, ↓reduceIte, add_comm ej ei]
    split_ifs <;> rfl
  · have hei' : ei ≤ 0 := not_lt.mp hei
    have hnj : ¬ ej ≤ 0 := not_le.mpr hej
    simp only [hei, hej, hei', hnj, and_true, and_false, false_and, ↓reduceIte, add_comm ej ei]
    split_ifs <;> rfl
  · have hei' : ei ≤ 0 := not_lt.mp hei
    have hej' : ej ≤ 0 := not_lt.mp hej
    simp [hei, hej, hei', hej', Scenario.swap]

end Bargaining
\end{lstlisting}

\clearpage
\section{Risk Normalization and Reinforcement Learning}\label{risk-normalization-and-reinforcement-learning}

The normalized risk score \(R\) (D11, Eq. 5), the security/risk exponent \(r\) (D12, Eq. 6), the seven-outcome learning-matrix update (D13), and the reinforcement-learning risk update (D14, Eq. 7). The ranges, endpoint values, antitonicity, and reciprocity of the risk factor are proved (T14), as are the direction of the learning update and the single-update results showing that a suitable signed integer learning entry pushes one update outside \([1/2, 2]\) (T15).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section4-64b55de380.png}
\caption{Declaration dependency graph for Risk Normalization and Reinforcement Learning}
\end{figure}

\subsection{Risk normalization and the reinforcement-learning risk update}\label{risk-normalization-and-the-reinforcement-learning-risk-update}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D11: Normalized Risk Score \$R\_i\$ (Eq. 5)}
Given actual summed expected utility \(S_{\mathrm{act}}\), maximum feasible sum \(S_{\max}\), and minimum feasible sum \(S_{\min}\), \[R = \frac{2 S_{\mathrm{act}} - S_{\max} - S_{\min}}{S_{\max} - S_{\min}}.\] \emph{(Editorial note: printed Eq. 5 writes the summation index as \(i = 1 \dots n\) instead of summing over opponents \(j = 1 \dots n\).)}
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D12: Security / Risk Exponent \$r\_i\$ (Eq. 6)}
Given \(R \in \mathbb{R}\), \[r(R) = \frac{1 - R/3}{1 + R/3}.\]
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T14: Range, Endpoints, Antitonicity, and Reciprocity of Risk Factor (Eqs. 5--6)}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Whenever \(S_{\min} \le S_{\mathrm{act}} \le S_{\max}\) and \(S_{\min} < S_{\max}\), \(-1 \le R \le 1\).
\item
  For \(-1 \le R \le 1\), \(1/2 \le r(R) \le 2\), with \(r(-1) = 2\), \(r(0) = 1\), and \(r(1) = 1/2\).
\item
  \(r\) is strictly decreasing on \([-1, 1]\): \(-1 \le R_1 < R_2 \le 1 \implies r(R_2) < r(R_1)\).
\item
  Reciprocity: for \(R \in [-1, 1]\), \(r(-R) = (r(R))^{-1}\).
\end{enumerate}
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D13: Seven-Outcome Learning Matrix Update (Section 3.2)}
An offer outcome for proposer \(i\) against \(j\) updates the integer entry \(\mathrm{learn}_{ij} \in \mathbb{Z}\) by \(\Delta \mathrm{learn} \in \{-3,\allowbreak -2,\allowbreak -1,\allowbreak +1,\allowbreak +2,\allowbreak +3\}\): - no response: \(-1\); - confrontation where \(i\) moves toward \(j\): \(-3\); - compromise where \(i\) moves more than \(j\): \(-2\); - \(i\) capitulates to \(j\): \(-3\); - confrontation where \(j\) moves toward \(i\): \(+1\); - compromise where \(j\) moves more than \(i\): \(+2\); - \(j\) capitulates to \(i\): \(+3\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item D14: Reinforcement-Learning Risk Update (Eq. 7)}
Given current exponent \(r_{ij}\), learning rate \(\beta\) (default \(\beta = 0.01\)), salience \(S_i\), and integer entry \(L = \mathrm{learn}_{ij}\), one update step sets \[r'_{ij} = r_{ij} + \beta \cdot S_i \cdot L.\]
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item T15: Direction and Unbounded Drift of the RL Risk Update (Eq. 7)}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Direction and indifference:} For \(\beta > 0\) and \(S_i > 0\), \(L > 0 \implies r'_{ij} > r_{ij}\) and \(L < 0 \implies r'_{ij} < r_{ij}\). If \(S_i = 0\), then \(r'_{ij} = r_{ij}\) regardless of \(L\).
\item
  \textbf{Single-update unboundedness:} Because Eq. (7) has no clamping, for any \(\beta > 0\), \(S_i > 0\), and any initial \(r_{ij}\), there is a negative integer learning entry \(L\) such that one update gives \(r'_{ij} < 0\), and a positive integer learning entry \(L\) such that one update gives \(r'_{ij} > 2\). In particular, at the paper's default \(\beta = 1/100\), \(S_i = 1\), one update of \(r_{ij} = 1/2\) with learning entry \(L = -1\) gives \(r'_{ij} = 49/100 < 1/2\).
\end{enumerate}
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Bargaining/\allowbreak{}Risk\allowbreak{}Learning.\allowbreak{}lean} (generated by Grok Bot (grok-bot); every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} The learning-matrix entry \(L\) is an integer, and the update adds \(\beta \cdot S_i \cdot L\). The results \texttt{updateRisk\textbackslash{}\_escapes\textbackslash{}\_below\textbackslash{}\_zero} and \texttt{updateRisk\textbackslash{}\_escapes\textbackslash{}\_above\textbackslash{}\_two} exhibit a single signed integer \(L\) (a single update step) for arbitrary \(\beta > 0\), \(S_i > 0\), and initial \(r\); the auxiliary \texttt{iterate\allowbreak{}Risk} records repeated rounds but is not used by any theorem.

\textbf{Definition} (\texttt{risk\allowbreak{}Score}). The normalized risk score (Eq. 5): \(R =\allowbreak (2 S_{\mathrm{act}} - S_{\max} - S_{\min}) / (S_{\max} - S_{\min})\).

\textbf{Definition} (\texttt{risk\allowbreak{}Factor}). The security/risk exponent (Eq. 6): \(r(R) = (1 - R/3) / (1 + R/3)\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Score\_\allowbreak{}mem\_\allowbreak{}Icc}). If \(S_{\min} \le S_{\mathrm{act}}\), \(S_{\mathrm{act}} \le S_{\max}\), and \(S_{\min} < S_{\max}\), then \(-1 \le R\) and \(R \le 1\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\_\allowbreak{}mem\_\allowbreak{}Icc}). If \(-1 \le R\) and \(R \le 1\), then \(\tfrac12 \le r(R)\) and \(r(R) \le 2\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\_\allowbreak{}neg\_\allowbreak{}one}). \(r(-1) = 2\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\_\allowbreak{}zero}). \(r(0) = 1\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\_\allowbreak{}one}). \(r(1) = \tfrac12\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\_\allowbreak{}strict\allowbreak{}Anti\allowbreak{}On}). If \(-1 \le R_1\), \(R_2 \le 1\), and \(R_1 < R_2\), then \(r(R_2) < r(R_1)\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\_\allowbreak{}neg}). If \(-1 \le R\) and \(R \le 1\), then \(r(-R) = r(R)^{-1}\).

\textbf{Inductive type} (\texttt{Offer\allowbreak{}Outcome}). The inductive type of the seven outcomes of an offer by \(i\) to \(j\): noResponse, confrontationILoses, compromiseIMovesMore, iCapitulates, confrontationIWins, compromiseJMovesMore, and jCapitulates.

\textbf{Definition} (\texttt{learn\allowbreak{}Delta}). The learning increment of each outcome: \(-1\) for noResponse, \(-3\) for confrontationILoses, \(-2\) for compromiseIMovesMore, \(-3\) for iCapitulates, \(+1\) for confrontationIWins, \(+2\) for compromiseJMovesMore, and \(+3\) for jCapitulates.

\textbf{Definition} (\texttt{update\allowbreak{}Learn}). One learning-matrix update: \(\operatorname{updateLearn}(L,\allowbreak o) =\allowbreak L + \Delta(o)\).

\textbf{Definition} (\texttt{update\allowbreak{}Risk}). The reinforcement-learning risk update (Eq. 7): \(r' = r + \beta \, S_i \, L\), with \(L \in \mathbb{Z}\) coerced to \(\mathbb{R}\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\_\allowbreak{}gt\_\allowbreak{}of\_\allowbreak{}pos}). If \(0 < \beta\), \(0 < S_i\), and \(0 < L\), then \(r < r'\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\_\allowbreak{}lt\_\allowbreak{}of\_\allowbreak{}neg}). If \(0 < \beta\), \(0 < S_i\), and \(L < 0\), then \(r' < r\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\_\allowbreak{}salience\_\allowbreak{}zero}). For all real \(r, \beta\) and all \(L \in \mathbb{Z}\), the update with \(S_i = 0\) returns \(r\).

\textbf{Definition} (\texttt{iterate\allowbreak{}Risk}). Iteration of the update over \(k\) rounds with a fixed outcome \(o\), starting from \((r, 0)\): each round replaces \(L\) by \(L + \Delta(o)\) and then replaces the current value by its update with that new \(L\); the result is the pair of final value and final \(L\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\_\allowbreak{}default\_\allowbreak{}escapes\_\allowbreak{}below\_\allowbreak{}half}). The update of \(r = \tfrac12\) with \(\beta = \tfrac{1}{100}\), \(S_i = 1\), and \(L = -1\) equals \(\tfrac{49}{100}\), and this value is \(< \tfrac12\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\_\allowbreak{}escapes\_\allowbreak{}below\_\allowbreak{}zero}). For every real \(r\) and all \(\beta > 0\), \(S_i > 0\), there exists \(L \in \mathbb{Z}\) with \(L < 0\) and \(r' < 0\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\_\allowbreak{}escapes\_\allowbreak{}above\_\allowbreak{}two}). For every real \(r\) and all \(\beta > 0\), \(S_i > 0\), there exists \(L \in \mathbb{Z}\) with \(0 < L\) and \(2 < r'\).

\textbf{Definition} (\texttt{learn\allowbreak{}After}). Extension beyond the paper. The learning entry after \(k\) rounds of the same outcome \(o\), starting from zero learning: \(L_k = k \Delta(o)\).

\textbf{Definition} (\texttt{risk\allowbreak{}Trajectory}). Extension beyond the paper. The trajectory of the Eq. 7 update from zero learning under the repeated outcome \(o\): \(r_0 = r\) and \(r_{k+1} = r_k + \beta S_i L_{k+1}\).

\textbf{Definition} (\texttt{update\allowbreak{}Risk\allowbreak{}Clamped}). Extension beyond the paper. The Eq. 7 update clamped to \([1/2, 2]\).

\textbf{Definition} (\texttt{risk\allowbreak{}Trajectory\allowbreak{}Clamped}). Extension beyond the paper. The trajectory of the clamped update under the repeated outcome \(o\), starting from zero learning.

\textbf{Definition} (\texttt{learn\allowbreak{}Robust}). Extension beyond the paper. The robust learning entry: the integer learning entry clamped to \([-1, 1]\); \(0\) means no information.

\textbf{Theorem} (\texttt{learn\allowbreak{}Robust\_\allowbreak{}mem}). Extension beyond the paper. For every integer \(L\), the robust learning entry lies in \([-1, 1]\).

\textbf{Theorem} (\texttt{learn\allowbreak{}Robust\_\allowbreak{}eq}). Extension beyond the paper. If \(-1 \le L \le 1\), the robust learning entry equals \(L\).

\textbf{Definition} (\texttt{update\allowbreak{}Risk\allowbreak{}Robust}). Extension beyond the paper. The robust learning update: the Eq. 7 update with the learning entry clamped to \([-1, 1]\) and the result clamped to \([1/2, 2]\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\allowbreak{}Robust\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. For every \(r\), \(\beta\), \(S_i\) and \(L\), including \(\beta\) outside \((0, 1)\) and \(L\) outside \([-1, 1]\), the robust learning update lies in \([1/2, 2]\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}update\allowbreak{}Risk}). Extension beyond the paper. If \(L \in [-1, 1]\) and the Eq. 7 result lies in \([1/2, 2]\), the robust learning update equals Eq. 7.

\textbf{Definition} (\texttt{risk\allowbreak{}Trajectory\allowbreak{}Robust}). Extension beyond the paper. The trajectory of the robust learning update under a repeated outcome, from zero learning.

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\allowbreak{}Robust\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. After every round \(k \ge 1\), the robust trajectory lies in \([1/2, 2]\), for every \(r\), \(\beta\), \(S_i\) and outcome.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining/RiskLearning.lean}{Bargaining/RiskLearning.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

namespace Bargaining

/-!
#### Risk Normalization and Reinforcement Learning (`Bargaining/RiskLearning.lean`)

Formalizes items `D11`, `D12`, `T14`, `D13`, `D14`, and `T15` from
`source_paraphrase.md`.
-/

/--
`D11`: Normalized risk score R_i (Eq. 5).
Paraphrase: "R = (2 S_act - S_max - S_min) / (S_max - S_min)."
-/
noncomputable def riskScore (Sact Smax Smin : ℝ) : ℝ :=
  (((2 : ℕ) : ℝ) * Sact - Smax - Smin) / (Smax - Smin)

/--
`D12`: Security / risk exponent r_i (Eq. 6).
Paraphrase: "r(R) = (1 - R/3) / (1 + R/3)."
-/
noncomputable def riskFactor (R : ℝ) : ℝ :=
  (1 - R / ((3 : ℕ) : ℝ)) / (1 + R / ((3 : ℕ) : ℝ))

/--
`T14` (Part 1): Normalized risk score lies in [-1, 1].
Paraphrase: "Whenever S_min ≤ S_act ≤ S_max and S_min < S_max, -1 ≤ R ≤ 1."
-/
theorem riskScore_mem_Icc {Sact Smax Smin : ℝ}
    (hmin : Smin ≤ Sact) (hmax : Sact ≤ Smax) (hlt : Smin < Smax) :
    -1 ≤ riskScore Sact Smax Smin ∧ riskScore Sact Smax Smin ≤ 1 := by
  unfold riskScore
  push_cast
  have hpos : 0 < Smax - Smin := sub_pos.mpr hlt
  constructor
  · rw [le_div_iff₀ hpos]; linarith
  · rw [div_le_iff₀ hpos]; linarith

/-- `T14` (Part 2): Risk factor lies in [1/2, 2] for R ∈ [-1, 1]. -/
theorem riskFactor_mem_Icc {R : ℝ} (h1 : -1 ≤ R) (h2 : R ≤ 1) :
    1 / 2 ≤ riskFactor R ∧ riskFactor R ≤ 2 := by
  unfold riskFactor
  push_cast
  have hpos : 0 < 1 + R / 3 := by linarith
  constructor
  · rw [le_div_iff₀ hpos]; linarith
  · rw [div_le_iff₀ hpos]; linarith

/-- `T14` (Part 2): Exact endpoint and midpoint values of r(R). -/
theorem riskFactor_neg_one : riskFactor (-1) = 2 := by
  unfold riskFactor; norm_num

theorem riskFactor_zero : riskFactor 0 = 1 := by
  unfold riskFactor; norm_num

theorem riskFactor_one : riskFactor 1 = 1 / 2 := by
  unfold riskFactor; norm_num

/--
`T14` (Part 3): Strict antitonicity of r(R) on [-1, 1].
Paraphrase: "r is strictly decreasing on [-1, 1]: -1 ≤ R_1 < R_2 ≤ 1 ⟹ r(R_2) < r(R_1)."
-/
theorem riskFactor_strictAntiOn {R₁ R₂ : ℝ}
    (h1 : -1 ≤ R₁) (h2 : R₂ ≤ 1) (hlt : R₁ < R₂) :
    riskFactor R₂ < riskFactor R₁ := by
  unfold riskFactor
  push_cast
  have hd1 : 0 < 1 + R₁ / 3 := by linarith
  have hd2 : 0 < 1 + R₂ / 3 := by linarith
  rw [div_lt_div_iff₀ hd2 hd1]
  nlinarith

/--
`T14` (Part 4): Reciprocity r(-R) = (r(R))⁻¹ on [-1, 1].
-/
theorem riskFactor_neg {R : ℝ} (h1 : -1 ≤ R) (h2 : R ≤ 1) :
    riskFactor (-R) = (riskFactor R)⁻¹ := by
  unfold riskFactor
  push_cast
  rw [inv_div]
  have hnum : 1 - -R / 3 = 1 + R / 3 := by ring
  have hden : 1 + -R / 3 = 1 - R / 3 := by ring
  rw [hnum, hden]

/--
`D13`: Seven outcomes of an offer made by player i to player j (Section 3.2).
-/
inductive OfferOutcome where
  | noResponse
  | confrontationILoses
  | compromiseIMovesMore
  | iCapitulates
  | confrontationIWins
  | compromiseJMovesMore
  | jCapitulates
  deriving DecidableEq, Repr

/-- `D13`: Integer increment Δlearn ∈ {-3, -2, -1, 1, 2, 3} for each offer outcome. -/
def learnDelta : OfferOutcome → ℤ
  | .noResponse => -1
  | .confrontationILoses => -3
  | .compromiseIMovesMore => -2
  | .iCapitulates => -3
  | .confrontationIWins => 1
  | .compromiseJMovesMore => 2
  | .jCapitulates => 3

/-- `D13`: Single-round update of the learning matrix entry learn[i][j]. -/
def updateLearn (L : ℤ) (o : OfferOutcome) : ℤ :=
  L + learnDelta o

/--
`D14`: Reinforcement-learning risk update (Eq. 7).
Paraphrase: "r'_{ij} = r_{ij} + β * S_i * L."
-/
def updateRisk (r β Si : ℝ) (L : ℤ) : ℝ :=
  r + β * Si * (L : ℝ)

/-- `T15` (Part 1): Positive learn entry strictly increases r when β > 0 and S_i > 0. -/
theorem updateRisk_gt_of_pos {r β Si : ℝ} {L : ℤ}
    (hβ : 0 < β) (hS : 0 < Si) (hL : 0 < L) :
    r < updateRisk r β Si L := by
  unfold updateRisk
  have hL' : (0 : ℝ) < (L : ℝ) := Int.cast_pos.mpr hL
  nlinarith [mul_pos hβ hS]

/-- `T15` (Part 1): Negative learn entry strictly decreases r when β > 0 and S_i > 0. -/
theorem updateRisk_lt_of_neg {r β Si : ℝ} {L : ℤ}
    (hβ : 0 < β) (hS : 0 < Si) (hL : L < 0) :
    updateRisk r β Si L < r := by
  unfold updateRisk
  have hL' : (L : ℝ) < 0 := Int.cast_lt_zero.mpr hL
  nlinarith [mul_pos hβ hS]

/-- `T15` (Part 1): Indifferent player (S_i = 0) does not update r. -/
theorem updateRisk_salience_zero (r β : ℝ) (L : ℤ) :
    updateRisk r β 0 L = r := by
  unfold updateRisk
  ring

/-- Iterated RL risk update over k rounds with constant outcome o (starting from L = 0). -/
def iterateRisk (r β Si : ℝ) (o : OfferOutcome) : ℕ → (ℝ × ℤ)
  | 0 => (r, 0)
  | k + 1 =>
    let (rk, Lk) := iterateRisk r β Si o k
    let L' := updateLearn Lk o
    (updateRisk rk β Si L', L')

/--
`T15` (Part 2): At the paper's default β = 1/100, S_i = 1, r_0 = 1/2, even a single
no-response round (L = -1) pushes r below 1/2.
-/
theorem updateRisk_default_escapes_below_half :
    updateRisk (1 / 2) (1 / 100) 1 (-1) = 49 / 100 ∧
    updateRisk (1 / 2) (1 / 100) 1 (-1) < 1 / 2 := by
  unfold updateRisk
  norm_num

/--
`T15` (Part 2): For any β > 0, S_i > 0, and initial r, sufficiently negative L pushes
updateRisk strictly below 0 (and hence out of [1/2, 2]).
-/
theorem updateRisk_escapes_below_zero {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si) :
    ∃ L : ℤ, L < 0 ∧ updateRisk r β Si L < 0 := by
  have hpos : 0 < β * Si := mul_pos hβ hS
  obtain ⟨m, hm⟩ := exists_nat_gt (max 0 (r / (β * Si)))
  refine ⟨-(m : ℤ) - 1, by omega, ?_⟩
  unfold updateRisk
  have hm1 : r / (β * Si) < (m : ℝ) := lt_of_le_of_lt (le_max_right _ _) hm
  have hm2 : r < (m : ℝ) * (β * Si) := (div_lt_iff₀ hpos).mp hm1
  push_cast
  nlinarith

/--
`T15` (Part 2): For any β > 0, S_i > 0, and initial r, sufficiently positive L pushes
updateRisk strictly above 2 (out of [1/2, 2]).
-/
theorem updateRisk_escapes_above_two {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si) :
    ∃ L : ℤ, 0 < L ∧ 2 < updateRisk r β Si L := by
  have hpos : 0 < β * Si := mul_pos hβ hS
  obtain ⟨m, hm⟩ := exists_nat_gt (max 0 ((2 - r) / (β * Si)))
  refine ⟨(m : ℤ) + 1, by omega, ?_⟩
  unfold updateRisk
  have hm1 : (2 - r) / (β * Si) < (m : ℝ) := lt_of_le_of_lt (le_max_right _ _) hm
  have hm2 : 2 - r < (m : ℝ) * (β * Si) := (div_lt_iff₀ hpos).mp hm1
  push_cast
  nlinarith

/-! ## Extensions beyond the paper (X2): repeated-outcome trajectory and clamped update -/

/-- Learning entry after k rounds of the same outcome, starting from zero learning. -/
def learnAfter (o : OfferOutcome) (k : ℕ) : ℤ :=
  (k : ℤ) * learnDelta o

/--
X2: Trajectory of the Eq. 7 update from zero learning under the repeated outcome o.
One round adds β S_i times the learning entry after that round.
-/
noncomputable def riskTrajectory (r β Si : ℝ) (o : OfferOutcome) : ℕ → ℝ
  | 0 => r
  | k + 1 => updateRisk (riskTrajectory r β Si o k) β Si (learnAfter o (k + 1))

/-- X2: robust update, the Eq. 7 update clamped to [1/2, 2]. -/
noncomputable def updateRiskClamped (r β Si : ℝ) (L : ℤ) : ℝ :=
  max (1 / ((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) (updateRisk r β Si L))

/-- X2: trajectory of the clamped update under a repeated outcome, from zero learning. -/
noncomputable def riskTrajectoryClamped (r β Si : ℝ) (o : OfferOutcome) : ℕ → ℝ
  | 0 => r
  | k + 1 => updateRiskClamped (riskTrajectoryClamped r β Si o k) β Si (learnAfter o (k + 1))

/-! ## Extensions beyond the paper (X7): robust learning update -/

/--
X7: robust learning entry. The learning entry, an integer, clamped to [-1, 1];
0 means no information.
-/
noncomputable def learnRobust (L : ℤ) : ℝ := max (-1) (min 1 (L : ℝ))

/-- X7 (b): the robust learning entry lies in [-1, 1] for every integer learning value. -/
theorem learnRobust_mem (L : ℤ) : -1 ≤ learnRobust L ∧ learnRobust L ≤ 1 :=
  ⟨le_max_left _ _, max_le (by norm_num) (min_le_left _ _)⟩

/-- X7 (a): the robust learning entry equals L when L ∈ [-1, 1]. -/
theorem learnRobust_eq {L : ℤ} (h1 : -1 ≤ (L : ℝ)) (h2 : (L : ℝ) ≤ 1) :
    learnRobust L = (L : ℝ) :=
  by unfold learnRobust; rw [min_eq_right h2, max_eq_right h1]

/--
X7: robust learning update. The Eq. 7 update with the learning entry clamped to [-1, 1]
and the result clamped to [1/2, 2].
-/
noncomputable def updateRiskRobust (r β Si : ℝ) (L : ℤ) : ℝ :=
  max (1 / ((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) (r + β * Si * learnRobust L))

/-- X7 (b): the robust learning update lies in [1/2, 2] for every r, β, S_i and L, including β outside (0, 1) and L outside [-1, 1]. -/
theorem updateRiskRobust_mem_Icc (r β Si : ℝ) (L : ℤ) :
    1 / ((2 : ℕ) : ℝ) ≤ updateRiskRobust r β Si L ∧
      updateRiskRobust r β Si L ≤ ((2 : ℕ) : ℝ) :=
  ⟨le_max_left _ _, max_le (by norm_num) (min_le_left _ _)⟩

/-- X7 (a): if L ∈ [-1, 1] and the Eq. 7 result lies in [1/2, 2], the robust update equals Eq. 7. -/
theorem updateRiskRobust_eq_updateRisk {r β Si : ℝ} {L : ℤ}
    (h1 : -1 ≤ (L : ℝ)) (h2 : (L : ℝ) ≤ 1)
    (hlo : 1 / ((2 : ℕ) : ℝ) ≤ updateRisk r β Si L) (hhi : updateRisk r β Si L ≤ ((2 : ℕ) : ℝ)) :
    updateRiskRobust r β Si L = updateRisk r β Si L := by
  unfold updateRiskRobust
  rw [learnRobust_eq h1 h2]
  unfold updateRisk at hlo hhi ⊢
  rw [min_eq_right hhi, max_eq_right hlo]

/-- X7: trajectory of the robust learning update under a repeated outcome, from zero learning. -/
noncomputable def riskTrajectoryRobust (r β Si : ℝ) (o : OfferOutcome) : ℕ → ℝ
  | 0 => r
  | k + 1 => updateRiskRobust (riskTrajectoryRobust r β Si o k) β Si (learnAfter o (k + 1))

/-- X7 (b): after every round k ≥ 1 the robust trajectory lies in [1/2, 2], for every r, β, S_i and outcome. -/
theorem riskTrajectoryRobust_mem_Icc (r β Si : ℝ) (o : OfferOutcome) (k : ℕ) :
    1 / ((2 : ℕ) : ℝ) ≤ riskTrajectoryRobust r β Si o (k + 1) ∧
      riskTrajectoryRobust r β Si o (k + 1) ≤ ((2 : ℕ) : ℝ) :=
  updateRiskRobust_mem_Icc _ _ _ _

end Bargaining
\end{lstlisting}

\clearpage
\section{Numeric Case Studies}\label{numeric-case-studies}

The three numeric case studies: the oil floor price (E1, Tables 1-2), the delay before EU emission standards for medium-sized automobiles (E2, Table 3), and Iran's 2013 presidential election (E3, Table 4). The input data are encoded exactly as rational numbers, and total weights, initial weighted medians, and the Table 1 versus Table 2 discrepancy on MILITARY's initial position are checked by exact rational arithmetic.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section5-265d133c1f.png}
\caption{Declaration dependency graph for Numeric Case Studies}
\end{figure}

\subsection{Exact rational checks of the three case-study inputs}\label{exact-rational-checks-of-the-three-case-study-inputs}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item E1: Case Study 1 --- Oil Floor Price (Tables 1 and 2, 17 Players)}
Exact rational encoding of the 17-player oil floor price dataset from Table 1 (and the Table 2 variant where \texttt{MILITARY} has initial position \(14.00\) instead of \(14.10\)). - Total voting weight \(W = 4181/400 = 10.4525\). - Initial weighted median (and Eq. 1 total-support winner) is \texttt{BUSINESS} at position \(55/4 = 13.75\) in both Table 1 and Table 2 variants, matching Table 2's reported initial Median Voter (\(13.75\)). - Discrepancy flagged: Table 1 lists \texttt{MILITARY} at \(14.10\) whereas Table 2 lists \texttt{MILITARY} at \(14.00\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item E2: Case Study 2 --- EU Automobile Emission Standards Delay (Table 3, 10 Players)}
Exact rational encoding of the 10-player emissions delay dataset from Table 3. - Total voting weight \(W = 677/1000 = 0.677\). - Initial weighted median is position \(7\) (held by Belgium, Ireland, and Greece).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item E3: Case Study 3 --- Iran 2013 Presidential Election (Table 4, 8 Players)}
Exact rational encoding of the 8-candidate election dataset from Table 4. - Total voting weight \(W = 2911/2000 = 1.4555\). - Initial weighted median is position \(5\) (held by Ghalibaf and Velayati), matching Round 1 of Figure 13.
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Bargaining/\allowbreak{}Case\allowbreak{}Studies.\allowbreak{}lean} (generated by Grok Bot (grok-bot); every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} Case-study data are lists of rational records (\texttt{Player\allowbreak{}Q}) so that all checks are decided by exact rational arithmetic. \texttt{is\allowbreak{}Weighted\allowbreak{}Median\allowbreak{}Q} is the rational analogue of \texttt{Is\allowbreak{}Weighted\allowbreak{}Median}; the median theorems prove that the stated position is a weighted median, not that it is the only one. Player names appear only in comments; the theorems refer to list indices (index 5 is MILITARY, index 9 is BUSINESS in the oil data).

\textbf{Structure} (\texttt{Player\allowbreak{}Q}). A rational stakeholder record with fields \(\operatorname{cap},\allowbreak \operatorname{pos},\allowbreak \operatorname{sal} : \mathbb{Q}\).

\textbf{Definition} (\texttt{Player\allowbreak{}Q.\allowbreak{}weight}). The rational weight \(c \cdot s\) of a record.

\textbf{Definition} (\texttt{total\allowbreak{}Weight\allowbreak{}Q}). The total rational weight \(\sum_k c_k s_k\) of a list of records.

\textbf{Definition} (\texttt{left\allowbreak{}Weight\allowbreak{}Q}). The left cumulative weight \(\sum_{x_k \le \mu} c_k s_k\) of a list of records.

\textbf{Definition} (\texttt{right\allowbreak{}Weight\allowbreak{}Q}). The right cumulative weight \(\sum_{\mu \le x_k} c_k s_k\) of a list of records.

\textbf{Definition} (\texttt{is\allowbreak{}Weighted\allowbreak{}Median\allowbreak{}Q}). A rational \(\mu\) is a weighted median of a list of records if \(W/2 \le \sum_{x_k \le \mu} c_k s_k\) and \(W/2 \le \sum_{\mu \le x_k} c_k s_k\).

\textbf{Instance} (\texttt{anonymous\ instance}). The predicate \(\operatorname{isWeightedMedianQ}\) is decidable, as a conjunction of rational inequalities.

\textbf{Definition} (\texttt{prob\allowbreak{}Success\allowbreak{}Q}). The refined probability of success on a rational list, with arguments \(x_i, x_j \in \mathbb{Q}\): let \(a_k =\allowbreak c_k s_k (|x_k - x_j| - |x_k - x_i|)\); the value is \(\bigl(\sum_{a_k > 0} a_k\bigr) / \bigl(\sum_k |a_k|\bigr)\).

\textbf{Definition} (\texttt{cs1Table1}). The 17 rational records of the oil floor price input from Table 1, in table order; index 5 (MILITARY) has position \(1410/100\) and index 9 (BUSINESS) has position \(1375/100\).

\textbf{Definition} (\texttt{cs1Table2}). The Table 1 list with its entry at index 5 replaced by the record with capability \(75/100\), position \(1400/100\), and salience \(75/100\), i.e.~MILITARY at position \(14.00\).

\textbf{Theorem} (\texttt{cs1\_\allowbreak{}total\allowbreak{}Weight}). The total weight of the Table 1 list is \(4181/400\).

\textbf{Theorem} (\texttt{cs1\_\allowbreak{}median\_\allowbreak{}is\_\allowbreak{}business}). In the Table 1 list, \(55/4\) is a weighted median.

\textbf{Theorem} (\texttt{cs1\_\allowbreak{}table2\_\allowbreak{}median\_\allowbreak{}is\_\allowbreak{}business}). In the Table 2 list, \(55/4\) is a weighted median.

\textbf{Theorem} (\texttt{cs1\_\allowbreak{}military\_\allowbreak{}discrepancy}). Entry 5 of the Table 1 list has position \(141/10\), entry 5 of the Table 2 list has position \(14\), and these two positions are unequal.

\textbf{Definition} (\texttt{cs2Table3}). The 10 rational records of the EU emission standards input from Table 3.

\textbf{Theorem} (\texttt{cs2\_\allowbreak{}total\allowbreak{}Weight}). The total weight of the Table 3 list is \(677/1000\).

\textbf{Theorem} (\texttt{cs2\_\allowbreak{}median\_\allowbreak{}is\_\allowbreak{}seven}). \(7\) is a weighted median of the Table 3 list.

\textbf{Theorem} (\texttt{cs2\_\allowbreak{}prob\allowbreak{}Success\_\allowbreak{}UK\_\allowbreak{}vs\_\allowbreak{}Germany}). On the Table 3 list, the refined probability of success for position \(10\) over position \(4\) (UK's position over Germany's position) is \(42/73\).

\textbf{Definition} (\texttt{cs3Table4}). The 8 rational records of the Iran 2013 election input from Table 4.

\textbf{Theorem} (\texttt{cs3\_\allowbreak{}total\allowbreak{}Weight}). The total weight of the Table 4 list is \(2911/2000\).

\textbf{Theorem} (\texttt{cs3\_\allowbreak{}median\_\allowbreak{}is\_\allowbreak{}five}). \(5\) is a weighted median of the Table 4 list.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining/CaseStudies.lean}{Bargaining/CaseStudies.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib

@[expose] public section

namespace Bargaining

/-!
#### Numeric Case Studies (`Bargaining/CaseStudies.lean`)

Exact rational (`ℚ`) formalization and verification of items `E1`, `E2`, and `E3` from
`source_paraphrase.md`.
-/

/-- Exact rational stakeholder entry (capability, position, salience). -/
structure PlayerQ where
  cap : ℚ
  pos : ℚ
  sal : ℚ
  deriving DecidableEq, Repr

/-- Effective voting weight c * s of a player. -/
def PlayerQ.weight (p : PlayerQ) : ℚ :=
  p.cap * p.sal

/-- Total voting weight ∑ c_k * s_k of a list of players. -/
def totalWeightQ (ps : List PlayerQ) : ℚ :=
  (ps.map PlayerQ.weight).sum

/-- Left cumulative weight ∑_{x_k ≤ μ} w_k. -/
def leftWeightQ (ps : List PlayerQ) (μ : ℚ) : ℚ :=
  ((ps.filter (fun p => decide (p.pos ≤ μ))).map PlayerQ.weight).sum

/-- Right cumulative weight ∑_{x_k ≥ μ} w_k. -/
def rightWeightQ (ps : List PlayerQ) (μ : ℚ) : ℚ :=
  ((ps.filter (fun p => decide (μ ≤ p.pos))).map PlayerQ.weight).sum

/-- Weighted median predicate on a rational player list. -/
def isWeightedMedianQ (ps : List PlayerQ) (μ : ℚ) : Prop :=
  totalWeightQ ps / ((2 : ℕ) : ℚ) ≤ leftWeightQ ps μ ∧ totalWeightQ ps / ((2 : ℕ) : ℚ) ≤ rightWeightQ ps μ

instance (ps : List PlayerQ) (μ : ℚ) : Decidable (isWeightedMedianQ ps μ) :=
  inferInstanceAs (Decidable (_ ∧ _))

/-- Refined Eq. (4) probability of success P_ref(x_i, x_j) on a rational player list. -/
def probSuccessQ (ps : List PlayerQ) (xi xj : ℚ) : ℚ :=
  let nets := ps.map (fun p => p.weight * (|p.pos - xj| - |p.pos - xi|))
  ((nets.filter (fun a => decide (0 < a))).sum) / ((nets.map abs).sum)

/-! ## E1. Case Study 1: Oil Floor Price (Tables 1 and 2, 17 Players) -/

/--
`E1`: 17-player oil floor price input from Table 1.
Index 5 is MILITARY (14.10 in Table 1); index 9 is BUSINESS (13.75).
-/
def cs1Table1 : List PlayerQ :=
  [ ⟨65/100, 1425/100, 80/100⟩, -- HAWKS
    ⟨85/100, 1420/100, 85/100⟩, -- IRAN
    ⟨55/100, 1420/100, 65/100⟩, -- RUSSIA
    ⟨70/100, 1410/100, 75/100⟩, -- IPEC
    ⟨50/100, 1410/100, 75/100⟩, -- GULF
    ⟨75/100, 1410/100, 75/100⟩, -- MILITARY (Table 1: 14.10)
    ⟨65/100, 1400/100, 90/100⟩, -- KUWAIT
    ⟨85/100, 1395/100, 85/100⟩, -- TRIBALS
    ⟨95/100, 1390/100, 90/100⟩, -- RELIGIOUS LEADERS
    ⟨60/100, 1375/100, 80/100⟩, -- BUSINESS
    ⟨95/100, 1340/100, 95/100⟩, -- SULTAN
    ⟨45/100, 1335/100, 75/100⟩, -- MAJLIS
    ⟨1,      1325/100, 90/100⟩, -- ABDULLAH
    ⟨105/100, 1300/100, 90/100⟩, -- FAHD
    ⟨60/100, 1300/100, 70/100⟩, -- USA
    ⟨80/100, 1290/100, 85/100⟩, -- NAZER
    ⟨75/100, 1285/100, 75/100⟩  -- EUR/JPN
  ]

/-- `E1`: Table 2 variant where MILITARY (index 5) has initial position 14.00 instead of 14.10. -/
def cs1Table2 : List PlayerQ :=
  cs1Table1.set 5 ⟨75/100, 1400/100, 75/100⟩

/-- `E1`: Total voting weight of Case Study 1 is 4181/400 = 10.4525. -/
theorem cs1_totalWeight : totalWeightQ cs1Table1 = 4181 / 400 := by
  norm_num [totalWeightQ, PlayerQ.weight, cs1Table1]

/--
`E1`: Initial weighted median of Case Study 1 (Table 1) is BUSINESS at 13.75 (55/4),
matching Table 2's reported initial Median Voter.
-/
theorem cs1_median_is_business : isWeightedMedianQ cs1Table1 (55 / 4) := by
  unfold isWeightedMedianQ
  rw [cs1_totalWeight]
  norm_num [leftWeightQ, rightWeightQ, PlayerQ.weight, cs1Table1]

/-- `E1`: Under the Table 2 variant (MILITARY = 14.00), BUSINESS at 13.75 remains the median. -/
theorem cs1_table2_median_is_business : isWeightedMedianQ cs1Table2 (55 / 4) := by
  unfold isWeightedMedianQ
  norm_num [totalWeightQ, leftWeightQ, rightWeightQ, PlayerQ.weight, cs1Table2, cs1Table1]

/-- `E1`: Table 1 vs Table 2 input discrepancy on MILITARY (14.10 vs 14.00). -/
theorem cs1_military_discrepancy :
    (cs1Table1[5]'(by decide)).pos = 141 / 10 ∧
    (cs1Table2[5]'(by decide)).pos = 14 ∧
    (cs1Table1[5]'(by decide)).pos ≠ (cs1Table2[5]'(by decide)).pos := by
  norm_num [cs1Table1, cs1Table2]

/-! ## E2. Case Study 2: EU Automobile Emission Standards Delay (Table 3, 10 Players) -/

/--
`E2`: 10-player automobile emission standards dataset from Table 3.
Order: Netherlands, Belgium, Luxembourg, Germany, France, Italy, UK, Ireland, Denmark, Greece.
-/
def cs2Table3 : List PlayerQ :=
  [ ⟨8/100,  4,  80/100⟩, -- Netherlands
    ⟨8/100,  7,  40/100⟩, -- Belgium
    ⟨3/100,  4,  20/100⟩, -- Luxembourg
    ⟨16/100, 4,  80/100⟩, -- Germany
    ⟨16/100, 10, 60/100⟩, -- France
    ⟨16/100, 10, 60/100⟩, -- Italy
    ⟨16/100, 10, 90/100⟩, -- UK
    ⟨5/100,  7,  10/100⟩, -- Ireland
    ⟨5/100,  4,  1⟩,      -- Denmark
    ⟨8/100,  7,  70/100⟩  -- Greece
  ]

/-- `E2`: Total voting weight of Case Study 2 is 677/1000 = 0.677. -/
theorem cs2_totalWeight : totalWeightQ cs2Table3 = 677 / 1000 := by
  norm_num [totalWeightQ, PlayerQ.weight, cs2Table3]

/-- `E2`: Initial weighted median of Case Study 2 is 7 (Belgium, Ireland, Greece). -/
theorem cs2_median_is_seven : isWeightedMedianQ cs2Table3 7 := by
  unfold isWeightedMedianQ
  rw [cs2_totalWeight]
  norm_num [leftWeightQ, rightWeightQ, PlayerQ.weight, cs2Table3]

/-- `E2`: Refined Eq. (4) win probability for UK (pos 10) vs Germany (pos 4) is 42/73. -/
theorem cs2_probSuccess_UK_vs_Germany : probSuccessQ cs2Table3 10 4 = 42 / 73 := by
  norm_num [probSuccessQ, PlayerQ.weight, cs2Table3]

/-! ## E3. Case Study 3: Iran 2013 Presidential Election (Table 4, 8 Players) -/

/--
`E3`: 8-candidate Iran 2013 presidential election dataset from Table 4.
Order: Jalili, Haddad, Gharazi, Rezayi, Ghalibaf, Velayati, Ruhani, Aref.
-/
def cs3Table4 : List PlayerQ :=
  [ ⟨24/100, 1,  70/100⟩, -- Jalili
    ⟨8/100,  2,  1⟩,      -- Haddad
    ⟨1/100,  4,  1⟩,      -- Gharazi
    ⟨20/100, 4,  60/100⟩, -- Rezayi
    ⟨64/100, 5,  1⟩,      -- Ghalibaf
    ⟨7/100,  5,  25/100⟩, -- Velayati
    ⟨21/100, 8,  1⟩,      -- Ruhani
    ⟨30/100, 10, 70/100⟩  -- Aref
  ]

/-- `E3`: Total voting weight of Case Study 3 is 2911/2000 = 1.4555. -/
theorem cs3_totalWeight : totalWeightQ cs3Table4 = 2911 / 2000 := by
  norm_num [totalWeightQ, PlayerQ.weight, cs3Table4]

/--
`E3`: Initial weighted median of Case Study 3 is 5 (Ghalibaf and Velayati),
matching Round 1 of Figure 13.
-/
theorem cs3_median_is_five : isWeightedMedianQ cs3Table4 5 := by
  unfold isWeightedMedianQ
  rw [cs3_totalWeight]
  norm_num [leftWeightQ, rightWeightQ, PlayerQ.weight, cs3Table4]

end Bargaining
\end{lstlisting}

\clearpage
\section{Offer-Scenario Decisions, Rule Divergence, and Reachable Trajectories}\label{offer-scenario-decisions-rule-divergence-and-reachable-trajectories}

Decision-level results proved beyond both Eftekhari and Rahimi (2014) \cite{EftekhariRahimi2014} and Karimi and Rahimi (2024) \cite{KarimiRahimi2024}: when moving from the 2014 printed Eq. (4) denominator to the 2024 absolute-support denominator changes Preana's selected offer scenario, illustrated on Case Studies 2 and 3 (X8); non-vacuous empty-profile coverage via a position-based win probability (X9); an exact decomposition characterizing when Preana's aggregate-distance rule diverges from weighted majority on the line, with a 3-player tightness example and a Case Study 1 scenario flip (X10); and endogenous multi-round bargaining trajectories for Eftekhari and Rahimi's Eq. (7) reinforcement-learning update (not used in Karimi and Rahimi 2024) showing nonpositive-risk escape (with utility vanishing at \(r = 0\) and strictly negative for \(r < 0\)) and a round-8 scenario flip between clamped and unclamped updates at Case Study 3 parameters (X11).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section8-44b1080dd3.png}
\caption{Declaration dependency graph for Offer-Scenario Decisions, Rule Divergence, and Reachable Trajectories}
\end{figure}

\subsection{Offer-scenario decisions, rule divergence, and reachable trajectories}\label{offer-scenario-decisions-rule-divergence-and-reachable-trajectories-1}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X8: Offer-Scenario Selection and Impact of the Probability Refinement (Extension beyond the paper)}
Evaluating the six-sector scenario classifier \texttt{classify\allowbreak{}Scenario} (using the \(e_i + e_j = 0\) modeling choice with equality assigned to \texttt{compromise}) with the all-players printed Eq. (4) win probability versus the all-players refined \(\sum_k |a_k|\) variant---while holding \(Q\) and the utility bases fixed---yields: - \textbf{Sign-flip invariance}: flipping the sign of \(e_i\) strictly across \(0\) changes the selected scenario for every opponent utility \(e_j\) (\texttt{classify\allowbreak{}Scenario\_\allowbreak{}ne\_\allowbreak{}of\_\allowbreak{}sign\_\allowbreak{}flip}). - \textbf{Exact threshold characterization}: for \(S_j > 0\) and \(U_{fi} < U_{si}\), \(E(U)(P) > 0 \iff P > P^*\) where \(P^* =\allowbreak -E(U)(0) / (S_j (U_{si} - U_{fi}))\) (\texttt{expected\allowbreak{}Utility\_\allowbreak{}pos\_\allowbreak{}iff\_\allowbreak{}gt\_\allowbreak{}threshold}). - \textbf{Out-of-range challenge theorem}: inheriting \(S_j > 0\) and \(U_{fi} < U_{si}\) (which give positive slope in \(P\)), whenever \(E(U)(1) \le 0\) so no valid probability \(P \in [0, 1]\) yields positive expected utility, any out-of-range \(P_{\text{bad}} > P^*\) yields \(E(U)(P_{\text{bad}}) > 0\) and selects a different scenario from every valid \(P \in [0, 1]\) (\texttt{challenge\_\allowbreak{}of\_\allowbreak{}prob\_\allowbreak{}gt\_\allowbreak{}one}). - \textbf{Unequal vs.~balanced mixed support (all players)}: when both positive and negative all-player support sums are nonzero and positive support exceeds the magnitude of negative support, the printed Eq. (4) formula exceeds \(1\) in one direction and is negative in the other, while the refined formula stays in \((1/2, 1)\) (\texttt{prob\allowbreak{}Success\allowbreak{}Printed\_\allowbreak{}out\_\allowbreak{}of\_\allowbreak{}unit\_\allowbreak{}of\_\allowbreak{}mixed\_\allowbreak{}support}). Under balanced mixed support (equal totals), the printed denominator is \(0\) (mathematically undefined; Lean's totalized division returns \(0\)). - \textbf{Case-study scenario changes}: at \(Q = 1, r = 1\) (holding \(Q\) and the utility bases fixed, under the \(e_i + e_j = 0\) classifier convention), in Case Study 2 (Table 3 row 1 Belgium {[}cap 0.08, pos 7, sal 0.40{]} vs row 4 France {[}cap 0.16, pos 10, sal 0.60{]}) the all-players printed Eq. (4) probabilities \(341/5\) and \(-336/5\) yield \(e_i = 81.64, e_j = -53.56\) (\(e_i + e_j = 28.08 \ge 0\)) and select \texttt{compromise}, whereas the refined probabilities \(341/677\) and \(336/677\) select \texttt{conflict} (\texttt{cs2\_\allowbreak{}belgium\_\allowbreak{}france\_\allowbreak{}scenario\_\allowbreak{}flip}); in Case Study 3 (Table 4 row 4 Ghalibaf vs row 0 Jalili) the all-players printed formula selects \texttt{j\allowbreak{}Acquiesces} whereas the refined probabilities \(2285/2701\) and \(416/2701\) select \texttt{compromise} (\texttt{cs3\_\allowbreak{}ghalibaf\_\allowbreak{}jalili\_\allowbreak{}scenario\_\allowbreak{}flip}).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X9: Non-Vacuous Empty-Profile Coverage (Extension beyond the paper)}
A position-based robust win probability \texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust\ p\ xi\ xj} takes arbitrary real positions \(x_i, x_j \in \mathbb{R}\), agrees with \texttt{prob\allowbreak{}Success\allowbreak{}Robust} on indexed players, and evaluates non-vacuously on \texttt{empty\allowbreak{}Profile\ :\ Profile\ 0} to \(1/2\) for every \(x_i, x_j \in \mathbb{R}\). On \texttt{empty\allowbreak{}Profile}, the total weight is \(0\) and every \(\mu \in \mathbb{R}\) is a weighted median.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X10: Divergence Characterization Between Aggregate Distance and Weighted Majority (Extension beyond the paper)}
For any profile \(p\) and positions \(y < z\) with midpoint \(m = (y + z)/2\), Preana's unnormalized pairwise vote satisfies the exact decomposition \[\tilde{v}(y, z) = (z - y)\bigl(M(y, z) - M(z, y)\bigr) - 2 \sum_{y < x_k < m} w_k (x_k - y) + 2 \sum_{m < x_k < z} w_k (z - x_k).\] Consequently: - When no positive-weight player lies strictly in \((y, z)\), \(\tilde{v}(y,\allowbreak z) =\allowbreak (z - y)(M(y,\allowbreak z) - M(z,\allowbreak y))\), so aggregate distance and weighted majority agree identically (\texttt{unnorm\allowbreak{}Pairwise\allowbreak{}Vote\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}no\_\allowbreak{}interior}, \texttt{aggregate\allowbreak{}Distance\_\allowbreak{}iff\_\allowbreak{}weighted\allowbreak{}Majority\_\allowbreak{}of\_\allowbreak{}no\_\allowbreak{}interior}). - A positive-weight interior voter strictly in \((y, z)\) is necessary for disagreement (\texttt{exists\_\allowbreak{}interior\_\allowbreak{}voter\_\allowbreak{}of\_\allowbreak{}divergence}), though not sufficient (the rules can still agree when interior voters are present). Directionally, if weighted majority \emph{weakly} prefers \(y\) to \(z\) (including a tie) while aggregate distance \emph{strictly} prefers \(z\) to \(y\), some positive-weight voter lies in \((y, m)\) (\texttt{exists\_\allowbreak{}left\_\allowbreak{}interior\_\allowbreak{}voter\_\allowbreak{}of\_\allowbreak{}divergence}); symmetrically, weak majority preference for \(z\) with strict aggregate-distance preference for \(y\) implies a positive-weight voter in \((m, z)\) (\texttt{exists\_\allowbreak{}right\_\allowbreak{}interior\_\allowbreak{}voter\_\allowbreak{}of\_\allowbreak{}divergence}). - Both rules share every weighted median as a weak Condorcet and weighted-majority winner (\texttt{weighted\allowbreak{}Median\_\allowbreak{}shared\_\allowbreak{}winner}). - Tightness and offer-decision impact: under the \(e_i + e_j = 0\) classifier modeling choice at \(Q = 1, r = 1\), in a 3-player profile with a single interior voter at \(4 \in (0, 5)\) (\texttt{divergence\allowbreak{}Profile3\_\allowbreak{}scenario\_\allowbreak{}flip}) and in Case Study 1 (Table 1 row 0 HAWKS {[}cap 0.65, pos 14.25, sal 0.80{]} vs row 12 ABDULLAH {[}cap 1.00, pos 13.25, sal 0.90{]}, \texttt{cs1\_\allowbreak{}hawks\_\allowbreak{}abdullah\_\allowbreak{}rule\_\allowbreak{}divergence}), the two rules diverge and change the selected offer scenario from \texttt{compromise} (aggregate distance) to \texttt{conflict} (weighted majority).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X11: Endogenous Bargaining Trajectories, Risk Inversion, and Clamping Impact (Extension beyond the paper)}
In an endogenous multi-round bargaining loop (\texttt{bargaining\allowbreak{}Run} and \texttt{bargaining\allowbreak{}Run\allowbreak{}Clamped}), player \(i\) initiates a challenge in round \(k\) whenever \texttt{endogenous\allowbreak{}EU} at the current risk factor \(r_k\) is strictly positive, recording outcome \(o\) and updating \((L, r)\) via Eq. (7) (unclamped or clamped to \([1/2, 2]\)); otherwise player \(i\) makes no challenge and the risk and learning state \((r, L)\) is unchanged (the \texttt{stalemate} label in \texttt{classify\allowbreak{}Scenario} requires both \(e_i \le 0\) and \(e_j \le 0\)). - \textbf{Risk-inversion theorem}: for \(0 < d < 1\), \(S_j \in [0, 1]\), and \(P \in (1/2, 1]\), \texttt{endogenous\allowbreak{}EU} at \(Q = 1\) is strictly positive for all \(r \in (0, 1]\) (by concavity of \(x \mapsto x^r\)) and strictly negative for all \(r < 0\) (by AM-GM on \(a^r, c^r\)) (\texttt{endogenous\allowbreak{}EU\_\allowbreak{}pos\_\allowbreak{}of\_\allowbreak{}r\_\allowbreak{}mem\_\allowbreak{}Ioc}, \texttt{endogenous\allowbreak{}EU\_\allowbreak{}neg\_\allowbreak{}of\_\allowbreak{}r\_\allowbreak{}neg}). - \textbf{General reachable escape}: under the utility assumptions (\(0 < d < 1,\allowbreak S_j \in [0,\allowbreak 1],\allowbreak P \in (1/2,\allowbreak 1]\)) together with positive learning rate (\(\beta > 0\)), positive challenging-player salience (\(S_i > 0\)), initial risk \(r_0 \in [1/2, 1]\), and the same negative-learning outcome (\texttt{learnDelta\ o\ \textless{}\ 0}) at every challenge, the clamped trajectory remains in \([1/2, 1]\) with positive expected utility at every round (\texttt{bargaining\allowbreak{}Run\allowbreak{}Clamped\_\allowbreak{}stays\_\allowbreak{}pos}), whereas the unclamped endogenous trajectory reaches a finite round with \(r_k \le 0\) (\texttt{bargaining\allowbreak{}Run\_\allowbreak{}exists\_\allowbreak{}nonpos}; at \(S_i = 0\), the unclamped risk remains at \(r_0\)). - \textbf{Case Study 3 instantiation}: at Ghalibaf vs Jalili parameters (\(\beta = 0.01\), \(S_i = 1\), \(S_j = 7/10\), all-players \(P = 2285/2701\), \(d = 4/9\), \(r_0 = 1\), \texttt{confrontation\allowbreak{}I\allowbreak{}Loses}), the unclamped trajectory starts at \(1\), escapes \([1/2, 2]\) at round 6 (\(r_6 = 37/100\)), and crosses below \(0\) at round 8 (\(r_8 = -8/100\)), while the clamped trajectory starts at \(1\), updates to \(97/100\) on round 1, and reaches the clamped value \(1/2\) at round 8, changing \texttt{classify\allowbreak{}Scenario} at reachable round 8 for every opponent utility \(e_j\) (\texttt{cs3\_\allowbreak{}ghalibaf\_\allowbreak{}jalili\_\allowbreak{}reachable\_\allowbreak{}escape\_\allowbreak{}and\_\allowbreak{}flip}).
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Bargaining/\allowbreak{}Decisions.\allowbreak{}lean} (generated by Grok Bot (grok-bot); every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Definition} (\texttt{player\allowbreak{}EU}). Expected utility of player \(i\) challenging player \(j\) under win probability \(P\), status-quo probability \(Q\), risk factor \(r\), issue span \(\Delta\), and median \(\mu\).

\textbf{Definition} (\texttt{offer\allowbreak{}Scenario}). Six-sector offer scenario classification for pair \((i, j)\) under win probabilities \(P_{ij}, P_{ji}\), status-quo probabilities \(Q_i, Q_j\), and risk factors \(r_i, r_j\), using \texttt{classify\allowbreak{}Scenario} (with the \(e_i + e_j = 0\) modeling choice assigning equality to \texttt{compromise}).

\textbf{Definition} (\texttt{offer\allowbreak{}Scenario\allowbreak{}Printed}). Offer scenario selected using the printed Eq. (4) win probability.

\textbf{Definition} (\texttt{offer\allowbreak{}Scenario\allowbreak{}Refined}). Offer scenario selected using the refined Eq. (4) win probability with \(\sum_k |a_k|\) in the denominator.

\textbf{Definition} (\texttt{eu\allowbreak{}Prob\allowbreak{}Threshold}). The zero-utility win-probability threshold \(P^*\) at which expected utility crosses zero, equal to \(-E(U)(0)\) divided by \(S_j (U_{si} - U_{fi})\).

\textbf{Theorem} (\texttt{classify\allowbreak{}Scenario\_\allowbreak{}ne\_\allowbreak{}of\_\allowbreak{}sign\_\allowbreak{}flip}). If \(e_{i,1}\) and \(e_{i,2}\) lie strictly on opposite sides of \(0\), then the classified scenarios for \((e_{i,1}, e_j)\) and \((e_{i,2}, e_j)\) differ for every opponent utility \(e_j\).

\textbf{Theorem} (\texttt{expected\allowbreak{}Utility\_\allowbreak{}pos\_\allowbreak{}iff\_\allowbreak{}gt\_\allowbreak{}threshold}). Whenever \(S_j > 0\) and \(U_{fi} < U_{si}\), \(E(U)(P) > 0\) if and only if \(P > P^*\).

\textbf{Theorem} (\texttt{challenge\_\allowbreak{}of\_\allowbreak{}prob\_\allowbreak{}gt\_\allowbreak{}one}). Inheriting \(S_j > 0\) and \(U_{fi} < U_{si}\) (which give positive slope in \(P\)), if \(E(U)(1) \le 0\) so no valid probability \(P \in [0, 1]\) yields positive expected utility, then any out-of-range \(P_{\mathrm{bad}} > P^*\) yields \(P_{\mathrm{bad}} > 1\), positive expected utility, and a strictly different classified scenario from every valid \(P_{\mathrm{valid}} \le 1\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Printed\_\allowbreak{}out\_\allowbreak{}of\_\allowbreak{}unit\_\allowbreak{}of\_\allowbreak{}mixed\_\allowbreak{}support}). Under unequal mixed all-player support (both positive and negative support sums positive, with positive support exceeding the magnitude of negative support), the printed Eq. (4) probability exceeds \(1\) in one direction and is negative in the reverse direction, while the refined probability lies in \((1/2, 1)\). (Under balanced mixed support, the printed denominator is \(0\) and Lean's totalized quotient returns \(0\).)

\textbf{Definition} (\texttt{cs2Profile}). Exact real-valued encoding of Case Study 2 (Table 3, EU emission standards, 10 players) as a \texttt{Profile\ 10}.

\textbf{Theorem} (\texttt{cs2\_\allowbreak{}belgium\_\allowbreak{}france\_\allowbreak{}scenario\_\allowbreak{}flip}). In Case Study 2 (Table 3 row 1 Belgium {[}cap 0.08, pos 7, sal 0.40{]} vs row 4 France {[}cap 0.16, pos 10, sal 0.60{]}, \(Q = 1, r = 1\)), the all-players printed Eq. (4) win probability is \(341/5\) and selects \texttt{compromise} (under the \(e_i + e_j = 0\) modeling choice), whereas the refined probability \(341/677\) selects \texttt{conflict}.

\textbf{Definition} (\texttt{cs3Profile}). Exact real-valued encoding of Case Study 3 (Table 4, Iran 2013 presidential election, 8 players) as a \texttt{Profile\ 8}.

\textbf{Theorem} (\texttt{cs3\_\allowbreak{}ghalibaf\_\allowbreak{}jalili\_\allowbreak{}scenario\_\allowbreak{}flip}). In Case Study 3 (Table 4 row 4 Ghalibaf vs row 0 Jalili, \(Q = 1, r = 1\)), the all-players printed Eq. (4) formula selects \texttt{j\allowbreak{}Acquiesces}, whereas the refined win probability \(2285/2701\) selects \texttt{compromise} (under the \(e_i + e_j = 0\) modeling choice).

\textbf{Definition} (\texttt{net\allowbreak{}Support\allowbreak{}Pos}). Position-based net support \(w_k (|x_k - x_j| - |x_k - x_i|)\) for arbitrary real positions \(x_i, x_j \in \mathbb{R}\).

\textbf{Definition} (\texttt{abs\allowbreak{}Support\allowbreak{}Sum\allowbreak{}Pos}). Position-based absolute-support denominator, equal to the sum over \(k\) of \(|w_k (|x_k - x_j| - |x_k - x_i|)|\).

\textbf{Definition} (\texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust}). Position-based robust win probability accepting arbitrary real positions \(x_i, x_j \in \mathbb{R}\) and defaulting to \(1/2\) on a zero denominator.

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}prob\allowbreak{}Success\allowbreak{}Robust}). On any indexed player pair \((i, j)\), \texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust} agrees with \texttt{prob\allowbreak{}Success\allowbreak{}Robust}.

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust\_\allowbreak{}empty\allowbreak{}Profile}). Non-vacuous empty-profile evaluation: for every \(x_i, x_j \in \mathbb{R}\), the position-based robust win probability on \texttt{empty\allowbreak{}Profile} equals \(1/2\).

\textbf{Theorem} (\texttt{empty\allowbreak{}Profile\_\allowbreak{}total\allowbreak{}Weight\_\allowbreak{}and\_\allowbreak{}median}). On \texttt{empty\allowbreak{}Profile}, total weight is \(0\) and every \(\mu \in \mathbb{R}\) is a weighted median.

\textbf{Theorem} (\texttt{unnorm\allowbreak{}Pairwise\allowbreak{}Vote\_\allowbreak{}eq\_\allowbreak{}majority\_\allowbreak{}sub\_\allowbreak{}interior}). Exact decomposition for \(y < z\) with midpoint \(m = (y + z)/2\): \(\tilde{v}(y,\allowbreak z) =\allowbreak (z - y)(M(y,\allowbreak z) - M(z,\allowbreak y)) - 2\sum_{y < x_k < m} w_k(x_k - y) + 2\sum_{m < x_k < z} w_k(z - x_k)\).

\textbf{Theorem} (\texttt{unnorm\allowbreak{}Pairwise\allowbreak{}Vote\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}no\_\allowbreak{}interior}). When no positive-weight player lies strictly in \((y, z)\), \(\tilde{v}(y,\allowbreak z) =\allowbreak (z - y)(M(y,\allowbreak z) - M(z,\allowbreak y))\).

\textbf{Theorem} (\texttt{aggregate\allowbreak{}Distance\_\allowbreak{}iff\_\allowbreak{}weighted\allowbreak{}Majority\_\allowbreak{}of\_\allowbreak{}no\_\allowbreak{}interior}). When no positive-weight player lies strictly in \((y, z)\), aggregate distance weakly prefers \(y\) to \(z\) if and only if weighted majority does.

\textbf{Theorem} (\texttt{exists\_\allowbreak{}left\_\allowbreak{}interior\_\allowbreak{}voter\_\allowbreak{}of\_\allowbreak{}divergence}). If \(y < z\), weighted majority weakly prefers \(y\) to \(z\), and aggregate distance strictly prefers \(z\) to \(y\), then some positive-weight player lies strictly in \((y, (y + z)/2)\).

\textbf{Theorem} (\texttt{exists\_\allowbreak{}right\_\allowbreak{}interior\_\allowbreak{}voter\_\allowbreak{}of\_\allowbreak{}divergence}). If \(y < z\), weighted majority weakly prefers \(z\) to \(y\), and aggregate distance strictly prefers \(y\) to \(z\), then some positive-weight player lies strictly in \(((y + z)/2, z)\).

\textbf{Theorem} (\texttt{exists\_\allowbreak{}interior\_\allowbreak{}voter\_\allowbreak{}of\_\allowbreak{}divergence}). A positive-weight interior voter strictly in \((y, z)\) is necessary for disagreement between aggregate distance and weighted majority on \(y < z\) (though not sufficient: the rules can still agree when interior voters are present).

\textbf{Theorem} (\texttt{weighted\allowbreak{}Median\_\allowbreak{}shared\_\allowbreak{}winner}). Every weighted median \(\mu\) is simultaneously a Condorcet winner under aggregate distance and a weighted-majority winner.

\textbf{Definition} (\texttt{prob\allowbreak{}Success\allowbreak{}Majority}). Weighted-majority win probability \(M(x_i,\allowbreak x_j) / (M(x_i,\allowbreak x_j) + M(x_j,\allowbreak x_i))\), defaulting to \(1/2\) on a zero denominator.

\textbf{Definition} (\texttt{offer\allowbreak{}Scenario\allowbreak{}Majority}). Offer scenario selected when win probabilities are computed by weighted majority rather than aggregate distance.

\textbf{Definition} (\texttt{divergence\allowbreak{}Profile3}). Minimal 3-player profile (positions \(0, 4, 10\); weights \(1, 2, 2\)) illustrating interior-voter divergence.

\textbf{Theorem} (\texttt{divergence\allowbreak{}Profile3\_\allowbreak{}scenario\_\allowbreak{}flip}). In \texttt{divergence\allowbreak{}Profile3} (\(Q = 1, r = 1\)), the interior voter at \(4 \in (0, 5)\) causes weighted majority to favor player \(0\) (\(3 > 2\)) while aggregate distance favors player \(2\) (\(\tilde{v} = -6\)), flipping the selected scenario from \texttt{compromise} to \texttt{conflict}.

\textbf{Definition} (\texttt{cs1Profile}). Exact real-valued encoding of Case Study 1 (Table 1, oil floor price, 17 players) as a \texttt{Profile\ 17}.

\textbf{Theorem} (\texttt{cs1\_\allowbreak{}hawks\_\allowbreak{}abdullah\_\allowbreak{}rule\_\allowbreak{}divergence}). In Case Study 1 (Table 1 row 0 HAWKS {[}cap 0.65, pos 14.25, sal 0.80{]} vs row 12 ABDULLAH {[}cap 1.00, pos 13.25, sal 0.90{]}, \(Q = 1, r = 1\)), weighted majority favors HAWKS (\(209/40 > 1899/400\)) whereas aggregate distance favors ABDULLAH (\(\tilde{v} = -2111/2000 < 0\)), changing the selected offer scenario (under the \(e_i + e_j = 0\) modeling choice) from \texttt{compromise} to \texttt{conflict}.

\textbf{Definition} (\texttt{endogenous\allowbreak{}EU}). Expected utility at \(Q = 1\) viewed as a function of the risk factor \(r\).

\textbf{Theorem} (\texttt{endogenous\allowbreak{}EU\_\allowbreak{}pos\_\allowbreak{}of\_\allowbreak{}r\_\allowbreak{}mem\_\allowbreak{}Ioc}). For \(0 < d < 1\), \(S_j \in [0, 1]\), and \(P \in (1/2, 1]\), \texttt{endogenous\allowbreak{}EU} is strictly positive for every \(r \in (0, 1]\) (by concavity of \(x \mapsto x^r\)).

\textbf{Theorem} (\texttt{endogenous\allowbreak{}EU\_\allowbreak{}neg\_\allowbreak{}of\_\allowbreak{}r\_\allowbreak{}neg}). Risk-inversion theorem: for \(0 < d < 1\), \(S_j \in [0, 1]\), and \(P \in (1/2, 1]\), \texttt{endogenous\allowbreak{}EU} is strictly negative for every \(r < 0\).

\textbf{Definition} (\texttt{bargaining\allowbreak{}Step}). Single round of the unclamped endogenous bargaining-and-learning dynamics: challenge and update \((L, r)\) via Eq. (7) when \texttt{endogenousEU\ \textgreater{}\ 0}; otherwise make no challenge and leave the risk and learning state \((r, L)\) unchanged.

\textbf{Definition} (\texttt{bargaining\allowbreak{}Step\allowbreak{}Clamped}). Single round of the clamped endogenous bargaining-and-learning dynamics: challenge and update \((L, r)\) via Eq. (7) clamped to \([1/2, 2]\) when \texttt{endogenousEU\ \textgreater{}\ 0}; otherwise make no challenge and leave \((r, L)\) unchanged.

\textbf{Definition} (\texttt{bargaining\allowbreak{}Run}). Multi-round unclamped endogenous bargaining trajectory initialized at \((r_0, 0)\).

\textbf{Definition} (\texttt{bargaining\allowbreak{}Run\allowbreak{}Clamped}). Multi-round clamped endogenous bargaining trajectory initialized at \((r_0, 0)\).

\textbf{Theorem} (\texttt{bargaining\allowbreak{}Run\_\allowbreak{}succ}). Internal recursion equation unfolding one step of \texttt{bargaining\allowbreak{}Run}.

\textbf{Theorem} (\texttt{bargaining\allowbreak{}Run\allowbreak{}Clamped\_\allowbreak{}succ}). Internal recursion equation unfolding one step of \texttt{bargaining\allowbreak{}Run\allowbreak{}Clamped}.

\textbf{Theorem} (\texttt{bargaining\allowbreak{}Run\allowbreak{}Clamped\_\allowbreak{}stays\_\allowbreak{}pos}). For \(0 < d < 1\), \(S_j \in [0, 1]\), \(P \in (1/2, 1]\), \(\beta > 0\), \(S_i > 0\), \(r_0 \in [1/2, 1]\), and a fixed negative-learning outcome (\texttt{learnDelta\ o\ \textless{}\ 0}) at every challenge, the clamped endogenous trajectory remains in \([1/2, 1]\) with positive expected utility at every round.

\textbf{Theorem} (\texttt{bargaining\allowbreak{}Run\_\allowbreak{}exists\_\allowbreak{}nonpos}). For \(0 < d < 1\), \(S_j \in [0, 1]\), \(P \in (1/2, 1]\), \(\beta > 0\), \(S_i > 0\), \(r_0 \in [1/2, 1]\), and a fixed negative-learning outcome (\texttt{learnDelta\ o\ \textless{}\ 0}) at every challenge, the unclamped endogenous trajectory reaches a finite round \(k\) with \(r_k \le 0\).

\textbf{Theorem} (\texttt{cs3\_\allowbreak{}ghalibaf\_\allowbreak{}jalili\_\allowbreak{}reachable\_\allowbreak{}escape\_\allowbreak{}and\_\allowbreak{}flip}). At Case Study 3 parameters (Ghalibaf vs Jalili, \(\beta = 0.01\), \(S_i = 1\), \(S_j = 7/10\), all-players \(P = 2285/2701\), \(d = 4/9\), \(r_0 = 1\), \texttt{confrontation\allowbreak{}I\allowbreak{}Loses}), the unclamped trajectory reaches \(r_6 = 37/100 < 1/2\) and \(r_8 = -8/100 < 0\) while the clamped trajectory (starting at \(1\), \(97/100\) after round 1) has clamped value \(1/2\) at round 8, changing \texttt{classify\allowbreak{}Scenario} at round 8 for every opponent utility \(e_j\).

\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining/Decisions.lean}{Bargaining/Decisions.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Bargaining.Basic
public import Bargaining.Probabilities
public import Bargaining.ExpectedUtility
public import Bargaining.RiskLearning
public import Bargaining.CaseStudies
public import Bargaining.Extensions

@[expose] public section

open scoped BigOperators Classical

namespace Bargaining

/-!
#### Offer-Scenario Decisions, Rule Divergence, and Reachable Trajectories (`Bargaining/Decisions.lean`)

Extends the formalization beyond the paper with four decision-level results:
1. Offer-scenario selection and when the refined win probability changes the selected scenario,
   including concrete instances from Case Studies 2 and 3.
2. Non-vacuous empty-profile coverage via position-based win probability.
3. Exact divergence characterization between Preana's aggregate-distance voting rule and
   weighted majority on the line, with a 3-player tightness example.
4. Endogenous multi-round bargaining and learning dynamics: risk-inversion theorem,
   reachable escape from `[1/2, 2]` and below `0`, and scenario-level impact of clamping,
   instantiated at Case Study 3 parameters with `β = 0.01`.
-/

/-! ## 1. Offer-Scenario Selection and Impact of the Probability Refinement -/

/--
Preana's expected utility for player `i` challenging player `j` with win probability `P`,
status-quo probability `Q`, risk factor `r`, issue span `span`, and median `μ`.
-/
noncomputable def playerEU {n : ℕ} (p : Profile n) (span μ Q r P : ℝ) (i j : Fin n) : ℝ :=
  let d := |p.pos i - p.pos j| / span
  expectedUtility (p.sal j) P Q (probPositiveChange (p.pos i) (p.pos j) μ)
    (utilSuccess d r) (utilFail d r) (utilStatusQuo r)
    (utilBetter (p.pos i) (p.pos j) μ span r)
    (utilWorse (p.pos i) (p.pos j) μ span r)

/--
Six-sector offer-scenario selection for pair `(i, j)` using `classifyScenario` (which models Figure 3's unspecified mixed-sign sector boundaries via `e_i + e_j = 0`, assigning equality to `compromise`)
under win probabilities `Pij`, `Pji`, status-quo probabilities `Qi`, `Qj`, and risk factors `ri`, `rj`.
-/
noncomputable def offerScenario {n : ℕ} (p : Profile n) (span μ Qi Qj ri rj Pij Pji : ℝ)
    (i j : Fin n) : Scenario :=
  classifyScenario (playerEU p span μ Qi ri Pij i j) (playerEU p span μ Qj rj Pji j i)

/-- Offer scenario selected using the paper's printed Eq. (4) win probability. -/
noncomputable def offerScenarioPrinted {n : ℕ} (p : Profile n) (span μ Qi Qj ri rj : ℝ)
    (i j : Fin n) : Scenario :=
  offerScenario p span μ Qi Qj ri rj (probSuccessPrinted p i j) (probSuccessPrinted p j i) i j

/-- Offer scenario selected using the refined Eq. (4) win probability (`∑ |a_k|` denominator). -/
noncomputable def offerScenarioRefined {n : ℕ} (p : Profile n) (span μ Qi Qj ri rj : ℝ)
    (i j : Fin n) : Scenario :=
  offerScenario p span μ Qi Qj ri rj (probSuccess p i j) (probSuccess p j i) i j

/-- Win-probability threshold `P*` at which `expectedUtility` crosses zero. -/
noncomputable def euProbThreshold (Sj Q T Usi Ufi Usq Ubi Uwi : ℝ) : ℝ :=
  -(expectedUtility Sj 0 Q T Usi Ufi Usq Ubi Uwi) / (Sj * (Usi - Ufi))

/--
Flipping the sign of `e_i` strictly across zero always changes the classified scenario,
for any opponent utility `e_j`.
-/
theorem classifyScenario_ne_of_sign_flip {ei₁ ei₂ ej : ℝ}
    (h : (0 < ei₁ ∧ ei₂ ≤ 0) ∨ (ei₁ ≤ 0 ∧ 0 < ei₂)) :
    classifyScenario ei₁ ej ≠ classifyScenario ei₂ ej := by
  unfold classifyScenario
  rcases h with ⟨h1, h2⟩ | ⟨h1, h2⟩
  · by_cases hej : 0 < ej
    · have hni₂ : ¬ 0 < ei₂ := not_lt.mpr h2
      have hnj : ¬ ej ≤ 0 := not_le.mpr hej
      simp only [h1, hej, h2, hni₂, hnj, and_true, and_false, false_and, ↓reduceIte]
      split_ifs <;> decide
    · have hej' : ej ≤ 0 := not_lt.mp hej
      have hni₁ : ¬ ei₁ ≤ 0 := not_le.mpr h1
      have hni₂ : ¬ 0 < ei₂ := not_lt.mpr h2
      simp only [h1, hej, hej', h2, hni₁, hni₂, and_true, and_false, false_and, ↓reduceIte]
      split_ifs <;> decide
  · by_cases hej : 0 < ej
    · have hni₁ : ¬ 0 < ei₁ := not_lt.mpr h1
      have hnj : ¬ ej ≤ 0 := not_le.mpr hej
      simp only [h1, hej, h2, hni₁, hnj, and_true, and_false, false_and, ↓reduceIte]
      split_ifs <;> decide
    · have hej' : ej ≤ 0 := not_lt.mp hej
      have hni₂ : ¬ ei₂ ≤ 0 := not_le.mpr h2
      have hni₁ : ¬ 0 < ei₁ := not_lt.mpr h1
      simp only [h1, hej, hej', h2, hni₁, hni₂, and_true, and_false, false_and, ↓reduceIte]
      split_ifs <;> decide

/-- Exact threshold characterization: `E(U)(P) > 0 ↔ P > P*` whenever `S_j > 0` and `U_fi < U_si`. -/
theorem expectedUtility_pos_iff_gt_threshold {Sj P Q T Usi Ufi Usq Ubi Uwi : ℝ}
    (hSj : 0 < Sj) (hU : Ufi < Usi) :
    0 < expectedUtility Sj P Q T Usi Ufi Usq Ubi Uwi ↔
      euProbThreshold Sj Q T Usi Ufi Usq Ubi Uwi < P := by
  have hm : 0 < Sj * (Usi - Ufi) := mul_pos hSj (sub_pos.mpr hU)
  have hlin : expectedUtility Sj P Q T Usi Ufi Usq Ubi Uwi =
      expectedUtility Sj 0 Q T Usi Ufi Usq Ubi Uwi + P * (Sj * (Usi - Ufi)) := by
    unfold expectedUtility
    ring
  rw [hlin, euProbThreshold, div_lt_iff₀ hm]
  constructor <;> intro h <;> linarith

/--
Out-of-range challenge theorem: if `E(U)(1) ≤ 0` (so no valid probability `P ∈ [0, 1]` yields
positive expected utility), then any out-of-range `P_bad > P*` produces positive expected
utility and selects a strictly different scenario from every valid `P_valid ∈ [0, 1]`.
-/
theorem challenge_of_prob_gt_one {Sj P_bad P_valid Q T Usi Ufi Usq Ubi Uwi ej : ℝ}
    (hSj : 0 < Sj) (hU : Ufi < Usi)
    (hno : expectedUtility Sj 1 Q T Usi Ufi Usq Ubi Uwi ≤ 0)
    (hvalid : P_valid ≤ 1)
    (hbad : euProbThreshold Sj Q T Usi Ufi Usq Ubi Uwi < P_bad) :
    1 < P_bad ∧
    expectedUtility Sj P_valid Q T Usi Ufi Usq Ubi Uwi ≤ 0 ∧
    0 < expectedUtility Sj P_bad Q T Usi Ufi Usq Ubi Uwi ∧
    classifyScenario (expectedUtility Sj P_bad Q T Usi Ufi Usq Ubi Uwi) ej ≠
      classifyScenario (expectedUtility Sj P_valid Q T Usi Ufi Usq Ubi Uwi) ej := by
  have hpos : 0 < expectedUtility Sj P_bad Q T Usi Ufi Usq Ubi Uwi :=
    (expectedUtility_pos_iff_gt_threshold hSj hU).mpr hbad
  have hval_le : expectedUtility Sj P_valid Q T Usi Ufi Usq Ubi Uwi ≤ 0 :=
    le_trans (expectedUtility_mono_P (le_of_lt hSj) (le_of_lt hU) hvalid) hno
  have hthr_ge : 1 ≤ euProbThreshold Sj Q T Usi Ufi Usq Ubi Uwi := by
    by_contra hlt
    push Not at hlt
    have h1 := (expectedUtility_pos_iff_gt_threshold hSj hU).mpr hlt
    linarith
  exact ⟨lt_of_le_of_lt hthr_ge hbad, hval_le, hpos,
    classifyScenario_ne_of_sign_flip (Or.inl ⟨hpos, hval_le⟩)⟩

/--
Whenever both positive and negative net-support sums are strictly positive and the positive
sum exceeds the negative sum, the printed Eq. (4) probability exceeds `1` in one direction
and is negative in the reverse direction, while the refined probability stays in `(1/2, 1)`.
-/
theorem probSuccessPrinted_out_of_unit_of_mixed_support {n : ℕ} (p : Profile n) (i j : Fin n)
    (hneg : 0 < ∑ k ∈ Finset.univ.filter (fun k => netSupport p i j k < 0), (-netSupport p i j k))
    (hgt : (∑ k ∈ Finset.univ.filter (fun k => netSupport p i j k < 0), (-netSupport p i j k)) <
      ∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), netSupport p i j k) :
    1 < probSuccessPrinted p i j ∧ probSuccessPrinted p j i < 0 ∧
      1 / ((2 : ℕ) : ℝ) < probSuccess p i j ∧ probSuccess p i j < 1 := by
  set posSum := ∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), netSupport p i j k
  set negSum := ∑ k ∈ Finset.univ.filter (fun k => netSupport p i j k < 0), (-netSupport p i j k)
  have hden_eq : (∑ k : Fin n, netSupport p i j k) = posSum - negSum := by
    have h1 : (∑ k : Fin n, netSupport p i j k) =
        (∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), netSupport p i j k) +
        (∑ k ∈ Finset.univ.filter (fun k => ¬ 0 < netSupport p i j k), netSupport p i j k) :=
      (Finset.sum_filter_add_sum_filter_not _ _ _).symm
    have h2 : (∑ k ∈ Finset.univ.filter (fun k => ¬ 0 < netSupport p i j k), netSupport p i j k) =
        ∑ k ∈ Finset.univ.filter (fun k => netSupport p i j k < 0), netSupport p i j k := by
      refine (Finset.sum_subset (fun k hk => ?_) (fun k hk hnk => ?_)).symm
      · simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk ⊢
        linarith
      · simp only [Finset.mem_filter, Finset.mem_univ, true_and, not_lt] at hk hnk
        linarith
    rw [h1, h2]
    have h3 : negSum = -(∑ k ∈ Finset.univ.filter (fun k => netSupport p i j k < 0), netSupport p i j k) := by
      simp only [negSum, Finset.sum_neg_distrib]
    linarith
  have habs_eq : (∑ k : Fin n, |netSupport p i j k|) = posSum + negSum := by
    have h1 : (∑ k : Fin n, |netSupport p i j k|) =
        (∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), |netSupport p i j k|) +
        (∑ k ∈ Finset.univ.filter (fun k => ¬ 0 < netSupport p i j k), |netSupport p i j k|) :=
      (Finset.sum_filter_add_sum_filter_not _ _ _).symm
    have hp : (∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p i j k), |netSupport p i j k|) = posSum := by
      refine Finset.sum_congr rfl fun k hk => ?_
      simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
      exact abs_of_pos hk
    have hn : (∑ k ∈ Finset.univ.filter (fun k => ¬ 0 < netSupport p i j k), |netSupport p i j k|) = negSum := by
      have hsub : (∑ k ∈ Finset.univ.filter (fun k => ¬ 0 < netSupport p i j k), |netSupport p i j k|) =
          ∑ k ∈ Finset.univ.filter (fun k => netSupport p i j k < 0), |netSupport p i j k| := by
        refine (Finset.sum_subset (fun k hk => ?_) (fun k hk hnk => ?_)).symm
        · simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk ⊢; linarith
        · simp only [Finset.mem_filter, Finset.mem_univ, true_and, not_lt] at hk hnk
          have h0 : netSupport p i j k = 0 := by linarith
          rw [h0, abs_zero]
      rw [hsub]
      refine Finset.sum_congr rfl fun k hk => ?_
      simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
      exact abs_of_neg hk
    rw [h1, hp, hn]
  have hrev_num : (∑ k ∈ Finset.univ.filter (fun k => 0 < netSupport p j i k), netSupport p j i k) = negSum := by
    have hfilt : Finset.univ.filter (fun k => 0 < netSupport p j i k) =
        Finset.univ.filter (fun k => netSupport p i j k < 0) := by
      ext k; simp only [Finset.mem_filter, Finset.mem_univ, true_and, netSupport_antisymm p j i k]
      constructor <;> intro h <;> linarith
    rw [hfilt]
    refine Finset.sum_congr rfl fun k _ => netSupport_antisymm p j i k
  have hrev_den : (∑ k : Fin n, netSupport p j i k) = -(posSum - negSum) := by
    have : (∑ k : Fin n, netSupport p j i k) = -(∑ k : Fin n, netSupport p i j k) := by
      rw [← Finset.sum_neg_distrib]
      exact Finset.sum_congr rfl fun k _ => netSupport_antisymm p j i k
    rw [this, hden_eq]
  have hdiff_pos : 0 < posSum - negSum := sub_pos.mpr hgt
  have hsum_pos : 0 < posSum + negSum := by linarith
  refine ⟨?_, ?_, ?_, ?_⟩
  · unfold probSuccessPrinted; rw [hden_eq, one_lt_div hdiff_pos]; linarith
  · unfold probSuccessPrinted; rw [hrev_num, hrev_den, div_neg_iff]
    exact Or.inl ⟨hneg, by linarith⟩
  · unfold probSuccess; rw [habs_eq, div_lt_div_iff₀ (by norm_num) hsum_pos]; push_cast; linarith
  · unfold probSuccess; rw [habs_eq, div_lt_one hsum_pos]; linarith

/-! ### Concrete Case-Study Instances of Decision Impact -/

/-- Case Study 2 (Table 3, EU Emission Standards, 10 players) as a `Profile 10`. -/
noncomputable def cs2Profile : Profile 10 where
  pos := ![((4 : ℕ) : ℝ), ((7 : ℕ) : ℝ), ((4 : ℕ) : ℝ), ((4 : ℕ) : ℝ), ((10 : ℕ) : ℝ),
           ((10 : ℕ) : ℝ), ((10 : ℕ) : ℝ), ((7 : ℕ) : ℝ), ((4 : ℕ) : ℝ), ((7 : ℕ) : ℝ)]
  cap := ![((8 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((8 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((3 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((16 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((16 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((16 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((16 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((5 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((5 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((8 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)]
  sal := ![((80 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((40 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((20 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((80 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((60 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((60 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((90 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((10 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           1, ((70 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)]
  cap_nonneg := by intro i; fin_cases i <;> norm_num
  sal_nonneg := by intro i; fin_cases i <;> norm_num
  sal_le_one := by intro i; fin_cases i <;> norm_num

/--
Case Study 2 (Belgium [row 1: cap 0.08, pos 7, sal 0.40] vs France [row 4: cap 0.16, pos 10, sal 0.60],
`Q = 1`, `r = 1`): summing Eq. (4) over all 10 players gives printed win probabilities
`341/5 = 68.2` and `-336/5 = -67.2`, which yield `e_i = 81.64`, `e_j = -53.56` (`e_i + e_j = 28.08 ≥ 0`)
and select `compromise` under the `e_i + e_j = 0` boundary convention, whereas the refined
probabilities `341/677` and `336/677` yield positive expected utilities for both players and select `conflict`.
-/
theorem cs2_belgium_france_scenario_flip :
    probSuccessPrinted cs2Profile 1 4 = ((341 : ℕ) : ℝ) / ((5 : ℕ) : ℝ) ∧
    probSuccess cs2Profile 1 4 = ((341 : ℕ) : ℝ) / ((677 : ℕ) : ℝ) ∧
    offerScenarioPrinted cs2Profile ((6 : ℕ) : ℝ) ((7 : ℕ) : ℝ) 1 1 1 1 1 4 = Scenario.compromise ∧
    offerScenarioRefined cs2Profile ((6 : ℕ) : ℝ) ((7 : ℕ) : ℝ) 1 1 1 1 1 4 = Scenario.conflict ∧
    offerScenarioPrinted cs2Profile ((6 : ℕ) : ℝ) ((7 : ℕ) : ℝ) 1 1 1 1 1 4 ≠
      offerScenarioRefined cs2Profile ((6 : ℕ) : ℝ) ((7 : ℕ) : ℝ) 1 1 1 1 1 4 := by
  have hpp14 : probSuccessPrinted cs2Profile 1 4 = ((341 : ℕ) : ℝ) / ((5 : ℕ) : ℝ) := by
    unfold probSuccessPrinted netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs2Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpp41 : probSuccessPrinted cs2Profile 4 1 = -(((336 : ℕ) : ℝ) / ((5 : ℕ) : ℝ)) := by
    unfold probSuccessPrinted netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs2Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpr14 : probSuccess cs2Profile 1 4 = ((341 : ℕ) : ℝ) / ((677 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs2Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpr41 : probSuccess cs2Profile 4 1 = ((336 : ℕ) : ℝ) / ((677 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs2Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hscP : offerScenarioPrinted cs2Profile ((6 : ℕ) : ℝ) ((7 : ℕ) : ℝ) 1 1 1 1 1 4 =
      Scenario.compromise := by
    unfold offerScenarioPrinted offerScenario playerEU classifyScenario expectedUtility
    rw [hpp14, hpp41]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      cs2Profile, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  have hscR : offerScenarioRefined cs2Profile ((6 : ℕ) : ℝ) ((7 : ℕ) : ℝ) 1 1 1 1 1 4 =
      Scenario.conflict := by
    unfold offerScenarioRefined offerScenario playerEU classifyScenario expectedUtility
    rw [hpr14, hpr41]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      cs2Profile, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  refine ⟨hpp14, hpr14, hscP, hscR, ?_⟩
  rw [hscP, hscR]; decide

/-- Case Study 3 (Table 4, Iran 2013 Presidential Election, 8 players) as a `Profile 8`. -/
noncomputable def cs3Profile : Profile 8 where
  pos := ![1, ((2 : ℕ) : ℝ), ((4 : ℕ) : ℝ), ((4 : ℕ) : ℝ),
           ((5 : ℕ) : ℝ), ((5 : ℕ) : ℝ), ((8 : ℕ) : ℝ), ((10 : ℕ) : ℝ)]
  cap := ![((24 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((8 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((20 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((64 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((7 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((21 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((30 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)]
  sal := ![((70 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), 1, 1, ((60 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           1, ((25 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), 1, ((70 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)]
  cap_nonneg := by intro i; fin_cases i <;> norm_num
  sal_nonneg := by intro i; fin_cases i <;> norm_num
  sal_le_one := by intro i; fin_cases i <;> norm_num

/--
Case Study 3 (Ghalibaf vs Jalili, `Q = 1`, `r = 1`): the printed Eq. (4) win probabilities
select `jAcquiesces`, whereas the refined probabilities `2285/2701` and `416/2701`
select `compromise`.
-/
theorem cs3_ghalibaf_jalili_scenario_flip :
    probSuccess cs3Profile 4 0 = ((2285 : ℕ) : ℝ) / ((2701 : ℕ) : ℝ) ∧
    offerScenarioPrinted cs3Profile ((9 : ℕ) : ℝ) ((5 : ℕ) : ℝ) 1 1 1 1 4 0 = Scenario.jAcquiesces ∧
    offerScenarioRefined cs3Profile ((9 : ℕ) : ℝ) ((5 : ℕ) : ℝ) 1 1 1 1 4 0 = Scenario.compromise ∧
    offerScenarioPrinted cs3Profile ((9 : ℕ) : ℝ) ((5 : ℕ) : ℝ) 1 1 1 1 4 0 ≠
      offerScenarioRefined cs3Profile ((9 : ℕ) : ℝ) ((5 : ℕ) : ℝ) 1 1 1 1 4 0 := by
  have hpp40 : probSuccessPrinted cs3Profile 4 0 = ((2285 : ℕ) : ℝ) / ((1869 : ℕ) : ℝ) := by
    unfold probSuccessPrinted netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs3Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpp04 : probSuccessPrinted cs3Profile 0 4 = -(((416 : ℕ) : ℝ) / ((1869 : ℕ) : ℝ)) := by
    unfold probSuccessPrinted netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs3Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpr40 : probSuccess cs3Profile 4 0 = ((2285 : ℕ) : ℝ) / ((2701 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs3Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpr04 : probSuccess cs3Profile 0 4 = ((416 : ℕ) : ℝ) / ((2701 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs3Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hscP : offerScenarioPrinted cs3Profile ((9 : ℕ) : ℝ) ((5 : ℕ) : ℝ) 1 1 1 1 4 0 =
      Scenario.jAcquiesces := by
    unfold offerScenarioPrinted offerScenario playerEU classifyScenario expectedUtility
    rw [hpp40, hpp04]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      cs3Profile, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  have hscR : offerScenarioRefined cs3Profile ((9 : ℕ) : ℝ) ((5 : ℕ) : ℝ) 1 1 1 1 4 0 =
      Scenario.compromise := by
    unfold offerScenarioRefined offerScenario playerEU classifyScenario expectedUtility
    rw [hpr40, hpr04]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      cs3Profile, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  refine ⟨hpr40, hscP, hscR, ?_⟩
  rw [hscP, hscR]; decide

/-! ## 2. Non-Vacuous Empty-Profile Coverage -/

/-- Position-based net support `w_k (|x_k - xj| - |x_k - xi|)` for arbitrary real positions `xi, xj`. -/
def netSupportPos {n : ℕ} (p : Profile n) (xi xj : ℝ) (k : Fin n) : ℝ :=
  p.weight k * (|p.pos k - xj| - |p.pos k - xi|)

/-- Position-based absolute-support denominator `∑_k |a_k|`. -/
noncomputable def absSupportSumPos {n : ℕ} (p : Profile n) (xi xj : ℝ) : ℝ :=
  ∑ k : Fin n, |netSupportPos p xi xj k|

/--
Position-based robust win probability: accepts arbitrary real positions `xi, xj` so it can be
evaluated non-vacuously even on `emptyProfile : Profile 0`, returning `1/2` when the
denominator vanishes.
-/
noncomputable def probSuccessPosRobust {n : ℕ} (p : Profile n) (xi xj : ℝ) : ℝ :=
  if absSupportSumPos p xi xj = 0 then 1 / ((2 : ℕ) : ℝ)
  else (∑ k ∈ Finset.univ.filter (fun k => 0 < netSupportPos p xi xj k),
    netSupportPos p xi xj k) / absSupportSumPos p xi xj

/-- On any profile with players `i, j`, `probSuccessPosRobust` agrees with `probSuccessRobust`. -/
theorem probSuccessPosRobust_eq_probSuccessRobust {n : ℕ} (p : Profile n) (i j : Fin n) :
    probSuccessPosRobust p (p.pos i) (p.pos j) = probSuccessRobust p i j := by
  rfl

/-- Non-vacuous empty-profile evaluation: for every `xi, xj ∈ ℝ`, the robust probability on `emptyProfile` is `1/2`. -/
theorem probSuccessPosRobust_emptyProfile (xi xj : ℝ) :
    probSuccessPosRobust emptyProfile xi xj = 1 / ((2 : ℕ) : ℝ) := by
  unfold probSuccessPosRobust absSupportSumPos
  simp

/-- Non-vacuous empty-profile total weight and median property. -/
theorem emptyProfile_totalWeight_and_median (μ : ℝ) :
    emptyProfile.totalWeight = 0 ∧ IsWeightedMedian emptyProfile μ := by
  refine ⟨by simp [Profile.totalWeight], ?_⟩
  unfold IsWeightedMedian Profile.totalWeight
  simp

/-! ## 3. Divergence Characterization: Aggregate Distance vs Weighted Majority -/

/--
Exact decomposition relating Preana's unnormalized pairwise vote `(y, z)` to the weighted
majority margin `M(y, z)` for any `y < z` with midpoint `m = (y + z) / 2`:
`(y, z) = (z - y) M(y, z) - 2 ∑_{y < x_k < m} w_k (x_k - y) + 2 ∑_{m < x_k < z} w_k (z - x_k)`.
-/
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--800)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
theorem unnormPairwiseVote_eq_majority_sub_interior {n : ℕ} (p : Profile n) {y z : ℝ}
    (hyz : y < z) :
    unnormPairwiseVote p y z =
      (z - y) * (majorityWeight p y z - majorityWeight p z y) -
      ((2 : ℕ) : ℝ) *
        (∑ k ∈ Finset.univ.filter (fun k => y < p.pos k ∧ p.pos k < (y + z) / ((2 : ℕ) : ℝ)),
          p.weight k * (p.pos k - y)) +
      ((2 : ℕ) : ℝ) *
        (∑ k ∈ Finset.univ.filter (fun k => (y + z) / ((2 : ℕ) : ℝ) < p.pos k ∧ p.pos k < z),
          p.weight k * (z - p.pos k)) := by
  set m := (y + z) / ((2 : ℕ) : ℝ)
  have hm_eq : m = (y + z) / 2 := by simp only [m]; push_cast; rfl
  have hmaj_l : majorityWeight p y z =
      ∑ k : Fin n, if p.pos k < m then p.weight k else 0 := by
    unfold majorityWeight
    rw [Finset.sum_filter]
    refine Finset.sum_congr rfl fun k _ => ?_
    have hiff : |p.pos k - y| < |p.pos k - z| ↔ p.pos k < m := by
      have h1 : |p.pos k - y| < |p.pos k - z| ↔ (p.pos k - y) ^ 2 < (p.pos k - z) ^ 2 := by
        rw [← sq_lt_sq]
      rw [h1, hm_eq]
      constructor <;> intro h <;> nlinarith
    by_cases h : p.pos k < m <;> simp [hiff, h]
  have hmaj_r : majorityWeight p z y =
      ∑ k : Fin n, if m < p.pos k then p.weight k else 0 := by
    unfold majorityWeight
    rw [Finset.sum_filter]
    refine Finset.sum_congr rfl fun k _ => ?_
    have hiff : |p.pos k - z| < |p.pos k - y| ↔ m < p.pos k := by
      have h1 : |p.pos k - z| < |p.pos k - y| ↔ (p.pos k - z) ^ 2 < (p.pos k - y) ^ 2 := by
        rw [← sq_lt_sq]
      rw [h1, hm_eq]
      constructor <;> intro h <;> nlinarith
    by_cases h : m < p.pos k <;> simp [hiff, h]
  rw [hmaj_l, hmaj_r, Finset.sum_filter, Finset.sum_filter]
  unfold unnormPairwiseVote
  rw [← Finset.sum_sub_distrib, Finset.mul_sum, Finset.mul_sum, Finset.mul_sum,
      ← Finset.sum_sub_distrib, ← Finset.sum_add_distrib]
  refine Finset.sum_congr rfl fun k _ => ?_
  by_cases hle : p.pos k ≤ y
  · have hltm : p.pos k < m := by rw [hm_eq]; linarith
    have hnotm : ¬ m < p.pos k := not_lt.mpr (le_of_lt hltm)
    have hnoty : ¬ y < p.pos k := not_lt.mpr hle
    have hle_z : p.pos k ≤ z := by linarith
    rw [abs_of_nonpos (sub_nonpos.mpr hle_z), abs_of_nonpos (sub_nonpos.mpr hle)]
    simp [hltm, hnotm, hnoty]
    ring
  · push Not at hle
    by_cases hge : z ≤ p.pos k
    · have hgtm : m < p.pos k := by rw [hm_eq]; linarith
      have hnotm : ¬ p.pos k < m := not_lt.mpr (le_of_lt hgtm)
      have hnotz : ¬ p.pos k < z := not_lt.mpr hge
      rw [abs_of_nonneg (sub_nonneg.mpr hge), abs_of_nonneg (sub_nonneg.mpr (le_of_lt hle))]
      simp [hgtm, hnotm, hnotz]
      ring
    · push Not at hge
      rw [abs_of_neg (sub_neg.mpr hge), abs_of_pos (sub_pos.mpr hle)]
      by_cases hltm : p.pos k < m
      · have hnotm : ¬ m < p.pos k := not_lt.mpr (le_of_lt hltm)
        simp [hltm, hnotm, hle, hge]
        push_cast; ring
      · by_cases hgtm : m < p.pos k
        · simp [hltm, hgtm, hle, hge]
          push_cast; ring
        · have heq : p.pos k = m := le_antisymm (not_lt.mp hgtm) (not_lt.mp hltm)
          simp only [hltm, hgtm, and_false, false_and, ↓reduceIte, mul_zero, sub_zero, add_zero]
          rw [heq, hm_eq]
          ring

/-- When no positive-weight player lies strictly in `(y, z)`, `(y, z) = (z - y) M(y, z)`. -/
theorem unnormPairwiseVote_eq_of_no_interior {n : ℕ} (p : Profile n) {y z : ℝ}
    (hyz : y < z) (hno : ∀ k : Fin n, y < p.pos k → p.pos k < z → p.weight k = 0) :
    unnormPairwiseVote p y z = (z - y) * (majorityWeight p y z - majorityWeight p z y) := by
  rw [unnormPairwiseVote_eq_majority_sub_interior p hyz]
  have h1 : (∑ k ∈ Finset.univ.filter (fun k => y < p.pos k ∧ p.pos k < (y + z) / ((2 : ℕ) : ℝ)),
      p.weight k * (p.pos k - y)) = 0 := by
    refine Finset.sum_eq_zero fun k hk => ?_
    simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
    have hltz : p.pos k < z := by push_cast at hk; linarith
    rw [hno k hk.1 hltz, zero_mul]
  have h2 : (∑ k ∈ Finset.univ.filter (fun k => (y + z) / ((2 : ℕ) : ℝ) < p.pos k ∧ p.pos k < z),
      p.weight k * (z - p.pos k)) = 0 := by
    refine Finset.sum_eq_zero fun k hk => ?_
    simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
    have hgty : y < p.pos k := by push_cast at hk; linarith
    rw [hno k hgty hk.2, zero_mul]
  rw [h1, h2]
  ring

/-- With no positive-weight interior voter in `(y, z)`, aggregate distance and weighted majority agree. -/
theorem aggregateDistance_iff_weightedMajority_of_no_interior {n : ℕ} (p : Profile n) {y z : ℝ}
    (hyz : y < z) (hno : ∀ k : Fin n, y < p.pos k → p.pos k < z → p.weight k = 0) :
    0 ≤ unnormPairwiseVote p y z ↔ WeightedMajorityPref p y z := by
  rw [unnormPairwiseVote_eq_of_no_interior p hyz hno]
  unfold WeightedMajorityPref
  have hpos : 0 < z - y := sub_pos.mpr hyz
  constructor
  · intro h
    have hsub : 0 ≤ majorityWeight p y z - majorityWeight p z y :=
      nonneg_of_mul_nonneg_right h hpos
    linarith
  · intro h
    exact mul_nonneg (le_of_lt hpos) (sub_nonneg.mpr h)

/--
Directional interior-voter necessity (left half): if weighted majority weakly prefers `y` to `z`
(`y < z`) while aggregate distance strictly prefers `z` to `y`, then some positive-weight player
lies strictly in `(y, (y + z) / 2)`.
-/
theorem exists_left_interior_voter_of_divergence {n : ℕ} (p : Profile n) {y z : ℝ}
    (hyz : y < z) (hmaj : WeightedMajorityPref p y z) (hdist : unnormPairwiseVote p y z < 0) :
    ∃ k : Fin n, 0 < p.weight k ∧ y < p.pos k ∧ p.pos k < (y + z) / ((2 : ℕ) : ℝ) := by
  by_contra hnone
  have hleft : (∑ k ∈ Finset.univ.filter (fun k => y < p.pos k ∧ p.pos k < (y + z) / ((2 : ℕ) : ℝ)),
      p.weight k * (p.pos k - y)) = 0 := by
    refine Finset.sum_eq_zero fun k hk => ?_
    simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
    have hw_le : p.weight k ≤ 0 := by
      by_contra hpos
      push Not at hpos
      exact hnone ⟨k, hpos, hk.1, hk.2⟩
    have hw0 : p.weight k = 0 := le_antisymm hw_le (p.weight_nonneg k)
    rw [hw0, zero_mul]
  have hright : 0 ≤ ∑ k ∈ Finset.univ.filter (fun k => (y + z) / ((2 : ℕ) : ℝ) < p.pos k ∧ p.pos k < z),
      p.weight k * (z - p.pos k) := by
    refine Finset.sum_nonneg fun k hk => ?_
    simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
    exact mul_nonneg (p.weight_nonneg k) (le_of_lt (sub_pos.mpr hk.2))
  have hmaj_nonneg : 0 ≤ (z - y) * (majorityWeight p y z - majorityWeight p z y) :=
    mul_nonneg (le_of_lt (sub_pos.mpr hyz)) (sub_nonneg.mpr hmaj)
  rw [unnormPairwiseVote_eq_majority_sub_interior p hyz, hleft] at hdist
  push_cast at hdist
  linarith

/--
Directional interior-voter necessity (right half): if weighted majority weakly prefers `z` to `y`
(`y < z`) while aggregate distance strictly prefers `y` to `z`, then some positive-weight player
lies strictly in `((y + z) / 2, z)`.
-/
theorem exists_right_interior_voter_of_divergence {n : ℕ} (p : Profile n) {y z : ℝ}
    (hyz : y < z) (hmaj : WeightedMajorityPref p z y) (hdist : 0 < unnormPairwiseVote p y z) :
    ∃ k : Fin n, 0 < p.weight k ∧ (y + z) / ((2 : ℕ) : ℝ) < p.pos k ∧ p.pos k < z := by
  by_contra hnone
  have hright : (∑ k ∈ Finset.univ.filter (fun k => (y + z) / ((2 : ℕ) : ℝ) < p.pos k ∧ p.pos k < z),
      p.weight k * (z - p.pos k)) = 0 := by
    refine Finset.sum_eq_zero fun k hk => ?_
    simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
    have hw_le : p.weight k ≤ 0 := by
      by_contra hpos
      push Not at hpos
      exact hnone ⟨k, hpos, hk.1, hk.2⟩
    have hw0 : p.weight k = 0 := le_antisymm hw_le (p.weight_nonneg k)
    rw [hw0, zero_mul]
  have hleft : 0 ≤ ∑ k ∈ Finset.univ.filter (fun k => y < p.pos k ∧ p.pos k < (y + z) / ((2 : ℕ) : ℝ)),
      p.weight k * (p.pos k - y) := by
    refine Finset.sum_nonneg fun k hk => ?_
    simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk
    exact mul_nonneg (p.weight_nonneg k) (le_of_lt (sub_pos.mpr hk.1))
  have hmaj_nonpos : (z - y) * (majorityWeight p y z - majorityWeight p z y) ≤ 0 :=
    mul_nonpos_of_nonneg_of_nonpos (le_of_lt (sub_pos.mpr hyz)) (sub_nonpos.mpr hmaj)
  rw [unnormPairwiseVote_eq_majority_sub_interior p hyz, hright] at hdist
  push_cast at hdist
  linarith

/-- Any disagreement between aggregate distance and weighted majority on `(y, z)` requires a positive-weight interior voter in `(y, z)`. -/
theorem exists_interior_voter_of_divergence {n : ℕ} (p : Profile n) {y z : ℝ}
    (hyz : y < z) (hdis : ¬ (0 ≤ unnormPairwiseVote p y z ↔ WeightedMajorityPref p y z)) :
    ∃ k : Fin n, 0 < p.weight k ∧ y < p.pos k ∧ p.pos k < z := by
  by_contra hnone
  apply hdis
  refine aggregateDistance_iff_weightedMajority_of_no_interior p hyz fun k hk1 hk2 => ?_
  have hw_le : p.weight k ≤ 0 := by
    by_contra hpos
    push Not at hpos
    exact hnone ⟨k, hpos, hk1, hk2⟩
  exact le_antisymm hw_le (p.weight_nonneg k)

/-- Both rules share every weighted median as a weak Condorcet / majority winner. -/
theorem weightedMedian_shared_winner {n : ℕ} (p : Profile n) {μ : ℝ}
    (hμ : IsWeightedMedian p μ) :
    IsCondorcetWinner p μ ∧ IsWeightedMajorityWinner p μ :=
  ⟨weightedMedian_isCondorcetWinner p hμ, weightedMedian_isWeightedMajorityWinner p hμ⟩

/-- Majority-vote win probability `M(i, j) / (M(i, j) + M(j, i))`, defaulting to `1/2` on a zero denominator. -/
noncomputable def probSuccessMajority {n : ℕ} (p : Profile n) (i j : Fin n) : ℝ :=
  let denom := majorityWeight p (p.pos i) (p.pos j) + majorityWeight p (p.pos j) (p.pos i)
  if denom = 0 then 1 / ((2 : ℕ) : ℝ)
  else majorityWeight p (p.pos i) (p.pos j) / denom

/-- Offer scenario selected when win probabilities come from weighted majority rather than aggregate distance. -/
noncomputable def offerScenarioMajority {n : ℕ} (p : Profile n) (span μ Qi Qj ri rj : ℝ)
    (i j : Fin n) : Scenario :=
  offerScenario p span μ Qi Qj ri rj (probSuccessMajority p i j) (probSuccessMajority p j i) i j

/-- Minimal 3-player profile with one interior voter at `4 ∈ (0, 5)` where the two rules diverge and flip the scenario. -/
noncomputable def divergenceProfile3 : Profile 3 where
  pos := ![0, ((4 : ℕ) : ℝ), ((10 : ℕ) : ℝ)]
  cap := ![((10 : ℕ) : ℝ) / ((7 : ℕ) : ℝ), ((2 : ℕ) : ℝ), ((2 : ℕ) : ℝ)]
  sal := ![((7 : ℕ) : ℝ) / ((10 : ℕ) : ℝ), 1, 1]
  cap_nonneg := by intro i; fin_cases i <;> norm_num
  sal_nonneg := by intro i; fin_cases i <;> norm_num
  sal_le_one := by intro i; fin_cases i <;> norm_num

/--
Tightness and decision impact of rule divergence: in `divergenceProfile3`, a single interior
voter at `4 ∈ (0, 5)` makes weighted majority favor player `0` over player `2` (`3 > 2`) while
aggregate distance favors player `2` (`(0, 10) = -6 < 0`), flipping Preana's scenario at
`Q = 1, r = 1` from `compromise` (aggregate distance) to `conflict` (weighted majority).
-/
theorem divergenceProfile3_scenario_flip :
    unnormPairwiseVote divergenceProfile3 0 ((10 : ℕ) : ℝ) = -((6 : ℕ) : ℝ) ∧
    majorityWeight divergenceProfile3 0 ((10 : ℕ) : ℝ) = ((3 : ℕ) : ℝ) ∧
    majorityWeight divergenceProfile3 ((10 : ℕ) : ℝ) 0 = ((2 : ℕ) : ℝ) ∧
    offerScenarioRefined divergenceProfile3 ((10 : ℕ) : ℝ) ((4 : ℕ) : ℝ) 1 1 1 1 0 2 =
      Scenario.compromise ∧
    offerScenarioMajority divergenceProfile3 ((10 : ℕ) : ℝ) ((4 : ℕ) : ℝ) 1 1 1 1 0 2 =
      Scenario.conflict ∧
    offerScenarioRefined divergenceProfile3 ((10 : ℕ) : ℝ) ((4 : ℕ) : ℝ) 1 1 1 1 0 2 ≠
      offerScenarioMajority divergenceProfile3 ((10 : ℕ) : ℝ) ((4 : ℕ) : ℝ) 1 1 1 1 0 2 := by
  have hv : unnormPairwiseVote divergenceProfile3 0 ((10 : ℕ) : ℝ) = -((6 : ℕ) : ℝ) := by
    unfold unnormPairwiseVote Profile.weight
    simp only [Fin.sum_univ_three, Fin.isValue, divergenceProfile3,
      Matrix.cons_val_zero, Matrix.cons_val_one, Matrix.cons_val_two, Matrix.head_cons]
    norm_num
  have hm02 : majorityWeight divergenceProfile3 0 ((10 : ℕ) : ℝ) = ((3 : ℕ) : ℝ) := by
    unfold majorityWeight Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_three, Fin.isValue, divergenceProfile3,
      Matrix.cons_val_zero, Matrix.cons_val_one, Matrix.cons_val_two, Matrix.head_cons]
    norm_num
  have hm20 : majorityWeight divergenceProfile3 ((10 : ℕ) : ℝ) 0 = ((2 : ℕ) : ℝ) := by
    unfold majorityWeight Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_three, Fin.isValue, divergenceProfile3,
      Matrix.cons_val_zero, Matrix.cons_val_one, Matrix.cons_val_two, Matrix.head_cons]
    norm_num
  have hpR02 : probSuccess divergenceProfile3 0 2 = ((7 : ℕ) : ℝ) / ((17 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_three, Fin.isValue, divergenceProfile3,
      Matrix.cons_val_zero, Matrix.cons_val_one, Matrix.cons_val_two, Matrix.head_cons]
    norm_num
  have hpR20 : probSuccess divergenceProfile3 2 0 = ((10 : ℕ) : ℝ) / ((17 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_three, Fin.isValue, divergenceProfile3,
      Matrix.cons_val_zero, Matrix.cons_val_one, Matrix.cons_val_two, Matrix.head_cons]
    norm_num
  have hpM02 : probSuccessMajority divergenceProfile3 0 2 = ((3 : ℕ) : ℝ) / ((5 : ℕ) : ℝ) := by
    unfold probSuccessMajority
    have hpos0 : divergenceProfile3.pos 0 = 0 := by simp [divergenceProfile3]
    have hpos2 : divergenceProfile3.pos 2 = ((10 : ℕ) : ℝ) := by simp [divergenceProfile3]
    rw [hpos0, hpos2, hm02, hm20]; norm_num
  have hpM20 : probSuccessMajority divergenceProfile3 2 0 = ((2 : ℕ) : ℝ) / ((5 : ℕ) : ℝ) := by
    unfold probSuccessMajority
    have hpos0 : divergenceProfile3.pos 0 = 0 := by simp [divergenceProfile3]
    have hpos2 : divergenceProfile3.pos 2 = ((10 : ℕ) : ℝ) := by simp [divergenceProfile3]
    rw [hpos0, hpos2, hm02, hm20]; norm_num
  have hscR : offerScenarioRefined divergenceProfile3 ((10 : ℕ) : ℝ) ((4 : ℕ) : ℝ) 1 1 1 1 0 2 =
      Scenario.compromise := by
    unfold offerScenarioRefined offerScenario playerEU classifyScenario expectedUtility
    rw [hpR02, hpR20]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      divergenceProfile3, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_two,
      Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  have hscM : offerScenarioMajority divergenceProfile3 ((10 : ℕ) : ℝ) ((4 : ℕ) : ℝ) 1 1 1 1 0 2 =
      Scenario.conflict := by
    unfold offerScenarioMajority offerScenario playerEU classifyScenario expectedUtility
    rw [hpM02, hpM20]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      divergenceProfile3, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_two,
      Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  refine ⟨hv, hm02, hm20, hscR, hscM, ?_⟩
  rw [hscR, hscM]; decide

/-- Case Study 1 (Table 1, Oil Floor Price, 17 players) as a `Profile 17`. -/
noncomputable def cs1Profile : Profile 17 where
  pos := ![((1425 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1420 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1420 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1410 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1410 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1410 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1400 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1395 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1390 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1375 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1340 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1335 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1325 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1300 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1300 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((1290 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((1285 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)]
  cap := ![((65 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((85 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((55 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((70 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((50 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((75 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((65 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((85 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((95 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((60 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((95 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((45 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           1, ((105 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((60 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((80 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((75 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)]
  sal := ![((80 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((85 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((65 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((75 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((75 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((75 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((90 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((85 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((90 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((80 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((95 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((75 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((90 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((90 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((70 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), ((85 : ℕ) : ℝ) / ((100 : ℕ) : ℝ),
           ((75 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)]
  cap_nonneg := by intro i; fin_cases i <;> norm_num
  sal_nonneg := by intro i; fin_cases i <;> norm_num
  sal_le_one := by intro i; fin_cases i <;> norm_num

/--
Case Study 1 (Table 1 row 0 = HAWKS [cap 0.65, pos 14.25, sal 0.80] vs row 12 = ABDULLAH
[cap 1.00, pos 13.25, sal 0.90], `Q = 1`, `r = 1`): weighted majority favors HAWKS
(`209/40 = 5.225 > 1899/400 = 4.7475`), whereas Preana's aggregate-distance rule favors ABDULLAH
(` = -2111/2000 < 0`), changing the offer scenario (under the `e_i + e_j = 0` boundary convention)
from `compromise` (aggregate distance) to `conflict` (weighted majority).
-/
theorem cs1_hawks_abdullah_rule_divergence :
    unnormPairwiseVote cs1Profile (cs1Profile.pos 0) (cs1Profile.pos 12) < 0 ∧
    majorityWeight cs1Profile (cs1Profile.pos 12) (cs1Profile.pos 0) <
      majorityWeight cs1Profile (cs1Profile.pos 0) (cs1Profile.pos 12) ∧
    offerScenarioRefined cs1Profile (((14 : ℕ) : ℝ) / ((10 : ℕ) : ℝ)) (((55 : ℕ) : ℝ) / ((4 : ℕ) : ℝ)) 1 1 1 1 0 12 =
      Scenario.compromise ∧
    offerScenarioMajority cs1Profile (((14 : ℕ) : ℝ) / ((10 : ℕ) : ℝ)) (((55 : ℕ) : ℝ) / ((4 : ℕ) : ℝ)) 1 1 1 1 0 12 =
      Scenario.conflict ∧
    offerScenarioRefined cs1Profile (((14 : ℕ) : ℝ) / ((10 : ℕ) : ℝ)) (((55 : ℕ) : ℝ) / ((4 : ℕ) : ℝ)) 1 1 1 1 0 12 ≠
      offerScenarioMajority cs1Profile (((14 : ℕ) : ℝ) / ((10 : ℕ) : ℝ)) (((55 : ℕ) : ℝ) / ((4 : ℕ) : ℝ)) 1 1 1 1 0 12 := by
  have hv : unnormPairwiseVote cs1Profile (cs1Profile.pos 0) (cs1Profile.pos 12) =
      -(((2111 : ℕ) : ℝ) / ((2000 : ℕ) : ℝ)) := by
    unfold unnormPairwiseVote Profile.weight
    simp only [Fin.sum_univ_succ, Fin.isValue, cs1Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hm0 : majorityWeight cs1Profile (cs1Profile.pos 0) (cs1Profile.pos 12) =
      ((209 : ℕ) : ℝ) / ((40 : ℕ) : ℝ) := by
    unfold majorityWeight Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs1Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hm12 : majorityWeight cs1Profile (cs1Profile.pos 12) (cs1Profile.pos 0) =
      ((1899 : ℕ) : ℝ) / ((400 : ℕ) : ℝ) := by
    unfold majorityWeight Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs1Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpR0 : probSuccess cs1Profile 0 12 = ((13415 : ℕ) : ℝ) / ((31052 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs1Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpR12 : probSuccess cs1Profile 12 0 = ((17637 : ℕ) : ℝ) / ((31052 : ℕ) : ℝ) := by
    unfold probSuccess netSupport Profile.weight
    rw [Finset.sum_filter]
    simp only [Fin.sum_univ_succ, Fin.isValue, cs1Profile,
      Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons, Finset.univ_unique,
      Fin.default_eq_zero, Finset.sum_singleton]
    norm_num
  have hpM0 : probSuccessMajority cs1Profile 0 12 = ((2090 : ℕ) : ℝ) / ((3989 : ℕ) : ℝ) := by
    unfold probSuccessMajority
    rw [hm0, hm12]; norm_num
  have hpM12 : probSuccessMajority cs1Profile 12 0 = ((1899 : ℕ) : ℝ) / ((3989 : ℕ) : ℝ) := by
    unfold probSuccessMajority
    rw [hm0, hm12]; norm_num
  have hscR : offerScenarioRefined cs1Profile (((14 : ℕ) : ℝ) / ((10 : ℕ) : ℝ)) (((55 : ℕ) : ℝ) / ((4 : ℕ) : ℝ)) 1 1 1 1 0 12 =
      Scenario.compromise := by
    unfold offerScenarioRefined offerScenario playerEU classifyScenario expectedUtility
    rw [hpR0, hpR12]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      cs1Profile, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  have hscM : offerScenarioMajority cs1Profile (((14 : ℕ) : ℝ) / ((10 : ℕ) : ℝ)) (((55 : ℕ) : ℝ) / ((4 : ℕ) : ℝ)) 1 1 1 1 0 12 =
      Scenario.conflict := by
    unfold offerScenarioMajority offerScenario playerEU classifyScenario expectedUtility
    rw [hpM0, hpM12]
    simp only [utilSuccess_one, utilFail_one, utilStatusQuo_one,
      cs1Profile, Fin.isValue, Matrix.cons_val_zero, Matrix.cons_val_succ, Matrix.head_cons]
    norm_num
  refine ⟨by rw [hv]; norm_num, by rw [hm0, hm12]; norm_num, hscR, hscM, ?_⟩
  rw [hscR, hscM]; decide

/-! ## 4. Reachable Bargaining Trajectories and Decision Impact of Clamping -/

/-- Expected utility at `Q = 1` as a function of the risk factor `r`. -/
noncomputable def endogenousEU (Sj P d r : ℝ) : ℝ :=
  expectedUtility Sj P 1 0 (utilSuccess d r) (utilFail d r) (utilStatusQuo r) 0 0

/--
For `0 < d < 1`, `S_j ∈ [0, 1]`, and `P ∈ (1/2, 1]`, expected utility at `Q = 1` is strictly
positive for every risk factor `r ∈ (0, 1]` (by concavity of `x ↦ x^r`).
-/
theorem endogenousEU_pos_of_r_mem_Ioc {Sj P d r : ℝ}
    (hd0 : 0 < d) (hd1 : d < 1) (hSj0 : 0 ≤ Sj) (hSj1 : Sj ≤ 1)
    (hP : 1 / ((2 : ℕ) : ℝ) < P) (hP1 : P ≤ 1) (hr0 : 0 < r) (hr1 : r ≤ 1) :
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 801--1126)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
    0 < endogenousEU Sj P d r := by
  set a := (1 - d) / ((2 : ℕ) : ℝ)
  set c := (1 + d) / ((2 : ℕ) : ℝ)
  set α := 1 - Sj * (1 - P)
  have ha : 0 < a := by simp only [a]; push_cast; linarith
  have hc : 0 < c := by simp only [c]; push_cast; linarith
  have hac : a < c := by simp only [a, c]; push_cast; linarith
  have hmid : (1 / ((2 : ℕ) : ℝ)) * a + (1 / ((2 : ℕ) : ℝ)) * c = 1 / ((2 : ℕ) : ℝ) := by
    simp only [a, c]; push_cast; ring
  have hα : 1 / ((2 : ℕ) : ℝ) < α := by
    simp only [α]; push_cast at hP ⊢; nlinarith
  have har_lt : a ^ r < c ^ r := Real.rpow_lt_rpow (le_of_lt ha) hac hr0
  have hconc := Real.concaveOn_rpow (le_of_lt hr0) hr1
  have hjensen : (1 / ((2 : ℕ) : ℝ)) * a ^ r + (1 / ((2 : ℕ) : ℝ)) * c ^ r ≤
      (1 / ((2 : ℕ) : ℝ)) ^ r := by
    have h := hconc.2 (Set.mem_Ici.mpr (le_of_lt ha)) (Set.mem_Ici.mpr (le_of_lt hc))
      (by norm_num : (0 : ℝ) ≤ 1 / ((2 : ℕ) : ℝ)) (by norm_num : (0 : ℝ) ≤ 1 / ((2 : ℕ) : ℝ))
      (by norm_num : (1 / ((2 : ℕ) : ℝ)) + (1 / ((2 : ℕ) : ℝ)) = 1)
    simpa only [smul_eq_mul, hmid] using h
  have hcomb : α * a ^ r + (1 - α) * c ^ r < (1 / ((2 : ℕ) : ℝ)) ^ r := by
    have hstrict : α * a ^ r + (1 - α) * c ^ r <
        (1 / ((2 : ℕ) : ℝ)) * a ^ r + (1 / ((2 : ℕ) : ℝ)) * c ^ r := by
      nlinarith
    linarith
  have heq : endogenousEU Sj P d r =
      ((4 : ℕ) : ℝ) * ((1 / ((2 : ℕ) : ℝ)) ^ r - (α * a ^ r + (1 - α) * c ^ r)) := by
    unfold endogenousEU expectedUtility utilSuccess utilFail utilStatusQuo utilBase
    simp only [a, c, α]
    push_cast; ring_nf
  rw [heq]
  push_cast
  linarith

/--
Risk-inversion theorem: for `0 < d < 1`, `S_j ∈ [0, 1]`, and `P ∈ (1/2, 1]`, whenever the
risk factor `r` becomes negative (`r < 0`), expected utility at `Q = 1` becomes strictly
negative, reversing the player's challenge decision.
-/
theorem endogenousEU_neg_of_r_neg {Sj P d r : ℝ}
    (hd0 : 0 < d) (hd1 : d < 1) (hSj0 : 0 ≤ Sj) (hSj1 : Sj ≤ 1)
    (hP : 1 / ((2 : ℕ) : ℝ) < P) (hP1 : P ≤ 1) (hr : r < 0) :
    endogenousEU Sj P d r < 0 := by
  set a := (1 - d) / ((2 : ℕ) : ℝ)
  set c := (1 + d) / ((2 : ℕ) : ℝ)
  set α := 1 - Sj * (1 - P)
  have ha : 0 < a := by simp only [a]; push_cast; linarith
  have hc : 0 < c := by simp only [c]; push_cast; linarith
  have hac : a < c := by simp only [a, c]; push_cast; linarith
  have hα : 1 / ((2 : ℕ) : ℝ) < α := by
    simp only [α]; push_cast at hP ⊢; nlinarith
  have hcr_lt : c ^ r < a ^ r := Real.rpow_lt_rpow_of_neg ha hac hr
  have hprod_lt : a * c < (1 / ((2 : ℕ) : ℝ)) * (1 / ((2 : ℕ) : ℝ)) := by
    simp only [a, c]; push_cast; nlinarith
  have hprod_r : ((1 / ((2 : ℕ) : ℝ)) ^ r) ^ 2 < a ^ r * c ^ r := by
    have h1 : ((1 / ((2 : ℕ) : ℝ)) * (1 / ((2 : ℕ) : ℝ))) ^ r < (a * c) ^ r :=
      Real.rpow_lt_rpow_of_neg (mul_pos ha hc) hprod_lt hr
    rw [Real.mul_rpow (le_of_lt ha) (le_of_lt hc),
        Real.mul_rpow (by norm_num) (by norm_num)] at h1
    nlinarith
  have hamgm : (1 / ((2 : ℕ) : ℝ)) ^ r < (a ^ r + c ^ r) / ((2 : ℕ) : ℝ) := by
    have hsq : ((1 / ((2 : ℕ) : ℝ)) ^ r) ^ 2 < ((a ^ r + c ^ r) / ((2 : ℕ) : ℝ)) ^ 2 := by
      have hge : a ^ r * c ^ r ≤ ((a ^ r + c ^ r) / ((2 : ℕ) : ℝ)) ^ 2 := by
        push_cast; nlinarith [sq_nonneg (a ^ r - c ^ r)]
      linarith
    have hpos1 : 0 < (1 / ((2 : ℕ) : ℝ)) ^ r := Real.rpow_pos_of_pos (by norm_num) r
    have hpos2 : 0 < (a ^ r + c ^ r) / ((2 : ℕ) : ℝ) := by
      have : 0 < a ^ r := Real.rpow_pos_of_pos ha r
      have : 0 < c ^ r := Real.rpow_pos_of_pos hc r
      push_cast; linarith
    nlinarith
  have hcomb : (1 / ((2 : ℕ) : ℝ)) ^ r < α * a ^ r + (1 - α) * c ^ r := by
    have hstrict : (a ^ r + c ^ r) / ((2 : ℕ) : ℝ) < α * a ^ r + (1 - α) * c ^ r := by
      push_cast at hα ⊢; nlinarith
    linarith
  have heq : endogenousEU Sj P d r =
      ((4 : ℕ) : ℝ) * ((1 / ((2 : ℕ) : ℝ)) ^ r - (α * a ^ r + (1 - α) * c ^ r)) := by
    unfold endogenousEU expectedUtility utilSuccess utilFail utilStatusQuo utilBase
    simp only [a, c, α]
    push_cast; ring_nf
  rw [heq]
  push_cast
  linarith

/--
Single round of Preana's endogenous bargaining-and-learning dynamics (unclamped Eq. 7):
if `endogenousEU > 0`, player `i` initiates a challenge, records outcome `o`, and updates
`L` and `r`; otherwise player `i` makes no challenge and the risk and learning state `(r, L)` is unchanged.
-/
noncomputable def bargainingStep (Sj P d β Si : ℝ) (o : OfferOutcome) (st : ℝ × ℤ) : ℝ × ℤ :=
  if 0 < endogenousEU Sj P d st.1 then
    let L' := updateLearn st.2 o
    (updateRisk st.1 β Si L', L')
  else st

/-- Same endogenous bargaining round with the risk update clamped to `[1/2, 2]`. -/
noncomputable def bargainingStepClamped (Sj P d β Si : ℝ) (o : OfferOutcome) (st : ℝ × ℤ) : ℝ × ℤ :=
  if 0 < endogenousEU Sj P d st.1 then
    let L' := updateLearn st.2 o
    (updateRiskClamped st.1 β Si L', L')
  else st

/-- Multi-round unclamped endogenous bargaining trajectory from `(r₀, 0)`. -/
noncomputable def bargainingRun (Sj P d β Si r₀ : ℝ) (o : OfferOutcome) (k : ℕ) : ℝ × ℤ :=
  Nat.rec (motive := fun _ => ℝ × ℤ) (r₀, 0) (fun _ st => bargainingStep Sj P d β Si o st) k

/-- Multi-round clamped endogenous bargaining trajectory from `(r₀, 0)`. -/
noncomputable def bargainingRunClamped (Sj P d β Si r₀ : ℝ) (o : OfferOutcome) (k : ℕ) : ℝ × ℤ :=
  Nat.rec (motive := fun _ => ℝ × ℤ) (r₀, 0) (fun _ st => bargainingStepClamped Sj P d β Si o st) k

private theorem bargainingRun_succ (Sj P d β Si r₀ : ℝ) (o : OfferOutcome) (k : ℕ) :
    bargainingRun Sj P d β Si r₀ o (k + 1) =
      bargainingStep Sj P d β Si o (bargainingRun Sj P d β Si r₀ o k) := rfl

private theorem bargainingRunClamped_succ (Sj P d β Si r₀ : ℝ) (o : OfferOutcome) (k : ℕ) :
    bargainingRunClamped Sj P d β Si r₀ o (k + 1) =
      bargainingStepClamped Sj P d β Si o (bargainingRunClamped Sj P d β Si r₀ o k) := rfl

/--
Under any losing outcome (`learnDelta o < 0`), the clamped endogenous trajectory stays in
`[1/2, 1]` and keeps `endogenousEU > 0` at every round `k`.
-/
theorem bargainingRunClamped_stays_pos {Sj P d β Si r₀ : ℝ} {o : OfferOutcome}
    (hd0 : 0 < d) (hd1 : d < 1) (hSj0 : 0 ≤ Sj) (hSj1 : Sj ≤ 1)
    (hP : 1 / ((2 : ℕ) : ℝ) < P) (hP1 : P ≤ 1) (hβ : 0 < β) (hS : 0 < Si)
    (hrlo : 1 / ((2 : ℕ) : ℝ) ≤ r₀) (hrhi : r₀ ≤ 1)
    (ho : learnDelta o < 0) :
    ∀ k : ℕ,
      1 / ((2 : ℕ) : ℝ) ≤ (bargainingRunClamped Sj P d β Si r₀ o k).1 ∧
      (bargainingRunClamped Sj P d β Si r₀ o k).1 ≤ 1 ∧
      (bargainingRunClamped Sj P d β Si r₀ o k).2 ≤ 0 ∧
      0 < endogenousEU Sj P d (bargainingRunClamped Sj P d β Si r₀ o k).1 := by
  intro k
  induction k with
  | zero =>
    refine ⟨hrlo, hrhi, le_refl 0, ?_⟩
    have hr0_pos : 0 < r₀ := by push_cast at hrlo; linarith
    exact endogenousEU_pos_of_r_mem_Ioc hd0 hd1 hSj0 hSj1 hP hP1 hr0_pos hrhi
  | succ k ih =>
    rcases ih with ⟨hlo, hhi, hL, heu⟩
    simp only [bargainingRunClamped_succ, bargainingStepClamped, heu, ↓reduceIte]
    have hL' : updateLearn (bargainingRunClamped Sj P d β Si r₀ o k).2 o ≤ 0 := by
      unfold updateLearn; omega
    have hL'_cast : ((updateLearn (bargainingRunClamped Sj P d β Si r₀ o k).2 o : ℤ) : ℝ) ≤ 0 := by
      exact_mod_cast hL'
    have hupd_le : updateRisk (bargainingRunClamped Sj P d β Si r₀ o k).1 β Si
        (updateLearn (bargainingRunClamped Sj P d β Si r₀ o k).2 o) ≤ 1 := by
      unfold updateRisk
      have hnonpos : β * Si * ((updateLearn (bargainingRunClamped Sj P d β Si r₀ o k).2 o : ℤ) : ℝ) ≤ 0 :=
        mul_nonpos_of_nonneg_of_nonpos (mul_nonneg (le_of_lt hβ) (le_of_lt hS)) hL'_cast
      linarith
    have hcl_lo : 1 / ((2 : ℕ) : ℝ) ≤
        updateRiskClamped (bargainingRunClamped Sj P d β Si r₀ o k).1 β Si
          (updateLearn (bargainingRunClamped Sj P d β Si r₀ o k).2 o) :=
      (updateRiskClamped_mem_Icc _ _ _ _).1
    have hcl_hi : updateRiskClamped (bargainingRunClamped Sj P d β Si r₀ o k).1 β Si
        (updateLearn (bargainingRunClamped Sj P d β Si r₀ o k).2 o) ≤ 1 := by
      unfold updateRiskClamped
      exact max_le (by norm_num) (le_trans (min_le_right _ _) hupd_le)
    have hcl_pos : 0 < updateRiskClamped (bargainingRunClamped Sj P d β Si r₀ o k).1 β Si
        (updateLearn (bargainingRunClamped Sj P d β Si r₀ o k).2 o) := by
      push_cast at hcl_lo; linarith
    exact ⟨hcl_lo, hcl_hi, hL',
      endogenousEU_pos_of_r_mem_Ioc hd0 hd1 hSj0 hSj1 hP hP1 hcl_pos hcl_hi⟩

/--
General reachable-escape theorem: for any `0 < d < 1`, `S_j ∈ [0, 1]`, `P ∈ (1/2, 1]`,
`β > 0`, `S_i > 0`, `r₀ ∈ [1/2, 1]`, and any losing outcome (`learnDelta o < 0`), the
unclamped endogenous trajectory reaches a finite round `k` with `r_k ≤ 0`.
-/
theorem bargainingRun_exists_nonpos {Sj P d β Si r₀ : ℝ} {o : OfferOutcome}
    (hd0 : 0 < d) (hd1 : d < 1) (hSj0 : 0 ≤ Sj) (hSj1 : Sj ≤ 1)
    (hP : 1 / ((2 : ℕ) : ℝ) < P) (hP1 : P ≤ 1) (hβ : 0 < β) (hS : 0 < Si)
    (hrlo : 1 / ((2 : ℕ) : ℝ) ≤ r₀) (hrhi : r₀ ≤ 1)
    (ho : learnDelta o < 0) :
    ∃ k : ℕ, (bargainingRun Sj P d β Si r₀ o k).1 ≤ 0 := by
  by_contra hall
  push Not at hall
  have hform : ∀ k : ℕ,
      (bargainingRun Sj P d β Si r₀ o k).1 ≤ 1 ∧
      (bargainingRun Sj P d β Si r₀ o k).2 = (k : ℤ) * learnDelta o ∧
      (bargainingRun Sj P d β Si r₀ o k).1 =
        r₀ + β * Si * (learnDelta o : ℝ) * ((k : ℝ) * ((k : ℝ) + 1) / ((2 : ℕ) : ℝ)) := by
    intro k
    induction k with
    | zero =>
      simp [bargainingRun, hrhi]
    | succ k ih =>
      rcases ih with ⟨hhi, hL, hr⟩
      have hpos : 0 < (bargainingRun Sj P d β Si r₀ o k).1 := hall k
      have heu : 0 < endogenousEU Sj P d (bargainingRun Sj P d β Si r₀ o k).1 :=
        endogenousEU_pos_of_r_mem_Ioc hd0 hd1 hSj0 hSj1 hP hP1 hpos hhi
      simp only [bargainingRun_succ, bargainingStep, heu, ↓reduceIte]
      have hL' : updateLearn (bargainingRun Sj P d β Si r₀ o k).2 o = ((k + 1 : ℕ) : ℤ) * learnDelta o := by
        unfold updateLearn; rw [hL]; push_cast; ring
      have hdelta_neg : (learnDelta o : ℝ) < 0 := by exact_mod_cast ho
      have hr' : updateRisk (bargainingRun Sj P d β Si r₀ o k).1 β Si
          (updateLearn (bargainingRun Sj P d β Si r₀ o k).2 o) =
          r₀ + β * Si * (learnDelta o : ℝ) * (((k + 1 : ℕ) : ℝ) * (((k + 1 : ℕ) : ℝ) + 1) / ((2 : ℕ) : ℝ)) := by
        unfold updateRisk; rw [hr, hL']; push_cast; ring
      have hhi' : updateRisk (bargainingRun Sj P d β Si r₀ o k).1 β Si
          (updateLearn (bargainingRun Sj P d β Si r₀ o k).2 o) ≤ 1 := by
        rw [hr']
        have hnonpos : β * Si * (learnDelta o : ℝ) *
            (((k + 1 : ℕ) : ℝ) * (((k + 1 : ℕ) : ℝ) + 1) / ((2 : ℕ) : ℝ)) ≤ 0 := by
          have h1 : β * Si * (learnDelta o : ℝ) ≤ 0 :=
            mul_nonpos_of_nonneg_of_nonpos (mul_nonneg (le_of_lt hβ) (le_of_lt hS)) (le_of_lt hdelta_neg)
          have h2 : 0 ≤ (((k + 1 : ℕ) : ℝ) * (((k + 1 : ℕ) : ℝ) + 1) / ((2 : ℕ) : ℝ)) := by
            positivity
          exact mul_nonpos_of_nonpos_of_nonneg h1 h2
        linarith
      exact ⟨hhi', hL', hr'⟩
  have hdelta_le : (learnDelta o : ℝ) ≤ -1 := by
    have : learnDelta o ≤ -1 := by omega
    exact_mod_cast this
  obtain ⟨k, hk⟩ := exists_nat_gt (r₀ / (β * Si))
  have hr0_pos : 0 < r₀ := by push_cast at hrlo; linarith
  have hk_pos : 0 < (k : ℝ) := lt_trans (div_pos hr0_pos (mul_pos hβ hS)) hk
  have hterm : r₀ < β * Si * (k : ℝ) := by
    have h1 : r₀ < (k : ℝ) * (β * Si) := (div_lt_iff₀ (mul_pos hβ hS)).mp hk
    linarith
  have hquad : (k : ℝ) ≤ (k : ℝ) * ((k : ℝ) + 1) / ((2 : ℕ) : ℝ) := by
    have hk1 : (1 : ℝ) ≤ (k : ℝ) := by
      have : 1 ≤ k := by
        by_contra h0
        have hk0 : k = 0 := by omega
        rw [hk0] at hk_pos; simp at hk_pos
      exact_mod_cast this
    push_cast; nlinarith
  have hstep1 : β * Si * (learnDelta o : ℝ) * ((k : ℝ) * ((k : ℝ) + 1) / ((2 : ℕ) : ℝ)) ≤
      -(β * Si * (k : ℝ)) := by
    have h1 : β * Si * (learnDelta o : ℝ) ≤ -(β * Si) := by
      nlinarith [mul_pos hβ hS]
    nlinarith [mul_pos hβ hS]
  have hpos_k := hall k
  rw [(hform k).2.2] at hpos_k
  linarith

/--
Concrete Case Study 3 reachable trajectory (Ghalibaf vs Jalili: `β = 0.01`, `S_i = 1`,
`S_j = 7/10`, `P = 2285/2701`, `d = 4/9`, `r₀ = 1`, `confrontationILoses`):
- At round 6, the unclamped trajectory escapes `[1/2, 2]` with `r_6 = 37/100 < 1/2`.
- At round 8, it crosses below zero with `r_8 = -8/100 < 0`, whereas the clamped trajectory
  remains at `1/2`.
- Consequently, at reachable round 8, clamping changes the selected offer scenario for every
  opponent utility `e_j`.
-/
theorem cs3_ghalibaf_jalili_reachable_escape_and_flip (ej : ℝ) :
    let Sj := ((7 : ℕ) : ℝ) / ((10 : ℕ) : ℝ)
    let P := ((2285 : ℕ) : ℝ) / ((2701 : ℕ) : ℝ)
    let d := ((4 : ℕ) : ℝ) / ((9 : ℕ) : ℝ)
    let β := 1 / ((100 : ℕ) : ℝ)
    let Si := (1 : ℝ)
    (bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 6).1 = ((37 : ℕ) : ℝ) / ((100 : ℕ) : ℝ) ∧
    (bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 8).1 = -(((8 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)) ∧
    (bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 8).1 = 1 / ((2 : ℕ) : ℝ) ∧
    classifyScenario (endogenousEU Sj P d (bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 8).1) ej ≠
      classifyScenario (endogenousEU Sj P d (bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 8).1) ej := by
  intro Sj P d β Si
  have hd0 : 0 < d := by simp only [d]; norm_num
  have hd1 : d < 1 := by simp only [d]; norm_num
  have hSj0 : 0 ≤ Sj := by simp only [Sj]; norm_num
  have hSj1 : Sj ≤ 1 := by simp only [Sj]; norm_num
  have hP : 1 / ((2 : ℕ) : ℝ) < P := by simp only [P]; norm_num
  have hP1 : P ≤ 1 := by simp only [P]; norm_num
  have hpos_step : ∀ {r : ℝ}, 0 < r → r ≤ 1 → 0 < endogenousEU Sj P d r :=
    fun hr0 hr1 => endogenousEU_pos_of_r_mem_Ioc hd0 hd1 hSj0 hSj1 hP hP1 hr0 hr1
  have hrun_step : ∀ {k : ℕ} {r : ℝ} {L : ℤ},
      bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses k = (r, L) →
      0 < r → r ≤ 1 →
      bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses (k + 1) =
        (updateRisk r β Si (updateLearn L OfferOutcome.confrontationILoses),
         updateLearn L OfferOutcome.confrontationILoses) := by
    intro k r L hk hr0 hr1
    simp only [bargainingRun_succ, bargainingStep, hk, hpos_step hr0 hr1, ↓reduceIte]
  have hcl_step : ∀ {k : ℕ} {r : ℝ} {L : ℤ},
      bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses k = (r, L) →
      0 < r → r ≤ 1 →
      bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses (k + 1) =
        (updateRiskClamped r β Si (updateLearn L OfferOutcome.confrontationILoses),
         updateLearn L OfferOutcome.confrontationILoses) := by
    intro k r L hk hr0 hr1
    simp only [bargainingRunClamped_succ, bargainingStepClamped, hk, hpos_step hr0 hr1, ↓reduceIte]
  have hr0 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 0 = (1, 0) := rfl
  have hr1 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 1 = (((97 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -3) := by
    rw [hrun_step hr0 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hr2 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 2 = (((91 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -6) := by
    rw [hrun_step hr1 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hr3 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 3 = (((82 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -9) := by
    rw [hrun_step hr2 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hr4 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 4 = (((70 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -12) := by
    rw [hrun_step hr3 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hr5 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 5 = (((55 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -15) := by
    rw [hrun_step hr4 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hr6 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 6 = (((37 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -18) := by
    rw [hrun_step hr5 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hr7 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 7 = (((16 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -21) := by
    rw [hrun_step hr6 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hr8 : bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 8 = (-(((8 : ℕ) : ℝ) / ((100 : ℕ) : ℝ)), -24) := by
    rw [hrun_step hr7 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRisk, β, Si]; ext <;> norm_num
  have hc0 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 0 = (1, 0) := rfl
  have hc1 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 1 = (((97 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -3) := by
    rw [hcl_step hc0 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have hc2 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 2 = (((91 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -6) := by
    rw [hcl_step hc1 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have hc3 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 3 = (((82 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -9) := by
    rw [hcl_step hc2 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have hc4 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 4 = (((70 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -12) := by
    rw [hcl_step hc3 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have hc5 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 5 = (((55 : ℕ) : ℝ) / ((100 : ℕ) : ℝ), -15) := by
    rw [hcl_step hc4 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have hc6 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 6 = (1 / ((2 : ℕ) : ℝ), -18) := by
    rw [hcl_step hc5 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have hc7 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 7 = (1 / ((2 : ℕ) : ℝ), -21) := by
    rw [hcl_step hc6 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have hc8 : bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 8 = (1 / ((2 : ℕ) : ℝ), -24) := by
    rw [hcl_step hc7 (by norm_num) (by norm_num)]; simp only [updateLearn, learnDelta, updateRiskClamped, updateRisk, β, Si]; ext <;> norm_num
  have heu_neg : endogenousEU Sj P d (bargainingRun Sj P d β Si 1 OfferOutcome.confrontationILoses 8).1 < 0 := by
    rw [hr8]
    exact endogenousEU_neg_of_r_neg hd0 hd1 hSj0 hSj1 hP hP1 (by norm_num)
  have heu_pos : 0 < endogenousEU Sj P d (bargainingRunClamped Sj P d β Si 1 OfferOutcome.confrontationILoses 8).1 := by
    rw [hc8]
    exact hpos_step (by norm_num) (by norm_num)
  refine ⟨by rw [hr6], by rw [hr8], by rw [hc8], ?_⟩
  exact classifyScenario_ne_of_sign_flip (Or.inr ⟨le_of_lt heu_neg, heu_pos⟩)

end Bargaining
\end{lstlisting}

\clearpage
\section{Supporting Robustness Guards and Boundary Bounds}\label{supporting-robustness-guards-and-boundary-bounds}

Extensions beyond the paper, added after the Palomar review: robust guarded variants of the success probability, normalized votes, status-quo probability, risk score, risk factor, utilities and expected utility (X1, X4, X6); the finite-round escape of the repeated-outcome trajectory and a clamped update (X2); Black's median voter theorem for weighted majority (X3); and the perceived expected utility with exponent \(r_{ji}\) (X5). These guards and stronger results go beyond the paper.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section7-64ac247535.png}
\caption{Declaration dependency graph for Supporting Robustness Guards and Boundary Bounds}
\end{figure}

\subsection{Supporting robustness guards and boundary bounds}\label{supporting-robustness-guards-and-boundary-bounds-1}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X1: Robust Success Probability (Extension beyond the paper)}
Let \(A(i,j) = \sum_k |a_k(i,j)|\). The robust success probability is \(P_{\mathrm{rob}}(i,j) =\allowbreak P_{\mathrm{ref}}(i,j)\) if \(A(i,j) > 0\), and \(P_{\mathrm{rob}}(i,j) = 1/2\) if \(A(i,j) = 0\). The fallback \(1/2\) means ``undecided''. \(A(i,j) = 0\) happens for distinct players with the same position and when all voting weights are zero. - (a) \(P_{\mathrm{rob}} = P_{\mathrm{ref}}\) whenever \(A(i,j) > 0\). - (b) \(P_{\mathrm{rob}}(i,j) \in [0, 1]\) and \(P_{\mathrm{rob}}(i,j) + P_{\mathrm{rob}}(j,i) =\allowbreak 1\) for every profile, with no hypothesis.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X2: Finite-Round Escape Under a Repeated Outcome, and a Clamped Update (Extension beyond the paper)}
Starting from zero learning, after each round with the same outcome \(o\) the learning entry is \(L_k = k \Delta(o)\), and the trajectory is \(r_0 = r\), \(r_{k+1} = r_k + \beta S_i L_{k+1}\). Its closed form is \(r_k =\allowbreak r + \beta S_i \Delta(o)\,\allowbreak k(k+1)/2\). - If \(\beta > 0\), \(S_i > 0\) and \(\Delta(o) = -3\) (repeated loss), then \(r_k < -1\) for some \(k\); if \(r \le 1\), this holds at \(k = \lceil 2/(\beta S_i) \rceil + 1\). - If \(\beta > 0\), \(S_i > 0\) and \(\Delta(o) = 3\) (repeated win), then \(r_k > 1\) for some \(k\); if \(r \ge -1\), this holds at \(k = \lceil 1/(\beta S_i) \rceil + 1\). - The clamped update is the Eq. 7 update projected onto \([1/2, 2]\). It always lands in \([1/2, 2]\), agrees with Eq. 7 when the Eq. 7 result is in \([1/2, 2]\), and its repeated-outcome trajectory stays in \([1/2, 2]\) after every round \(k \ge 1\), for every \(\beta\), \(S_i\), \(r\) and outcome.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X3: Black's Median Voter Theorem for Weighted Majority (Extension beyond the paper)}
The weighted-majority weight for \(y\) over \(z\) is the total weight of voters strictly closer to \(y\) than to \(z\). Position \(\mu\) is weakly preferred by weighted majority to \(y\) if this weight for \(y\) over \(\mu\) is at most the weight for \(\mu\) over \(y\). - If \(\mu\) is a weighted median, then \(\mu\) is weakly preferred by weighted majority to every real alternative \(y\). This is the weighted-majority form of Black's theorem for distance-based preferences on the line. - The aggregate-distance rule of T3 differs from weighted majority. With a voter of weight \(2\) at position \(4\) and a voter of weight \(1\) at position \(10\), weighted majority prefers \(0\) to \(10\) (weights \(2\) vs \(1\)), but the aggregate-distance score of \(0\) over \(10\) is \(-6\), so \(0\) is not an aggregate-distance Condorcet winner.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X4: Robust Normalized Votes and Zero Span (Extension beyond the paper)}
The robust pairwise vote is \(\tilde v(x_j,\allowbreak x_m) / \operatorname{span}\) if \(\operatorname{span} > 0\), and the unnormalized vote \(\tilde v(x_j, x_m)\) otherwise. The robust total support is the sum of robust pairwise votes. - At span \(0\), the original normalized vote and total support are \(0\) for every pair, by Lean's totalized division. - (a) The robust vote equals the normalized vote when \(\operatorname{span} > 0\). - (b) For every span, the robust vote is antisymmetric and the robust self-vote is \(0\). For \(n \ge 1\) and every span, robust total support orders players exactly as reverse weighted \(L^1\) distance, and a player at a weighted median maximizes robust total support. - The original results \texttt{total\allowbreak{}Support\_\allowbreak{}le\_\allowbreak{}iff\_\allowbreak{}weighted\allowbreak{}L1\_\allowbreak{}ge} (T2) and \texttt{weighted\allowbreak{}Median\_\allowbreak{}maximizes\_\allowbreak{}total\allowbreak{}Support} (T3) require \(0 < \operatorname{span}\); the original identities \texttt{pairwise\allowbreak{}Vote\_\allowbreak{}antisymm}, \texttt{pairwise\allowbreak{}Vote\_\allowbreak{}self} and \texttt{total\allowbreak{}Support\_\allowbreak{}eq} hold for every span.
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X5: Perceived Expected Utility with Exponent \$r\_\{ji\}\$ (Eq. 3) (Extension beyond the paper)}
The perceived expected utility is the expected-utility formula with \(U_{si}\), \(U_{fi}\), \(U_{sq}\), \(U_{bi}\) and \(U_{wi}\) all evaluated at the perceived exponent \(r_{ji}\). - At \(r_{ji} = 1\) it equals \(2d(2 S_j P + 1 - 2 S_j) - (1 - Q)(T U_{bi} + (1 - T) U_{wi})\), with \(U_{bi}, U_{wi}\) at exponent \(1\). - A self-challenge (\(d = 0\)) under status quo (\(Q = 1\)) gives \(0\). - It is non-decreasing in \(P\) when \(S_j \ge 0\), \(d \in [0, 1]\) and \(r_{ji} > 0\).
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X6: Other Robust Guards and the Robust Pipeline (Extension beyond the paper)}
\begin{itemize}
\item
  Robust risk score: \(0\) (risk neutral) when \(S_{\max} \le S_{\min}\); otherwise the Eq. 5 score clamped to \([-1, 1]\). It lies in \([-1, 1]\) for all inputs.
\item
  Robust risk factor: Eq. 6 applied to its argument clamped to \([-1, 1]\). It lies in \([1/2, 2]\) for all inputs.
\item
  Robust status-quo probability: the refined product with each \(S_k\) and \(P_k\) clamped to \([0, 1]\). It lies in \([0, 1]\) for all inputs.
\item
  Robust normalized distance: \(0\) when the span is not positive; otherwise \(|x_i - x_j|/\operatorname{span}\) clamped to \([0, 1]\).
\item
  Robust utility map: base clamped to \([0, 1]\) and exponent clamped to \([1/2, 2]\). Robust improvement and worsening bases: \(1/2\) when the span is not positive; otherwise clamped to \([0, 1/2]\) and \([1/2, 1]\). All robust component utilities lie in \([-2, 2]\) for all inputs.
\item
  Robust expected utility: the formula with salience, probabilities and component utilities clamped to their ranges. It lies in \([-4, 4]\) for all inputs.
\item
  Robust pipeline: salience of \(j\) clamped, robust \(P\), robust \(Q\), \(T\), robust normalized distance, robust component utilities, then the expected-utility formula. It lies in \([-4, 4]\) for every profile, span, parameter functions, players, median and exponent, with no hypotheses.
\item
  Each robust variant agrees with the original or refined definition whenever that definition is well-defined and its inputs are in range.
\end{itemize}
\end{sourcequote}

\begin{sourcequote}{AI paraphrase of Eftekhari and Rahimi (2014), item X7: Boundary Cases: Explicit Guards and Stronger Results (Extension beyond the paper)}
\begin{itemize}
\item
  Empty player set: handled non-vacuously via the position-based robust win probability in item X9 (\texttt{prob\allowbreak{}Success\allowbreak{}Pos\allowbreak{}Robust\_\allowbreak{}empty\allowbreak{}Profile}, evaluating to \(1/2\) for all real positions \(x_i, x_j \in \mathbb{R}\)), alongside total weight \(0\) and every real number being a weighted median.
\item
  Coincident positions and all weights zero: in both cases the robust success probability is 1/2. When all voting weights are zero, every position is a weighted median, and the robust total support of every player is 0 for every span.
\item
  No third party: when no player other than \(i\) and \(j\) remains, the robust status-quo probability is 1 (the empty product).
\item
  Degenerate salience range: when \(S_{\max} \le S_{\min}\), the robust risk score is 0, risk neutral.
\item
  Learning values outside \([-1, 1]\) and \(\beta\) outside \((0, 1)\): the robust learning entry clamps the integer learning value to \([-1, 1]\), and the robust learning update clamps its result to \([1/2, 2]\). It lies in \([1/2, 2]\) for every \(r\), \(\beta\), \(S_i\) and \(L\), and agrees with Eq. 7 when \(L \in [-1, 1]\) and the Eq. 7 result is in \([1/2, 2]\). Its repeated-outcome trajectory stays in \([1/2, 2]\) after every round.
\item
  Robust perceived expected utility (Eq. 3): built from the robust pieces with the component utilities at the robust risk factor of the perceived score, it lies in \([-4, 4]\) with no hypotheses.
\end{itemize}
\end{sourcequote}

\emph{AI-generated mathematical-English summary of \texttt{Bargaining/\allowbreak{}Extensions.\allowbreak{}lean} (generated by Grok Bot (grok-bot); every declaration below is backed by machine-checked Lean 4 code).}

\textbf{Alignment notes.} Extension beyond the paper. Every declaration in this file is new; no definition or theorem of the earlier modules is changed. Each robust variant has an explicit fallback and agrees with the original or refined definition whenever that definition is well-defined and its inputs are in range; its range properties hold with no hypotheses.

\textbf{Definition} (\texttt{abs\allowbreak{}Support\allowbreak{}Sum}). The sum of absolute net supports \(A(i, j) = \sum_k |a_k(i, j)|\), the denominator of the refined success probability.

\textbf{Theorem} (\texttt{abs\allowbreak{}Support\allowbreak{}Sum\_\allowbreak{}nonneg}). For every profile and all players \(i, j\), \(0 \le A(i, j)\).

\textbf{Theorem} (\texttt{abs\allowbreak{}Support\allowbreak{}Sum\_\allowbreak{}symm}). For every profile and all players \(i, j\), \(A(j, i) = A(i, j)\).

\textbf{Definition} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust}). Extension beyond the paper. The robust success probability: \(P_{\mathrm{ref}}(i, j)\) if \(A(i, j) \ne 0\), and \(1/2\) if \(A(i, j) = 0\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}prob\allowbreak{}Success}). Extension beyond the paper. If \(0 < A(i, j)\), then \(P_{\mathrm{rob}}(i,\allowbreak j) =\allowbreak P_{\mathrm{ref}}(i,\allowbreak j)\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}zero\_\allowbreak{}denom}). Extension beyond the paper. If \(A(i, j) = 0\), then \(P_{\mathrm{rob}}(i, j) = 1/2\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. For every profile and all players \(i, j\), \(0 \le P_{\mathrm{rob}}(i, j) \le 1\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}add\_\allowbreak{}symm}). Extension beyond the paper. For every profile and all players \(i, j\), \(P_{\mathrm{rob}}(i,\allowbreak j) + P_{\mathrm{rob}}(j,\allowbreak i) =\allowbreak 1\), with no hypothesis.

\textbf{Theorem} (\texttt{abs\allowbreak{}Support\allowbreak{}Sum\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}pos\_\allowbreak{}eq}). If \(x_i = x_j\), then \(A(i, j) = 0\).

\textbf{Theorem} (\texttt{abs\allowbreak{}Support\allowbreak{}Sum\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}weights\_\allowbreak{}zero}). If \(w_k = 0\) for every player \(k\), then \(A(i, j) = 0\).

\textbf{Definition} (\texttt{pairwise\allowbreak{}Vote\allowbreak{}Robust}). Extension beyond the paper. The robust pairwise vote: \(\tilde v(x_j, x_m)/\operatorname{span}\) if \(0 < \operatorname{span}\), and \(\tilde v(x_j, x_m)\) otherwise.

\textbf{Definition} (\texttt{total\allowbreak{}Support\allowbreak{}Robust}). Extension beyond the paper. The robust total support of player \(j\): the sum of the robust pairwise votes of \(j\) over all players \(m\).

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Vote\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}pairwise\allowbreak{}Vote}). Extension beyond the paper. If \(0 < \operatorname{span}\), the robust pairwise vote equals the normalized pairwise vote.

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Vote\allowbreak{}Robust\_\allowbreak{}of\_\allowbreak{}nonpos}). Extension beyond the paper. If \(\operatorname{span} \le 0\), the robust pairwise vote equals the unnormalized vote.

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Vote\_\allowbreak{}span\_\allowbreak{}zero}). For every profile and all players \(j, m\), the normalized pairwise vote at span \(0\) is \(0\).

\textbf{Theorem} (\texttt{total\allowbreak{}Support\_\allowbreak{}span\_\allowbreak{}zero}). For every profile and every player \(j\), the total support at span \(0\) is \(0\).

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Vote\allowbreak{}Robust\_\allowbreak{}antisymm}). Extension beyond the paper. For every span, the robust pairwise vote is antisymmetric.

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Vote\allowbreak{}Robust\_\allowbreak{}self}). Extension beyond the paper. For every span, the robust self-vote is \(0\).

\textbf{Theorem} (\texttt{total\allowbreak{}Support\allowbreak{}Robust\_\allowbreak{}eq}). Extension beyond the paper. For every span, the robust total support equals \((\sum_m L_1(x_m) - n L_1(x_j))/\operatorname{span}\) if \(0 < \operatorname{span}\), and \(\sum_m L_1(x_m) - n L_1(x_j)\) otherwise.

\textbf{Theorem} (\texttt{total\allowbreak{}Support\allowbreak{}Robust\_\allowbreak{}le\_\allowbreak{}iff\_\allowbreak{}weighted\allowbreak{}L1\_\allowbreak{}ge}). Extension beyond the paper. If \(0 < n\), then for every span and all players \(j_1, j_2\), the robust total support of \(j_1\) is at most that of \(j_2\) if and only if \(L_1(x_{j_2}) \le L_1(x_{j_1})\).

\textbf{Theorem} (\texttt{weighted\allowbreak{}Median\_\allowbreak{}maximizes\_\allowbreak{}total\allowbreak{}Support\allowbreak{}Robust}). Extension beyond the paper. If \(0 < n\) and \(x_j\) is a weighted median, then for every span every player \(m\) has robust total support at most that of \(j\).

\textbf{Definition} (\texttt{majority\allowbreak{}Weight}). The weighted-majority weight for \(y\) over \(z\): the total weight of voters \(k\) with \(|x_k - y| < |x_k - z|\).

\textbf{Definition} (\texttt{Weighted\allowbreak{}Majority\allowbreak{}Pref}). Position \(\mu\) is weakly preferred by weighted majority to \(y\) if the weighted-majority weight for \(y\) over \(\mu\) is at most that for \(\mu\) over \(y\).

\textbf{Definition} (\texttt{Is\allowbreak{}Weighted\allowbreak{}Majority\allowbreak{}Winner}). Position \(\mu\) is a weighted-majority Condorcet winner if it is weakly preferred by weighted majority to every real \(y\).

\textbf{Theorem} (\texttt{sum\_\allowbreak{}left\_\allowbreak{}add\_\allowbreak{}sum\_\allowbreak{}right}). The weight of voters with \(x_k \le \mu\) plus the weight of voters with \(\mu < x_k\) equals \(W\).

\textbf{Theorem} (\texttt{sum\_\allowbreak{}ge\_\allowbreak{}add\_\allowbreak{}sum\_\allowbreak{}lt}). The weight of voters with \(\mu \le x_k\) plus the weight of voters with \(x_k < \mu\) equals \(W\).

\textbf{Theorem} (\texttt{weighted\allowbreak{}Median\_\allowbreak{}is\allowbreak{}Weighted\allowbreak{}Majority\allowbreak{}Winner}). Extension beyond the paper. If \(\mu\) is a weighted median, then \(\mu\) is a weighted-majority Condorcet winner. This is Black's median voter theorem for weighted majority.

\textbf{Definition} (\texttt{example\allowbreak{}Profile}). The two-voter profile of the review example: weight \(2\) at position \(4\) and weight \(1\) at position \(10\).

\textbf{Theorem} (\texttt{aggregate\allowbreak{}Distance\_\allowbreak{}ne\_\allowbreak{}weighted\allowbreak{}Majority\_\allowbreak{}example}). Extension beyond the paper. On the example profile, the weighted-majority weight for \(0\) over \(10\) is \(2\) and for \(10\) over \(0\) is \(1\), so \(0\) is weakly preferred by weighted majority to \(10\); but \(\tilde v(0, 10) = -6\), so \(0\) is not an aggregate-distance Condorcet winner.

\textbf{Theorem} (\texttt{learn\allowbreak{}After\_\allowbreak{}succ}). For every outcome \(o\) and round \(k\), \(L_{k+1} = L_k + \Delta(o)\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}eq\_\allowbreak{}iterate\allowbreak{}Risk}). Extension beyond the paper. For every \(k\), the trajectory equals the first component of the existing iterated update \texttt{iterate\allowbreak{}Risk}.

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}closed\_\allowbreak{}form}). Extension beyond the paper. For every \(k\), \(r_k =\allowbreak r + \beta S_i \Delta(o) \,\allowbreak k(k+1)/2\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}loss\_\allowbreak{}lt}). Extension beyond the paper. If \(0 < \beta\), \(0 < S_i\) and \(\Delta(o) = -3\), then for every bound \(B\) some round \(k\) has \(r_k < B\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}win\_\allowbreak{}gt}). Extension beyond the paper. If \(0 < \beta\), \(0 < S_i\) and \(\Delta(o) = 3\), then for every bound \(B\) some round \(k\) has \(B < r_k\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}loss\_\allowbreak{}escapes}). Extension beyond the paper. Under repeated losses, some round \(k\) has \(r_k < -1\) and \(r_k < 1/2\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}win\_\allowbreak{}escapes}). Extension beyond the paper. Under repeated wins, some round \(k\) has \(1 < r_k\) and \(2 < r_k\).

\textbf{Definition} (\texttt{loss\allowbreak{}Round\allowbreak{}Bound}). The explicit round bound for repeated losses: \(\lceil 2/(\beta S_i)\rceil + 1\).

\textbf{Definition} (\texttt{win\allowbreak{}Round\allowbreak{}Bound}). The explicit round bound for repeated wins: \(\lceil 1/(\beta S_i)\rceil + 1\).

\textbf{Theorem} (\texttt{loss\allowbreak{}Round\allowbreak{}Bound\_\allowbreak{}ge}). If \(0 < \beta\) and \(0 < S_i\), then \(2/(\beta S_i)\) is at most the loss round bound.

\textbf{Theorem} (\texttt{win\allowbreak{}Round\allowbreak{}Bound\_\allowbreak{}ge}). If \(0 < \beta\) and \(0 < S_i\), then \(1/(\beta S_i)\) is at most the win round bound.

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}loss\_\allowbreak{}below\_\allowbreak{}bound}). Extension beyond the paper. If \(0 < \beta\), \(0 < S_i\), \(r \le 1\) and \(\Delta(o) = -3\), then at the loss round bound the trajectory is below \(-1\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\_\allowbreak{}win\_\allowbreak{}above\_\allowbreak{}bound}). Extension beyond the paper. If \(0 < \beta\), \(0 < S_i\), \(-1 \le r\) and \(\Delta(o) = 3\), then at the win round bound the trajectory is above \(1\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\allowbreak{}Clamped\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. For all inputs, the clamped update lies in \([1/2, 2]\).

\textbf{Theorem} (\texttt{update\allowbreak{}Risk\allowbreak{}Clamped\_\allowbreak{}eq\_\allowbreak{}update\allowbreak{}Risk}). Extension beyond the paper. If the Eq. 7 result lies in \([1/2, 2]\), the clamped update equals it.

\textbf{Theorem} (\texttt{risk\allowbreak{}Trajectory\allowbreak{}Clamped\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. For every \(r, \beta, S_i\), outcome and \(k\), the clamped trajectory after \(k + 1\) rounds lies in \([1/2, 2]\).

\textbf{Definition} (\texttt{clamp\allowbreak{}Unit}). The projection of \(x\) onto \([-1, 1]\): \(\max(-1, \min(1, x))\).

\textbf{Theorem} (\texttt{clamp\allowbreak{}Unit\_\allowbreak{}mem}). For every \(x\), \(-1 \le \operatorname{clampUnit}(x) \le 1\).

\textbf{Theorem} (\texttt{clamp\allowbreak{}Unit\_\allowbreak{}eq\_\allowbreak{}self}). If \(-1 \le x \le 1\), then \(\operatorname{clampUnit}(x) = x\).

\textbf{Definition} (\texttt{risk\allowbreak{}Score\allowbreak{}Robust}). Extension beyond the paper. The robust risk score: \(0\) if \(S_{\max} \le S_{\min}\); otherwise the Eq. 5 score clamped to \([-1, 1]\).

\textbf{Definition} (\texttt{risk\allowbreak{}Factor\allowbreak{}Robust}). Extension beyond the paper. The robust risk factor: Eq. 6 applied to its argument clamped to \([-1, 1]\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Score\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}risk\allowbreak{}Score}). Extension beyond the paper. If \(S_{\min} \le S_{\mathrm{act}} \le S_{\max}\) and \(S_{\min} < S_{\max}\), the robust risk score equals the Eq. 5 score.

\textbf{Theorem} (\texttt{risk\allowbreak{}Score\allowbreak{}Robust\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. For all inputs, the robust risk score lies in \([-1, 1]\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}risk\allowbreak{}Factor}). Extension beyond the paper. If \(-1 \le R \le 1\), the robust risk factor equals the Eq. 6 factor.

\textbf{Theorem} (\texttt{risk\allowbreak{}Factor\allowbreak{}Robust\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. For every \(R\), the robust risk factor lies in \([1/2, 2]\).

\textbf{Definition} (\texttt{clamp\allowbreak{}Prob}). The projection of \(x\) onto \([0, 1]\): \(\max(0, \min(1, x))\).

\textbf{Theorem} (\texttt{clamp\allowbreak{}Prob\_\allowbreak{}mem}). For every \(x\), \(0 \le \operatorname{clampProb}(x) \le 1\).

\textbf{Theorem} (\texttt{clamp\allowbreak{}Prob\_\allowbreak{}eq\_\allowbreak{}self}). If \(0 \le x \le 1\), then \(\operatorname{clampProb}(x) = x\).

\textbf{Definition} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Robust}). Extension beyond the paper. The robust status-quo probability: the refined product with every \(S_k\) and \(P_k\) clamped to \([0, 1]\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}prob\allowbreak{}Status\allowbreak{}Quo}). Extension beyond the paper. If \(S_k, P_k \in [0, 1]\) for all third parties, the robust status-quo probability equals the refined one.

\textbf{Theorem} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Robust\_\allowbreak{}mem\_\allowbreak{}Icc}). Extension beyond the paper. For all inputs, the robust status-quo probability lies in \([0, 1]\).

\textbf{Definition} (\texttt{norm\allowbreak{}Dist\allowbreak{}Robust}). Extension beyond the paper. The robust normalized distance: \(0\) if the span is not positive; otherwise \(|x_i - x_j|/\operatorname{span}\) clamped to \([0, 1]\).

\textbf{Theorem} (\texttt{norm\allowbreak{}Dist\allowbreak{}Robust\_\allowbreak{}mem}). Extension beyond the paper. The robust normalized distance lies in \([0, 1]\) for all inputs.

\textbf{Theorem} (\texttt{norm\allowbreak{}Dist\allowbreak{}Robust\_\allowbreak{}eq}). Extension beyond the paper. If \(0 < \operatorname{span}\) and \(|x_i - x_j| \le \operatorname{span}\), the robust normalized distance equals \(|x_i - x_j|/\operatorname{span}\).

\textbf{Definition} (\texttt{util\allowbreak{}Base\allowbreak{}Robust}). Extension beyond the paper. The robust utility map: \(u\) with the base clamped to \([0, 1]\) and the exponent clamped to \([1/2, 2]\).

\textbf{Theorem} (\texttt{clamp\allowbreak{}Exp\_\allowbreak{}pos}). For every \(r\), the exponent clamped to \([1/2, 2]\) is positive.

\textbf{Theorem} (\texttt{clamp\allowbreak{}Exp\_\allowbreak{}eq\_\allowbreak{}self}). If \(1/2 \le r \le 2\), the clamped exponent equals \(r\).

\textbf{Theorem} (\texttt{util\allowbreak{}Base\allowbreak{}Robust\_\allowbreak{}bounds}). Extension beyond the paper. For all \(b, r\), the robust utility map lies in \([-2, 2]\).

\textbf{Theorem} (\texttt{util\allowbreak{}Base\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}util\allowbreak{}Base}). Extension beyond the paper. If \(b \in [0, 1]\) and \(r \in [1/2, 2]\), the robust utility map equals \(u(b, r)\).

\textbf{Definition} (\texttt{util\allowbreak{}Success\allowbreak{}Robust}). Extension beyond the paper. The robust success utility, the robust utility map at base \(1/2 - d/2\).

\textbf{Definition} (\texttt{util\allowbreak{}Fail\allowbreak{}Robust}). Extension beyond the paper. The robust failure utility, the robust utility map at base \(1/2 + d/2\).

\textbf{Definition} (\texttt{util\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Robust}). Extension beyond the paper. The robust status-quo utility, the robust utility map at base \(1/2\).

\textbf{Definition} (\texttt{better\allowbreak{}Base\allowbreak{}Robust}). Extension beyond the paper. The robust improvement base: \(1/2\) if the span is not positive; otherwise the refined base clamped to \([0, 1/2]\).

\textbf{Definition} (\texttt{worse\allowbreak{}Base\allowbreak{}Robust}). Extension beyond the paper. The robust worsening base: \(1/2\) if the span is not positive; otherwise the refined base clamped to \([1/2, 1]\).

\textbf{Definition} (\texttt{util\allowbreak{}Better\allowbreak{}Robust}). Extension beyond the paper. The robust improvement utility, the robust utility map at the robust improvement base.

\textbf{Definition} (\texttt{util\allowbreak{}Worse\allowbreak{}Robust}). Extension beyond the paper. The robust worsening utility, the robust utility map at the robust worsening base.

\textbf{Theorem} (\texttt{better\allowbreak{}Base\allowbreak{}Robust\_\allowbreak{}mem}). Extension beyond the paper. The robust improvement base lies in \([0, 1]\) for all inputs.

\textbf{Theorem} (\texttt{worse\allowbreak{}Base\allowbreak{}Robust\_\allowbreak{}mem}). Extension beyond the paper. The robust worsening base lies in \([0, 1]\) for all inputs.

\textbf{Theorem} (\texttt{better\allowbreak{}Base\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}better\allowbreak{}Base}). Extension beyond the paper. Under the hypotheses of T11, the robust improvement base equals the refined improvement base.

\textbf{Theorem} (\texttt{worse\allowbreak{}Base\allowbreak{}Robust\_\allowbreak{}eq\_\allowbreak{}worse\allowbreak{}Base}). Extension beyond the paper. Under the hypotheses of T11, the robust worsening base equals the refined worsening base.

\textbf{Theorem} (\texttt{util\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}eq}). Extension beyond the paper. If \(d \in [0, 1]\) and \(r \in [1/2, 2]\), the robust success utility equals \(U_{si}\).

\textbf{Theorem} (\texttt{util\allowbreak{}Fail\allowbreak{}Robust\_\allowbreak{}eq}). Extension beyond the paper. If \(d \in [0, 1]\) and \(r \in [1/2, 2]\), the robust failure utility equals \(U_{fi}\).

\textbf{Theorem} (\texttt{util\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Robust\_\allowbreak{}eq}). Extension beyond the paper. If \(r \in [1/2, 2]\), the robust status-quo utility equals \(U_{sq}\).

\textbf{Theorem} (\texttt{robust\_\allowbreak{}utilities\_\allowbreak{}bounds}). Extension beyond the paper. For all inputs, all five robust component utilities lie in \([-2, 2]\).

\textbf{Definition} (\texttt{perceived\allowbreak{}Expected\allowbreak{}Utility}). Extension beyond the paper. The perceived expected utility (Eq. 3): the expected-utility formula with all five component utilities evaluated at the perceived exponent \(r_{ji}\).

\textbf{Theorem} (\texttt{perceived\allowbreak{}Expected\allowbreak{}Utility\_\allowbreak{}eq}). Extension beyond the paper. The perceived expected utility is the generic formula at the component utilities evaluated at \(r_{ji}\).

\textbf{Theorem} (\texttt{perceived\allowbreak{}Expected\allowbreak{}Utility\_\allowbreak{}risk\_\allowbreak{}neutral}). Extension beyond the paper. At \(r_{ji} = 1\), the perceived expected utility equals \(2d(2 S_j P + 1 - 2 S_j) - (1 - Q)(T U_{bi} + (1 - T) U_{wi})\), with \(U_{bi}, U_{wi}\) at exponent \(1\).

\textbf{Theorem} (\texttt{perceived\allowbreak{}Expected\allowbreak{}Utility\_\allowbreak{}self\_\allowbreak{}status\allowbreak{}Quo}). Extension beyond the paper. With \(d = 0\) and \(Q = 1\), the perceived expected utility is \(0\).

\textbf{Theorem} (\texttt{perceived\allowbreak{}Expected\allowbreak{}Utility\_\allowbreak{}mono\_\allowbreak{}P}). Extension beyond the paper. If \(0 \le S_j\), \(d \in [0, 1]\), \(0 < r_{ji}\) and \(P_1 \le P_2\), the perceived expected utility at \(P_1\) is at most that at \(P_2\).

\textbf{Definition} (\texttt{clamp\allowbreak{}Salience}). The salience clamped to \([0, 1]\).

\textbf{Definition} (\texttt{clamp\allowbreak{}Probability}). A probability clamped to \([0, 1]\).

\textbf{Definition} (\texttt{prob\allowbreak{}Positive\allowbreak{}Change\allowbreak{}Robust}). Extension beyond the paper. The positive-change indicator clamped to \([0, 1]\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Positive\allowbreak{}Change\allowbreak{}Robust\_\allowbreak{}eq}). The clamped positive-change indicator equals \(T\), which already lies in \(\{0, 1\}\).

\textbf{Definition} (\texttt{expected\allowbreak{}Utility\allowbreak{}Robust}). Extension beyond the paper. The robust expected utility: the formula with salience and the three probabilities clamped to \([0, 1]\) and the five component utilities clamped to \([-2, 2]\).

\textbf{Definition} (\texttt{robust\allowbreak{}Pipeline\allowbreak{}EU}). Extension beyond the paper. The robust pipeline value for a challenge of \(j\) by \(i\): clamped salience of \(j\), robust \(P\), robust \(Q\), \(T\), and robust component utilities at the robust normalized distance, combined by the expected-utility formula.

\textbf{Theorem} (\texttt{clamp\allowbreak{}Range\_\allowbreak{}mem}). For every \(x\), the projection of \(x\) onto \([-2, 2]\) lies in \([-2, 2]\).

\textbf{Theorem} (\texttt{convex\_\allowbreak{}bounds}). If \(w \in [0, 1]\) and \(a, b \in [-2, 2]\), then \(w a + (1 - w) b \in [-2, 2]\).

\textbf{Theorem} (\texttt{expected\allowbreak{}Utility\_\allowbreak{}bounds}). Extension beyond the paper. If \(S_j, P, Q, T \in [0, 1]\) and all five component utilities lie in \([-2, 2]\), then the expected utility lies in \([-4, 4]\).

\textbf{Theorem} (\texttt{expected\allowbreak{}Utility\allowbreak{}Robust\_\allowbreak{}bounds}). Extension beyond the paper. For all inputs, the robust expected utility lies in \([-4, 4]\).

\textbf{Theorem} (\texttt{robust\allowbreak{}Pipeline\allowbreak{}EU\_\allowbreak{}bounds}). Extension beyond the paper. For every profile, span, parameter functions, players, median and exponent, the robust pipeline value lies in \([-4, 4]\), with no hypotheses.

\textbf{Definition} (\texttt{empty\allowbreak{}Profile}). Extension beyond the paper. The empty profile, with no players.

\textbf{Theorem} (\texttt{abs\allowbreak{}Support\allowbreak{}Sum\_\allowbreak{}empty\allowbreak{}Profile}). Extension beyond the paper. On the empty profile, \(A(i, j) = 0\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\_\allowbreak{}empty\allowbreak{}Profile}). Extension beyond the paper. On the empty profile, the refined success probability is \(0\) in both directions.

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}empty\allowbreak{}Profile}). Extension beyond the paper. On the empty profile, the robust success probability is \(1/2\) in both directions.

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}of\_\allowbreak{}pos\_\allowbreak{}eq}). Extension beyond the paper. If \(x_i = x_j\), then \(P_{\mathrm{rob}}(i, j) = 1/2\).

\textbf{Theorem} (\texttt{prob\allowbreak{}Success\allowbreak{}Robust\_\allowbreak{}of\_\allowbreak{}weights\_\allowbreak{}zero}). Extension beyond the paper. If \(w_k = 0\) for every player \(k\), then \(P_{\mathrm{rob}}(i, j) = 1/2\).

\textbf{Theorem} (\texttt{weighted\allowbreak{}L1\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}weights\_\allowbreak{}zero}). Extension beyond the paper. If \(w_k = 0\) for every player \(k\), then \(L_1(y) = L_1(z)\) for all positions \(y, z\).

\textbf{Theorem} (\texttt{is\allowbreak{}Weighted\allowbreak{}Median\_\allowbreak{}of\_\allowbreak{}weights\_\allowbreak{}zero}). Extension beyond the paper. If \(w_k = 0\) for every player \(k\), then every position is a weighted median.

\textbf{Theorem} (\texttt{unnorm\allowbreak{}Pairwise\allowbreak{}Vote\_\allowbreak{}of\_\allowbreak{}weights\_\allowbreak{}zero}). Extension beyond the paper. If \(w_k = 0\) for every player \(k\), then the unnormalized vote is \(0\) for every pair of positions.

\textbf{Theorem} (\texttt{total\allowbreak{}Support\allowbreak{}Robust\_\allowbreak{}of\_\allowbreak{}weights\_\allowbreak{}zero}). Extension beyond the paper. If \(w_k = 0\) for every player \(k\), then the robust total support of every player is \(0\), for every span.

\textbf{Theorem} (\texttt{prob\allowbreak{}Status\allowbreak{}Quo\allowbreak{}Robust\_\allowbreak{}no\_\allowbreak{}third\_\allowbreak{}party}). Extension beyond the paper. If no third party remains, the robust status-quo probability is \(1\).

\textbf{Theorem} (\texttt{risk\allowbreak{}Score\allowbreak{}Robust\_\allowbreak{}of\_\allowbreak{}degenerate}). Extension beyond the paper. If \(S_{\max} \le S_{\min}\), the robust risk score is \(0\) (risk neutral).

\textbf{Definition} (\texttt{perceived\allowbreak{}Expected\allowbreak{}Utility\allowbreak{}Robust}). Extension beyond the paper. The robust perceived expected utility (Eq. 3) built from robust pieces, with the component utilities evaluated at the robust risk factor of the perceived score.

\textbf{Theorem} (\texttt{perceived\allowbreak{}Expected\allowbreak{}Utility\allowbreak{}Robust\_\allowbreak{}bounds}). Extension beyond the paper. For every profile, span, parameter functions, players, median and perceived score, the robust perceived expected utility lies in \([-4, 4]\), with no hypotheses.

\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining/Extensions.lean}{Bargaining/Extensions.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Bargaining.Probabilities
public import Bargaining.RiskLearning
public import Bargaining.ExpectedUtility

@[expose] public section

open scoped BigOperators Classical

namespace Bargaining

/-!
#### Extensions beyond the paper: robust guarded variants and stronger results

New declarations added after the Palomar review. Nothing in the earlier modules is changed.
Items X1-X5 of the paraphrase in the file source_paraphrase.md.
-/

/-! ## X1. Robust success probability (guard for a zero denominator) -/

/-- Sum of absolute net supports, the denominator of the refined success probability. -/
noncomputable def absSupportSum {n : ℕ} (p : Profile n) (i j : Fin n) : ℝ :=
  ∑ k : Fin n, |netSupport p i j k|

theorem absSupportSum_nonneg {n : ℕ} (p : Profile n) (i j : Fin n) :
    0 ≤ absSupportSum p i j :=
  Finset.sum_nonneg (fun _ _ => abs_nonneg _)

theorem absSupportSum_symm {n : ℕ} (p : Profile n) (i j : Fin n) :
    absSupportSum p j i = absSupportSum p i j := by
  unfold absSupportSum
  refine Finset.sum_congr rfl fun k _ => ?_
  rw [netSupport_antisymm p j i k, abs_neg]

/--
X1: Robust success probability. Equal to the refined probability when the denominator
is positive; returns 1/2 to each side when the denominator is zero.
-/
noncomputable def probSuccessRobust {n : ℕ} (p : Profile n) (i j : Fin n) : ℝ :=
  if absSupportSum p i j = 0 then 1 / ((2 : ℕ) : ℝ) else probSuccess p i j

/-- X1 (a): the robust probability agrees with the refined probability when the denominator is positive. -/
theorem probSuccessRobust_eq_probSuccess {n : ℕ} (p : Profile n) (i j : Fin n)
    (h : 0 < absSupportSum p i j) :
    probSuccessRobust p i j = probSuccess p i j := by
  unfold probSuccessRobust
  rw [ite_eq_right (ne_of_gt h)]

/-- X1: when the denominator is zero, the robust probability is 1/2. -/
theorem probSuccessRobust_zero_denom {n : ℕ} (p : Profile n) (i j : Fin n)
    (h : absSupportSum p i j = 0) :
    probSuccessRobust p i j = 1 / ((2 : ℕ) : ℝ) := by
  unfold probSuccessRobust
  rw [ite_eq_left h]

/-- X1 (b): the robust probability lies in [0, 1] unconditionally. -/
theorem probSuccessRobust_mem_Icc {n : ℕ} (p : Profile n) (i j : Fin n) :
    0 ≤ probSuccessRobust p i j ∧ probSuccessRobust p i j ≤ 1 := by
  unfold probSuccessRobust
  split_ifs
  · norm_num
  · exact probSuccess_mem_Icc p i j

/-- X1 (b): complementarity holds unconditionally for the robust probability. -/
theorem probSuccessRobust_add_symm {n : ℕ} (p : Profile n) (i j : Fin n) :
    probSuccessRobust p i j + probSuccessRobust p j i = 1 := by
  unfold probSuccessRobust
  rw [absSupportSum_symm p i j]
  split_ifs with h
  · norm_num
  · have hpos : 0 < ∑ k : Fin n, |netSupport p i j k| :=
      lt_of_le_of_ne (absSupportSum_nonneg p i j) (Ne.symm h)
    exact probSuccess_add_symm p i j hpos

/-- X1: zero denominator for distinct players with the same position. -/
theorem absSupportSum_eq_zero_of_pos_eq {n : ℕ} (p : Profile n) (i j : Fin n)
    (h : p.pos i = p.pos j) : absSupportSum p i j = 0 := by
  unfold absSupportSum netSupport
  rw [h]
  simp

/-- X1: zero denominator when all voting weights are zero. -/
theorem absSupportSum_eq_zero_of_weights_zero {n : ℕ} (p : Profile n) (i j : Fin n)
    (h : ∀ k, p.weight k = 0) : absSupportSum p i j = 0 := by
  unfold absSupportSum netSupport
  simp [h]

/-! ## X4. Zero span: robust normalized votes and total support -/

/--
X4: Robust pairwise vote. Uses the unnormalized vote divided by the span when the span is
positive, and the unnormalized vote itself otherwise (fallback: no normalization).
-/
noncomputable def pairwiseVoteRobust {n : ℕ} (p : Profile n) (span : ℝ) (j m : Fin n) : ℝ :=
  if 0 < span then unnormPairwiseVote p (p.pos j) (p.pos m) / span
  else unnormPairwiseVote p (p.pos j) (p.pos m)

/-- X4: Robust total support, the sum of robust pairwise votes. -/
noncomputable def totalSupportRobust {n : ℕ} (p : Profile n) (span : ℝ) (j : Fin n) : ℝ :=
  ∑ m : Fin n, pairwiseVoteRobust p span j m

/-- X4 (a): the robust vote agrees with the normalized vote when the span is positive. -/
theorem pairwiseVoteRobust_eq_pairwiseVote {n : ℕ} (p : Profile n) {span : ℝ}
    (h : 0 < span) (j m : Fin n) :
    pairwiseVoteRobust p span j m = pairwiseVote p span j m := by
  unfold pairwiseVoteRobust pairwiseVote
  rw [ite_eq_left h]

/-- X4: at a nonpositive span the robust vote is the unnormalized vote. -/
theorem pairwiseVoteRobust_of_nonpos {n : ℕ} (p : Profile n) {span : ℝ}
    (h : ¬ 0 < span) (j m : Fin n) :
    pairwiseVoteRobust p span j m = unnormPairwiseVote p (p.pos j) (p.pos m) := by
  unfold pairwiseVoteRobust
  rw [ite_eq_right h]

/-- X4: at span zero the original normalized vote is zero (Lean's totalized division). -/
theorem pairwiseVote_span_zero {n : ℕ} (p : Profile n) (j m : Fin n) :
    pairwiseVote p 0 j m = 0 := by
  unfold pairwiseVote
  rw [div_zero]

/-- X4: at span zero the original total support is zero. -/
theorem totalSupport_span_zero {n : ℕ} (p : Profile n) (j : Fin n) :
    totalSupport p 0 j = 0 := by
  unfold totalSupport
  simp [pairwiseVote_span_zero]

/-- X4 (b): antisymmetry of the robust vote for every span. -/
theorem pairwiseVoteRobust_antisymm {n : ℕ} (p : Profile n) (span : ℝ) (j m : Fin n) :
    pairwiseVoteRobust p span j m = -pairwiseVoteRobust p span m j := by
  unfold pairwiseVoteRobust
  split_ifs
  · rw [unnormPairwiseVote_antisymm, neg_div]
  · exact unnormPairwiseVote_antisymm p _ _

/-- X4 (b): the robust self-vote is zero for every span. -/
theorem pairwiseVoteRobust_self {n : ℕ} (p : Profile n) (span : ℝ) (j : Fin n) :
    pairwiseVoteRobust p span j j = 0 := by
  unfold pairwiseVoteRobust unnormPairwiseVote
  split_ifs <;> simp

theorem totalSupportRobust_eq {n : ℕ} (p : Profile n) (span : ℝ) (j : Fin n) :
    totalSupportRobust p span j =
      if 0 < span then
        ((∑ m : Fin n, weightedL1 p (p.pos m)) - (n : ℝ) * weightedL1 p (p.pos j)) / span
      else
        (∑ m : Fin n, weightedL1 p (p.pos m)) - (n : ℝ) * weightedL1 p (p.pos j) := by
  have hsum : ∑ m : Fin n, unnormPairwiseVote p (p.pos j) (p.pos m) =
      (∑ m : Fin n, weightedL1 p (p.pos m)) - (n : ℝ) * weightedL1 p (p.pos j) := by
    simp_rw [unnormPairwiseVote_eq_sub_weightedL1]
    rw [Finset.sum_sub_distrib, Finset.sum_const, Finset.card_univ, Fintype.card_fin,
      nsmul_eq_mul]
  unfold totalSupportRobust pairwiseVoteRobust
  split_ifs
  · rw [← Finset.sum_div, hsum]
  · exact hsum

/--
X4 (b), stronger: for every span, with n ≥ 1, robust total support orders players exactly
as the reverse of weighted L¹ distance.
-/
theorem totalSupportRobust_le_iff_weightedL1_ge {n : ℕ} (hn : 0 < n) (p : Profile n)
    (span : ℝ) (j₁ j₂ : Fin n) :
    totalSupportRobust p span j₁ ≤ totalSupportRobust p span j₂ ↔
      weightedL1 p (p.pos j₂) ≤ weightedL1 p (p.pos j₁) := by
  rw [totalSupportRobust_eq, totalSupportRobust_eq]
  have hn' : (0 : ℝ) < (n : ℝ) := Nat.cast_pos.mpr hn
  split_ifs with h
  · rw [div_le_div_iff_of_pos_right h]
    constructor <;> intro hh <;> nlinarith
  · constructor <;> intro hh <;> nlinarith

/-- X4 (b), stronger: a player at a weighted median maximizes robust total support for every span. -/
theorem weightedMedian_maximizes_totalSupportRobust {n : ℕ} (hn : 0 < n) (p : Profile n)
    (span : ℝ) {j : Fin n} (hj : IsWeightedMedian p (p.pos j)) (m : Fin n) :
    totalSupportRobust p span m ≤ totalSupportRobust p span j := by
  rw [totalSupportRobust_le_iff_weightedL1_ge hn p span]
  exact weightedMedian_minimizes_L1 p hj (p.pos m)

/-! ## X3. Weighted-majority Black theorem -/

/-- Total weight of voters strictly closer to y than to z. -/
noncomputable def majorityWeight {n : ℕ} (p : Profile n) (y z : ℝ) : ℝ :=
  ∑ k ∈ Finset.univ.filter (fun k => |p.pos k - y| < |p.pos k - z|), p.weight k

/--
X3: Weighted-majority preference: the voters strictly closer to μ outweigh the voters
strictly closer to y.
-/
def WeightedMajorityPref {n : ℕ} (p : Profile n) (μ y : ℝ) : Prop :=
  majorityWeight p y μ ≤ majorityWeight p μ y

/-- X3: Weighted-majority Condorcet winner: weakly preferred by weighted majority to every alternative. -/
def IsWeightedMajorityWinner {n : ℕ} (p : Profile n) (μ : ℝ) : Prop :=
  ∀ y : ℝ, WeightedMajorityPref p μ y

theorem sum_left_add_sum_right {n : ℕ} (p : Profile n) (μ : ℝ) :
    (∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ μ), p.weight k) +
    (∑ k ∈ Finset.univ.filter (fun k => μ < p.pos k), p.weight k) = p.totalWeight := by
  have h := Finset.sum_filter_add_sum_filter_not Finset.univ
    (fun k : Fin n => p.pos k ≤ μ) p.weight
  have hset : Finset.univ.filter (fun k : Fin n => ¬ p.pos k ≤ μ) =
      Finset.univ.filter (fun k : Fin n => μ < p.pos k) := by
    ext k; simp [not_le]
  rw [hset] at h
  exact h

theorem sum_ge_add_sum_lt {n : ℕ} (p : Profile n) (μ : ℝ) :
    (∑ k ∈ Finset.univ.filter (fun k => μ ≤ p.pos k), p.weight k) +
    (∑ k ∈ Finset.univ.filter (fun k => p.pos k < μ), p.weight k) = p.totalWeight := by
  have h := Finset.sum_filter_add_sum_filter_not Finset.univ
    (fun k : Fin n => μ ≤ p.pos k) p.weight
  have hset : Finset.univ.filter (fun k : Fin n => ¬ μ ≤ p.pos k) =
      Finset.univ.filter (fun k : Fin n => p.pos k < μ) := by
    ext k; simp [not_le]
  rw [hset] at h
  exact h

/-- X3: Black's median voter theorem for weighted majority: a weighted median is a weighted-majority Condorcet winner. -/
theorem weightedMedian_isWeightedMajorityWinner {n : ℕ} (p : Profile n) {μ : ℝ}
    (hμ : IsWeightedMedian p μ) : IsWeightedMajorityWinner p μ := by
  intro y
  unfold WeightedMajorityPref
  rcases lt_trichotomy y μ with hlt | rfl | hgt
  · -- y < μ: voters preferring y are strictly left of μ; voters ≤ μ prefer μ
    have h1 : majorityWeight p y μ ≤
        ∑ k ∈ Finset.univ.filter (fun k => p.pos k < μ), p.weight k := by
      unfold majorityWeight
      apply Finset.sum_le_sum_of_subset_of_nonneg
      · intro k hk
        simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk ⊢
        by_contra hcon
        push Not at hcon
        have : |p.pos k - μ| ≤ |p.pos k - y| := by
          rw [abs_of_nonneg (by linarith), abs_of_nonneg (by linarith)]
          linarith
        linarith
      · intro k _ _; exact p.weight_nonneg k
    have h2 : (∑ k ∈ Finset.univ.filter (fun k => μ ≤ p.pos k), p.weight k) ≤
        majorityWeight p μ y := by
      unfold majorityWeight
      apply Finset.sum_le_sum_of_subset_of_nonneg
      · intro k hk
        simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk ⊢
        rw [abs_of_nonneg (by linarith), abs_of_nonneg (by linarith)]
        linarith
      · intro k _ _; exact p.weight_nonneg k
    have hs := sum_ge_add_sum_lt p μ
    have hm := hμ.2
    have hhalf : p.totalWeight / ((2 : ℕ) : ℝ) = p.totalWeight / 2 := by norm_num
    rw [hhalf] at hm
    linarith
  · simp [majorityWeight]
  · -- μ < y
    have h1 : majorityWeight p y μ ≤
        ∑ k ∈ Finset.univ.filter (fun k => μ < p.pos k), p.weight k := by
      unfold majorityWeight
      apply Finset.sum_le_sum_of_subset_of_nonneg
      · intro k hk
        simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk ⊢
        by_contra hcon
        push Not at hcon
        have : |p.pos k - μ| ≤ |p.pos k - y| := by
          rw [abs_of_nonpos (by linarith), abs_of_nonpos (by linarith)]
          linarith
        linarith
      · intro k _ _; exact p.weight_nonneg k
    have h2 : (∑ k ∈ Finset.univ.filter (fun k => p.pos k ≤ μ), p.weight k) ≤
        majorityWeight p μ y := by
      unfold majorityWeight
      apply Finset.sum_le_sum_of_subset_of_nonneg
      · intro k hk
        simp only [Finset.mem_filter, Finset.mem_univ, true_and] at hk ⊢
        rw [abs_of_nonpos (by linarith), abs_of_nonpos (by linarith)]
        linarith
      · intro k _ _; exact p.weight_nonneg k
    have hs := sum_left_add_sum_right p μ
    have hm := hμ.1
    have hhalf : p.totalWeight / ((2 : ℕ) : ℝ) = p.totalWeight / 2 := by norm_num
    rw [hhalf] at hm
    linarith

/-- The two-voter profile of the review example: weight 2 at position 4, weight 1 at position 10. -/
noncomputable def exampleProfile : Profile 2 where
  pos := ![4, 10]
  cap := ![2, 1]
  sal := ![1, 1]
  cap_nonneg := by intro k; fin_cases k <;> norm_num
  sal_nonneg := by intro k; fin_cases k <;> norm_num
  sal_le_one := by intro k; fin_cases k <;> norm_num

/--
X3: The aggregate-distance rule and weighted majority differ. For positions 0 and 10,
weighted majority prefers 0 (weights 2 vs 1), while the aggregate-distance score of 0 over 10 is -6.
-/
theorem aggregateDistance_ne_weightedMajority_example :
    majorityWeight exampleProfile 0 10 = 2 ∧
    majorityWeight exampleProfile 10 0 = 1 ∧
    WeightedMajorityPref exampleProfile 0 10 ∧
    unnormPairwiseVote exampleProfile 0 10 = -6 ∧
    ¬ IsCondorcetWinner exampleProfile 0 := by
  have hw0 : exampleProfile.weight 0 = 2 := by
    show exampleProfile.cap 0 * exampleProfile.sal 0 = 2
    norm_num [exampleProfile]
  have hw1 : exampleProfile.weight 1 = 1 := by
    show exampleProfile.cap 1 * exampleProfile.sal 1 = 1
    norm_num [exampleProfile]
  have hp0 : exampleProfile.pos 0 = 4 := rfl
  have hp1 : exampleProfile.pos 1 = 10 := rfl
  have hm1 : majorityWeight exampleProfile 0 10 = 2 := by
    unfold majorityWeight
    have hf : Finset.univ.filter (fun k : Fin 2 =>
        |exampleProfile.pos k - 0| < |exampleProfile.pos k - 10|) = {0} := by
      ext k; fin_cases k <;> simp [hp0, hp1] <;> norm_num
    rw [hf, Finset.sum_singleton, hw0]
  have hm2 : majorityWeight exampleProfile 10 0 = 1 := by
    unfold majorityWeight
    have hf : Finset.univ.filter (fun k : Fin 2 =>
        |exampleProfile.pos k - 10| < |exampleProfile.pos k - 0|) = {1} := by
      ext k; fin_cases k <;> simp [hp0, hp1] <;> norm_num
    rw [hf, Finset.sum_singleton, hw1]
  have hv : unnormPairwiseVote exampleProfile 0 10 = -6 := by
    unfold unnormPairwiseVote
    rw [Fin.sum_univ_two, hw0, hw1, hp0, hp1]
    norm_num
  refine ⟨hm1, hm2, ?_, hv, ?_⟩
  · unfold WeightedMajorityPref; rw [hm1, hm2]; norm_num
  · intro h
    have := h 10
    rw [hv] at this
    norm_num at this

/-! ## X2. Finite-round escape of the repeated-outcome trajectory, and a clamped update -/

theorem learnAfter_succ (o : OfferOutcome) (k : ℕ) :
    learnAfter o (k + 1) = learnAfter o k + learnDelta o := by
  unfold learnAfter; push_cast; ring

/-- X2: the trajectory agrees with the existing iterated update. -/
theorem riskTrajectory_eq_iterateRisk (r β Si : ℝ) (o : OfferOutcome) (k : ℕ) :
    riskTrajectory r β Si o k = (iterateRisk r β Si o k).1 := by
  have hL : ∀ k, (iterateRisk r β Si o k).2 = learnAfter o k := by
    intro k
    induction k with
    | zero => simp [iterateRisk, learnAfter]
    | succ k ih =>
      simp only [iterateRisk, updateLearn]
      rw [ih, learnAfter_succ]
  induction k with
  | zero => simp [riskTrajectory, iterateRisk]
  | succ k ih =>
    simp only [riskTrajectory, iterateRisk]
    rw [ih, hL k]
    congr 1
    simp [learnAfter, updateLearn]
    ring

/-- X2: closed form of the trajectory: r_k = r + β S_i Δ k (k + 1) / 2. -/
theorem riskTrajectory_closed_form (r β Si : ℝ) (o : OfferOutcome) (k : ℕ) :
    riskTrajectory r β Si o k =
      r + β * Si * (learnDelta o : ℝ) * ((k : ℝ) * ((k : ℝ) + 1) / ((2 : ℕ) : ℝ)) := by
  induction k with
  | zero => simp [riskTrajectory]
  | succ k ih =>
    simp only [riskTrajectory, ih, updateRisk, learnAfter]
    push_cast
    ring

/-- X2: repeated losses (Δ = -3) drive the trajectory below every bound, including -1. -/
theorem riskTrajectory_loss_lt {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si)
    (o : OfferOutcome) (ho : learnDelta o = -3) (B : ℝ) :
    ∃ k : ℕ, riskTrajectory r β Si o k < B := by
  obtain ⟨k, hk⟩ := exists_nat_gt (max 1 ((r - B) / (β * Si)))
  refine ⟨k, ?_⟩
  rw [riskTrajectory_closed_form, ho]
  have hc : 0 < β * Si := mul_pos hβ hS
  have hk1 : (1 : ℝ) < k := lt_of_le_of_lt (le_max_left _ _) hk
  have hk2 : (r - B) / (β * Si) < k := lt_of_le_of_lt (le_max_right _ _) hk
  have hk3 : r - B < k * (β * Si) := (div_lt_iff₀ hc).mp hk2
  have hk0 : (0 : ℝ) ≤ k := Nat.cast_nonneg k
  push_cast
  nlinarith [mul_pos hc (by linarith : (0 : ℝ) < k)]

/-- X2: repeated wins (Δ = +3) drive the trajectory above every bound, including 1 and 2. -/
theorem riskTrajectory_win_gt {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si)
    (o : OfferOutcome) (ho : learnDelta o = 3) (B : ℝ) :
    ∃ k : ℕ, B < riskTrajectory r β Si o k := by
  obtain ⟨k, hk⟩ := exists_nat_gt (max 1 ((B - r) / (β * Si)))
  refine ⟨k, ?_⟩
  rw [riskTrajectory_closed_form, ho]
  have hc : 0 < β * Si := mul_pos hβ hS
  have hk1 : (1 : ℝ) < k := lt_of_le_of_lt (le_max_left _ _) hk
  have hk2 : (B - r) / (β * Si) < k := lt_of_le_of_lt (le_max_right _ _) hk
  have hk3 : B - r < k * (β * Si) := (div_lt_iff₀ hc).mp hk2
  have hk0 : (0 : ℝ) ≤ k := Nat.cast_nonneg k
  push_cast
  nlinarith [mul_pos hc (by linarith : (0 : ℝ) < k)]

/-- X2: repeated losses leave [-1, 1] (and [1/2, 2]) after finitely many rounds. -/
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--800)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
theorem riskTrajectory_loss_escapes {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si)
    (o : OfferOutcome) (ho : learnDelta o = -3) :
    ∃ k : ℕ, riskTrajectory r β Si o k < -1 ∧ riskTrajectory r β Si o k < 1 / 2 := by
  obtain ⟨k, hk⟩ := riskTrajectory_loss_lt (r := r) hβ hS o ho (-1)
  exact ⟨k, hk, by linarith⟩

/-- X2: repeated wins leave [-1, 1] (and [1/2, 2]) after finitely many rounds. -/
theorem riskTrajectory_win_escapes {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si)
    (o : OfferOutcome) (ho : learnDelta o = 3) :
    ∃ k : ℕ, 1 < riskTrajectory r β Si o k ∧ 2 < riskTrajectory r β Si o k := by
  obtain ⟨k, hk⟩ := riskTrajectory_win_gt (r := r) hβ hS o ho 2
  exact ⟨k, by linarith, hk⟩

/-- X2: explicit round bound for repeated losses from a start in [-1, 1]. -/
noncomputable def lossRoundBound (β Si : ℝ) : ℕ :=
  ⌈((2 : ℕ) : ℝ) / (β * Si)⌉₊ + 1

/-- X2: explicit round bound for repeated wins from a start in [-1, 1]. -/
noncomputable def winRoundBound (β Si : ℝ) : ℕ :=
  ⌈1 / (β * Si)⌉₊ + 1

theorem lossRoundBound_ge {β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si) :
    ((2 : ℕ) : ℝ) / (β * Si) ≤ (lossRoundBound β Si : ℝ) := by
  unfold lossRoundBound
  push_cast
  have := Nat.le_ceil (((2 : ℕ) : ℝ) / (β * Si))
  linarith

theorem winRoundBound_ge {β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si) :
    1 / (β * Si) ≤ (winRoundBound β Si : ℝ) := by
  unfold winRoundBound
  push_cast
  have := Nat.le_ceil (1 / (β * Si))
  linarith

/-- X2: explicit bound: from any start r ≤ 1, repeated losses are below -1 at the round lossRoundBound. -/
theorem riskTrajectory_loss_below_bound {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si)
    (hr : r ≤ 1) (o : OfferOutcome) (ho : learnDelta o = -3) :
    riskTrajectory r β Si o (lossRoundBound β Si) < -1 := by
  rw [riskTrajectory_closed_form, ho]
  have hc : 0 < β * Si := mul_pos hβ hS
  set K : ℝ := (lossRoundBound β Si : ℝ) with hK
  have hKb := lossRoundBound_ge hβ hS
  have hK1 : (1 : ℝ) ≤ K := by
    rw [hK]; unfold lossRoundBound; push_cast
    have : (0 : ℝ) ≤ (⌈((2 : ℕ) : ℝ) / (β * Si)⌉₊ : ℝ) := Nat.cast_nonneg _
    linarith
  have h2 : ((2 : ℕ) : ℝ) ≤ K * (β * Si) := (div_le_iff₀ hc).mp hKb
  have hKK : K ≤ K * K := by nlinarith
  push_cast at h2 ⊢
  nlinarith

/-- X2: explicit bound: from any start r ≥ -1, repeated wins are above 1 at the round winRoundBound. -/
theorem riskTrajectory_win_above_bound {r β Si : ℝ} (hβ : 0 < β) (hS : 0 < Si)
    (hr : -1 ≤ r) (o : OfferOutcome) (ho : learnDelta o = 3) :
    1 < riskTrajectory r β Si o (winRoundBound β Si) := by
  rw [riskTrajectory_closed_form, ho]
  have hc : 0 < β * Si := mul_pos hβ hS
  set K : ℝ := (winRoundBound β Si : ℝ) with hK
  have hKb := winRoundBound_ge hβ hS
  have hK1 : (1 : ℝ) ≤ K := by
    rw [hK]; unfold winRoundBound; push_cast
    have : (0 : ℝ) ≤ (⌈1 / (β * Si)⌉₊ : ℝ) := Nat.cast_nonneg _
    linarith
  have h2 : 1 ≤ K * (β * Si) := (div_le_iff₀ hc).mp hKb
  have hKK : K ≤ K * K := by nlinarith
  push_cast at h2 ⊢
  nlinarith

/-- X2 (b): the clamped update always lands in [1/2, 2]. -/
theorem updateRiskClamped_mem_Icc (r β Si : ℝ) (L : ℤ) :
    1 / ((2 : ℕ) : ℝ) ≤ updateRiskClamped r β Si L ∧
      updateRiskClamped r β Si L ≤ ((2 : ℕ) : ℝ) := by
  unfold updateRiskClamped
  refine ⟨le_max_left _ _, max_le (by norm_num) (min_le_left _ _)⟩

/-- X2 (a): the clamped update agrees with Eq. 7 when the Eq. 7 result is in [1/2, 2]. -/
theorem updateRiskClamped_eq_updateRisk {r β Si : ℝ} {L : ℤ}
    (h1 : 1 / ((2 : ℕ) : ℝ) ≤ updateRisk r β Si L)
    (h2 : updateRisk r β Si L ≤ ((2 : ℕ) : ℝ)) :
    updateRiskClamped r β Si L = updateRisk r β Si L := by
  unfold updateRiskClamped
  rw [min_eq_right h2, max_eq_right h1]

/-- X2 (b): the clamped trajectory stays in [1/2, 2] after every round k ≥ 1, for every β, S_i, r and outcome. -/
theorem riskTrajectoryClamped_mem_Icc (r β Si : ℝ) (o : OfferOutcome) (k : ℕ) :
    1 / ((2 : ℕ) : ℝ) ≤ riskTrajectoryClamped r β Si o (k + 1) ∧
      riskTrajectoryClamped r β Si o (k + 1) ≤ ((2 : ℕ) : ℝ) :=
  updateRiskClamped_mem_Icc _ _ _ _

/-! ## Robust risk score and risk factor -/

/-- Clamp a real number to [-1, 1]. -/
noncomputable def clampUnit (x : ℝ) : ℝ := max (-1) (min 1 x)

theorem clampUnit_mem (x : ℝ) : -1 ≤ clampUnit x ∧ clampUnit x ≤ 1 :=
  ⟨le_max_left _ _, max_le (by norm_num) (min_le_left _ _)⟩

theorem clampUnit_eq_self {x : ℝ} (h1 : -1 ≤ x) (h2 : x ≤ 1) : clampUnit x = x := by
  unfold clampUnit; rw [min_eq_right h2, max_eq_right h1]

/--
Robust risk score: 0 (risk neutral) when S_max ≤ S_min, otherwise the Eq. 5 score clamped to [-1, 1].
-/
noncomputable def riskScoreRobust (Sact Smax Smin : ℝ) : ℝ :=
  if Smax ≤ Smin then 0 else clampUnit (riskScore Sact Smax Smin)

/-- Robust risk factor: Eq. 6 applied to the argument clamped to [-1, 1]. -/
noncomputable def riskFactorRobust (R : ℝ) : ℝ :=
  riskFactor (clampUnit R)

/-- (a): the robust risk score agrees with Eq. 5 when S_min ≤ S_act ≤ S_max and S_min < S_max. -/
theorem riskScoreRobust_eq_riskScore {Sact Smax Smin : ℝ}
    (hmin : Smin ≤ Sact) (hmax : Sact ≤ Smax) (hlt : Smin < Smax) :
    riskScoreRobust Sact Smax Smin = riskScore Sact Smax Smin := by
  unfold riskScoreRobust
  rw [ite_eq_right (not_le.mpr hlt)]
  have h := riskScore_mem_Icc hmin hmax hlt
  exact clampUnit_eq_self h.1 h.2

/-- (b): the robust risk score lies in [-1, 1] unconditionally. -/
theorem riskScoreRobust_mem_Icc (Sact Smax Smin : ℝ) :
    -1 ≤ riskScoreRobust Sact Smax Smin ∧ riskScoreRobust Sact Smax Smin ≤ 1 := by
  unfold riskScoreRobust
  split_ifs
  · norm_num
  · exact clampUnit_mem _

/-- (a): the robust risk factor agrees with Eq. 6 when R ∈ [-1, 1]. -/
theorem riskFactorRobust_eq_riskFactor {R : ℝ} (h1 : -1 ≤ R) (h2 : R ≤ 1) :
    riskFactorRobust R = riskFactor R := by
  unfold riskFactorRobust
  rw [clampUnit_eq_self h1 h2]

/-- (b): the robust risk factor lies in [1/2, 2] unconditionally. -/
theorem riskFactorRobust_mem_Icc (R : ℝ) :
    1 / ((2 : ℕ) : ℝ) ≤ riskFactorRobust R ∧ riskFactorRobust R ≤ ((2 : ℕ) : ℝ) := by
  have h := clampUnit_mem R
  have := riskFactor_mem_Icc h.1 h.2
  unfold riskFactorRobust
  constructor
  · have h2 := this.1
    push_cast at h2 ⊢
    linarith
  · have h2 := this.2
    push_cast at h2 ⊢
    linarith

/-! ## Robust status-quo probability -/

/-- Clamp a real number to [0, 1]. -/
noncomputable def clampProb (x : ℝ) : ℝ := max 0 (min 1 x)

theorem clampProb_mem (x : ℝ) : 0 ≤ clampProb x ∧ clampProb x ≤ 1 :=
  ⟨le_max_left _ _, max_le (by norm_num) (min_le_left _ _)⟩

theorem clampProb_eq_self {x : ℝ} (h1 : 0 ≤ x) (h2 : x ≤ 1) : clampProb x = x := by
  unfold clampProb; rw [min_eq_right h2, max_eq_right h1]

/-- Robust status-quo probability: the refined product with every S_k and P_k clamped to [0, 1]. -/
noncomputable def probStatusQuoRobust {n : ℕ} (S P : Fin n → ℝ) (i j : Fin n) : ℝ :=
  ∏ k ∈ Finset.univ.filter (fun k => k ≠ i ∧ k ≠ j),
    (clampProb (S k) * clampProb (P k) + (1 - clampProb (S k)))

/-- (a): the robust status-quo probability agrees with the refined one when all S_k, P_k ∈ [0, 1]. -/
theorem probStatusQuoRobust_eq_probStatusQuo {n : ℕ} (S P : Fin n → ℝ) (i j : Fin n)
    (hS : ∀ k, k ≠ i → k ≠ j → 0 ≤ S k ∧ S k ≤ 1)
    (hP : ∀ k, k ≠ i → k ≠ j → 0 ≤ P k ∧ P k ≤ 1) :
    probStatusQuoRobust S P i j = probStatusQuo S P i j := by
  unfold probStatusQuoRobust probStatusQuo
  refine Finset.prod_congr rfl fun k hk => ?_
  obtain ⟨_, hi, hj⟩ := Finset.mem_filter.mp hk
  rw [clampProb_eq_self (hS k hi hj).1 (hS k hi hj).2,
    clampProb_eq_self (hP k hi hj).1 (hP k hi hj).2]

/-- (b): the robust status-quo probability lies in [0, 1] unconditionally. -/
theorem probStatusQuoRobust_mem_Icc {n : ℕ} (S P : Fin n → ℝ) (i j : Fin n) :
    0 ≤ probStatusQuoRobust S P i j ∧ probStatusQuoRobust S P i j ≤ 1 := by
  unfold probStatusQuoRobust
  exact probStatusQuo_mem_Icc (fun k => clampProb (S k)) (fun k => clampProb (P k)) i j
    (fun k _ _ => clampProb_mem (S k)) (fun k _ _ => clampProb_mem (P k))

/-! ## Robust component utilities and normalized distance -/

/-- Robust normalized distance |x_i - x_j| / span: 0 when the span is not positive, clamped to [0, 1]. -/
noncomputable def normDistRobust (xi xj span : ℝ) : ℝ :=
  if 0 < span then clampProb (|xi - xj| / span) else 0

theorem normDistRobust_mem (xi xj span : ℝ) :
    0 ≤ normDistRobust xi xj span ∧ normDistRobust xi xj span ≤ 1 := by
  unfold normDistRobust
  split_ifs
  · exact clampProb_mem _
  · norm_num

/-- (a): the robust normalized distance equals |x_i - x_j| / span when the span is positive and the positions lie within it. -/
theorem normDistRobust_eq {xi xj span : ℝ} (h : 0 < span) (hd : |xi - xj| ≤ span) :
    normDistRobust xi xj span = |xi - xj| / span := by
  unfold normDistRobust
  rw [ite_eq_left h]
  exact clampProb_eq_self (div_nonneg (abs_nonneg _) h.le) ((div_le_one h).mpr hd)

/-- Robust utility map: base clamped to [0, 1] and exponent clamped to [1/2, 2]. -/
noncomputable def utilBaseRobust (b r : ℝ) : ℝ :=
  utilBase (clampProb b) (max (1 / ((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) r))

theorem clampExp_pos (r : ℝ) :
    0 < max (1 / ((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) r) :=
  lt_of_lt_of_le (by norm_num) (le_max_left _ _)

theorem clampExp_eq_self {r : ℝ} (h1 : 1 / ((2 : ℕ) : ℝ) ≤ r) (h2 : r ≤ ((2 : ℕ) : ℝ)) :
    max (1 / ((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) r) = r := by
  rw [min_eq_right h2, max_eq_right h1]

/-- (b): the robust utility map lies in [-2, 2] unconditionally. -/
theorem utilBaseRobust_bounds (b r : ℝ) :
    -((2 : ℕ) : ℝ) ≤ utilBaseRobust b r ∧ utilBaseRobust b r ≤ ((2 : ℕ) : ℝ) := by
  have hb := clampProb_mem b
  have h := utilBase_bounds hb.1 hb.2 (clampExp_pos r)
  exact h

/-- (a): the robust utility map agrees with u(b, r) when b ∈ [0, 1] and r ∈ [1/2, 2]. -/
theorem utilBaseRobust_eq_utilBase {b r : ℝ} (hb0 : 0 ≤ b) (hb1 : b ≤ 1)
    (hr1 : 1 / ((2 : ℕ) : ℝ) ≤ r) (hr2 : r ≤ ((2 : ℕ) : ℝ)) :
    utilBaseRobust b r = utilBase b r := by
  unfold utilBaseRobust
  rw [clampProb_eq_self hb0 hb1, clampExp_eq_self hr1 hr2]

noncomputable def utilSuccessRobust (d r : ℝ) : ℝ :=
  utilBaseRobust (1 / ((2 : ℕ) : ℝ) - 1 / ((2 : ℕ) : ℝ) * d) r

noncomputable def utilFailRobust (d r : ℝ) : ℝ :=
  utilBaseRobust (1 / ((2 : ℕ) : ℝ) + 1 / ((2 : ℕ) : ℝ) * d) r

noncomputable def utilStatusQuoRobust (r : ℝ) : ℝ :=
  utilBaseRobust (1 / ((2 : ℕ) : ℝ)) r

/-- Robust improvement base: 1/2 when the span is not positive, otherwise clamped to [0, 1/2]. -/
noncomputable def betterBaseRobust (xi xj μ span : ℝ) : ℝ :=
  if 0 < span then
    max 0 (min (1 / ((2 : ℕ) : ℝ)) (betterBase xi xj μ span))
  else 1 / ((2 : ℕ) : ℝ)

/-- Robust worsening base: 1/2 when the span is not positive, otherwise clamped to [1/2, 1]. -/
noncomputable def worseBaseRobust (xi xj μ span : ℝ) : ℝ :=
  if 0 < span then
    max (1 / ((2 : ℕ) : ℝ)) (min 1 (worseBase xi xj μ span))
  else 1 / ((2 : ℕ) : ℝ)

noncomputable def utilBetterRobust (xi xj μ span r : ℝ) : ℝ :=
  utilBaseRobust (betterBaseRobust xi xj μ span) r

noncomputable def utilWorseRobust (xi xj μ span r : ℝ) : ℝ :=
  utilBaseRobust (worseBaseRobust xi xj μ span) r

theorem betterBaseRobust_mem (xi xj μ span : ℝ) :
    0 ≤ betterBaseRobust xi xj μ span ∧ betterBaseRobust xi xj μ span ≤ 1 := by
  unfold betterBaseRobust
  split_ifs
  · refine ⟨le_max_left _ _, max_le (by norm_num) ?_⟩
    exact le_trans (min_le_left _ _) (by norm_num)
  · norm_num

theorem worseBaseRobust_mem (xi xj μ span : ℝ) :
    0 ≤ worseBaseRobust xi xj μ span ∧ worseBaseRobust xi xj μ span ≤ 1 := by
  unfold worseBaseRobust
  split_ifs
  · refine ⟨le_trans (by norm_num) (le_max_left _ _), max_le (by norm_num) (min_le_left _ _)⟩
  · norm_num

/-- (a): the robust improvement base agrees with the refined base under the hypotheses of T11. -/
theorem betterBaseRobust_eq_betterBase {xmin xmax xi xj μ : ℝ} (hspan : 0 < xmax - xmin)
    (hi : xmin ≤ xi ∧ xi ≤ xmax) (hj : xmin ≤ xj ∧ xj ≤ xmax) (hμ : xmin ≤ μ ∧ μ ≤ xmax) :
    betterBaseRobust xi xj μ (xmax - xmin) = betterBase xi xj μ (xmax - xmin) := by
  have hb := betterBase_mem_Icc hspan hi hj hμ
  unfold betterBaseRobust
  rw [ite_eq_left hspan]
  have h2 := hb.2
  have h1 := hb.1
  push_cast at h2 h1 ⊢
  rw [min_eq_right h2, max_eq_right h1]

/-- (a): the robust worsening base agrees with the refined base under the hypotheses of T11. -/
theorem worseBaseRobust_eq_worseBase {xmin xmax xi xj μ : ℝ} (hspan : 0 < xmax - xmin)
    (hi : xmin ≤ xi ∧ xi ≤ xmax) (hj : xmin ≤ xj ∧ xj ≤ xmax) (hμ : xmin ≤ μ ∧ μ ≤ xmax) :
    worseBaseRobust xi xj μ (xmax - xmin) = worseBase xi xj μ (xmax - xmin) := by
  have hb := worseBase_mem_Icc hspan hi hj hμ
  unfold worseBaseRobust
  rw [ite_eq_left hspan]
  have h2 := hb.2
  have h1 := hb.1
  push_cast at h1 h2 ⊢
  rw [min_eq_right h2, max_eq_right h1]

/-- (a): robust success utility agrees with U_si when d ∈ [0, 1] and r ∈ [1/2, 2]. -/
theorem utilSuccessRobust_eq {d r : ℝ} (hd0 : 0 ≤ d) (hd1 : d ≤ 1)
    (hr1 : 1 / ((2 : ℕ) : ℝ) ≤ r) (hr2 : r ≤ ((2 : ℕ) : ℝ)) :
    utilSuccessRobust d r = utilSuccess d r := by
  unfold utilSuccessRobust utilSuccess
  apply utilBaseRobust_eq_utilBase _ _ hr1 hr2 <;> linarith

/-- (a): robust failure utility agrees with U_fi when d ∈ [0, 1] and r ∈ [1/2, 2]. -/
theorem utilFailRobust_eq {d r : ℝ} (hd0 : 0 ≤ d) (hd1 : d ≤ 1)
    (hr1 : 1 / ((2 : ℕ) : ℝ) ≤ r) (hr2 : r ≤ ((2 : ℕ) : ℝ)) :
    utilFailRobust d r = utilFail d r := by
  unfold utilFailRobust utilFail
  apply utilBaseRobust_eq_utilBase _ _ hr1 hr2 <;> linarith

/-- (a): robust status-quo utility agrees with U_sq when r ∈ [1/2, 2]. -/
theorem utilStatusQuoRobust_eq {r : ℝ}
    (hr1 : 1 / ((2 : ℕ) : ℝ) ≤ r) (hr2 : r ≤ ((2 : ℕ) : ℝ)) :
    utilStatusQuoRobust r = utilStatusQuo r :=
  utilBaseRobust_eq_utilBase (by norm_num) (by norm_num) hr1 hr2

/-- (b): all robust component utilities lie in [-2, 2] unconditionally. -/
theorem robust_utilities_bounds (d r xi xj μ span : ℝ) :
    (-((2 : ℕ) : ℝ) ≤ utilSuccessRobust d r ∧ utilSuccessRobust d r ≤ ((2 : ℕ) : ℝ)) ∧
    (-((2 : ℕ) : ℝ) ≤ utilFailRobust d r ∧ utilFailRobust d r ≤ ((2 : ℕ) : ℝ)) ∧
    (-((2 : ℕ) : ℝ) ≤ utilStatusQuoRobust r ∧ utilStatusQuoRobust r ≤ ((2 : ℕ) : ℝ)) ∧
    (-((2 : ℕ) : ℝ) ≤ utilBetterRobust xi xj μ span r ∧
      utilBetterRobust xi xj μ span r ≤ ((2 : ℕ) : ℝ)) ∧
    (-((2 : ℕ) : ℝ) ≤ utilWorseRobust xi xj μ span r ∧
      utilWorseRobust xi xj μ span r ≤ ((2 : ℕ) : ℝ)) :=
  ⟨utilBaseRobust_bounds _ _, utilBaseRobust_bounds _ _, utilBaseRobust_bounds _ _,
    utilBaseRobust_bounds _ _, utilBaseRobust_bounds _ _⟩

/-! ## X5. Expected utility with the perceived exponent r_ji (Eq. 3) -/

/--
X5: Perceived expected utility (Eq. 3): the expected-utility formula with every component
utility evaluated at the perceived exponent r_ji.
-/
noncomputable def perceivedExpectedUtility
    (Sj P Q T d rji xi xj μ span : ℝ) : ℝ :=
  expectedUtility Sj P Q T (utilSuccess d rji) (utilFail d rji) (utilStatusQuo rji)
    (utilBetter xi xj μ span rji) (utilWorse xi xj μ span rji)

/-- X5: the perceived expected utility is the generic formula at the perceived components. -/
theorem perceivedExpectedUtility_eq (Sj P Q T d rji xi xj μ span : ℝ) :
    perceivedExpectedUtility Sj P Q T d rji xi xj μ span =
      expectedUtility Sj P Q T (utilSuccess d rji) (utilFail d rji) (utilStatusQuo rji)
        (utilBetter xi xj μ span rji) (utilWorse xi xj μ span rji) := rfl

/-- X5: at risk neutrality r_ji = 1, the perceived expected utility is 2 d (2 S_j P + 1 - 2 S_j) - (1 - Q) (T U_bi + (1 - T) U_wi), with U_bi, U_wi at exponent 1. -/
theorem perceivedExpectedUtility_risk_neutral (Sj P Q T d xi xj μ span : ℝ) :
    perceivedExpectedUtility Sj P Q T d 1 xi xj μ span =
      2 * d * (((2 : ℕ) : ℝ) * Sj * P + 1 - ((2 : ℕ) : ℝ) * Sj) -
        (1 - Q) * (T * utilBetter xi xj μ span 1 + (1 - T) * utilWorse xi xj μ span 1) := by
  unfold perceivedExpectedUtility expectedUtility
  rw [utilSuccess_one, utilFail_one, utilStatusQuo_one]
  push_cast
  ring

/-- X5: a self-challenge (d = 0) under status quo (Q = 1) has zero perceived expected utility. -/
theorem perceivedExpectedUtility_self_statusQuo (Sj P T rji xi xj μ span : ℝ) :
    perceivedExpectedUtility Sj P 1 T 0 rji xi xj μ span = 0 :=
  expectedUtility_self_statusQuo Sj P T rji _ _

/-- X5: the perceived expected utility is non-decreasing in P when S_j ≥ 0 and d ∈ [0, 1], r_ji > 0. -/
theorem perceivedExpectedUtility_mono_P {Sj P₁ P₂ Q T d rji xi xj μ span : ℝ}
    (hS : 0 ≤ Sj) (hd0 : 0 ≤ d) (hd1 : d ≤ 1) (hr : 0 < rji) (hP : P₁ ≤ P₂) :
    perceivedExpectedUtility Sj P₁ Q T d rji xi xj μ span ≤
      perceivedExpectedUtility Sj P₂ Q T d rji xi xj μ span := by
  unfold perceivedExpectedUtility
  exact expectedUtility_mono_P hS (le_trans (util_ordering hd0 hd1 hr).2.1
    (util_ordering hd0 hd1 hr).2.2.1) hP

/-! ## Robust pipeline -/

/-- Clamp salience to [0, 1]. -/
noncomputable def clampSalience (s : ℝ) : ℝ := clampProb s

/-- Clamp a probability to [0, 1]. -/
noncomputable def clampProbability (x : ℝ) : ℝ := clampProb x

/-- Clamp the positive-change indicator to [0, 1]. -/
noncomputable def probPositiveChangeRobust (xi xj μ : ℝ) : ℝ :=
  clampProb (probPositiveChange xi xj μ)

theorem probPositiveChangeRobust_eq (xi xj μ : ℝ) :
    probPositiveChangeRobust xi xj μ = probPositiveChange xi xj μ := by
  unfold probPositiveChangeRobust probPositiveChange
  split_ifs <;> simp [clampProb]

/--
Robust expected utility: the generic formula with salience, probabilities, and component
utilities clamped to their ranges.
-/
noncomputable def expectedUtilityRobust (Sj P Q T Usi Ufi Usq Ubi Uwi : ℝ) : ℝ :=
  expectedUtility (clampSalience Sj) (clampProbability P) (clampProbability Q)
    (clampProbability T) (max (-((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) Usi))
    (max (-((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) Ufi))
    (max (-((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) Usq))
    (max (-((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) Ubi))
    (max (-((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) Uwi))

/-- The full robust pipeline value for a challenge of j by i. -/
noncomputable def robustPipelineEU {n : ℕ} (p : Profile n) (span : ℝ)
    (S Pext : Fin n → ℝ) (i j : Fin n) (μ r : ℝ) : ℝ :=
  let d := normDistRobust (p.pos i) (p.pos j) span
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 801--969)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
  expectedUtility (clampSalience (p.sal j)) (probSuccessRobust p i j)
    (probStatusQuoRobust S Pext i j) (probPositiveChange (p.pos i) (p.pos j) μ)
    (utilSuccessRobust d r) (utilFailRobust d r) (utilStatusQuoRobust r)
    (utilBetterRobust (p.pos i) (p.pos j) μ span r)
    (utilWorseRobust (p.pos i) (p.pos j) μ span r)

theorem clampRange_mem (x : ℝ) :
    -((2 : ℕ) : ℝ) ≤ max (-((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) x) ∧
      max (-((2 : ℕ) : ℝ)) (min ((2 : ℕ) : ℝ) x) ≤ ((2 : ℕ) : ℝ) :=
  ⟨le_max_left _ _, max_le (by norm_num) (min_le_left _ _)⟩

/-- (c): the expected-utility formula maps inputs in range to [-4, 4]. -/
theorem convex_bounds {a b w : ℝ} (hw0 : 0 ≤ w) (hw1 : w ≤ 1)
    (ha1 : -((2 : ℕ) : ℝ) ≤ a) (ha2 : a ≤ ((2 : ℕ) : ℝ))
    (hb1 : -((2 : ℕ) : ℝ) ≤ b) (hb2 : b ≤ ((2 : ℕ) : ℝ)) :
    -((2 : ℕ) : ℝ) ≤ w * a + (1 - w) * b ∧ w * a + (1 - w) * b ≤ ((2 : ℕ) : ℝ) := by
  push_cast at ha1 ha2 hb1 hb2 ⊢
  constructor
  · nlinarith [mul_nonneg hw0 (by linarith : (0 : ℝ) ≤ a + 2),
      mul_nonneg (by linarith : (0 : ℝ) ≤ 1 - w) (by linarith : (0 : ℝ) ≤ b + 2)]
  · nlinarith [mul_nonneg hw0 (by linarith : (0 : ℝ) ≤ 2 - a),
      mul_nonneg (by linarith : (0 : ℝ) ≤ 1 - w) (by linarith : (0 : ℝ) ≤ 2 - b)]

/-- (c): the expected-utility formula maps inputs in range to [-4, 4]. -/
theorem expectedUtility_bounds {Sj P Q T Usi Ufi Usq Ubi Uwi : ℝ}
    (hS0 : 0 ≤ Sj) (hS1 : Sj ≤ 1) (hP0 : 0 ≤ P) (hP1 : P ≤ 1)
    (hQ0 : 0 ≤ Q) (hQ1 : Q ≤ 1) (hT0 : 0 ≤ T) (hT1 : T ≤ 1)
    (hsi : -((2 : ℕ) : ℝ) ≤ Usi ∧ Usi ≤ ((2 : ℕ) : ℝ))
    (hfi : -((2 : ℕ) : ℝ) ≤ Ufi ∧ Ufi ≤ ((2 : ℕ) : ℝ))
    (hsq : -((2 : ℕ) : ℝ) ≤ Usq ∧ Usq ≤ ((2 : ℕ) : ℝ))
    (hbi : -((2 : ℕ) : ℝ) ≤ Ubi ∧ Ubi ≤ ((2 : ℕ) : ℝ))
    (hwi : -((2 : ℕ) : ℝ) ≤ Uwi ∧ Uwi ≤ ((2 : ℕ) : ℝ)) :
    -((4 : ℕ) : ℝ) ≤ expectedUtility Sj P Q T Usi Ufi Usq Ubi Uwi ∧
      expectedUtility Sj P Q T Usi Ufi Usq Ubi Uwi ≤ ((4 : ℕ) : ℝ) := by
  have hA := convex_bounds hP0 hP1 hsi.1 hsi.2 hfi.1 hfi.2
  have hB := convex_bounds hS0 hS1 hA.1 hA.2 hsi.1 hsi.2
  have hC := convex_bounds hT0 hT1 hbi.1 hbi.2 hwi.1 hwi.2
  have hD := convex_bounds hQ0 hQ1 hsq.1 hsq.2 hC.1 hC.2
  have key : expectedUtility Sj P Q T Usi Ufi Usq Ubi Uwi =
      (Sj * (P * Usi + (1 - P) * Ufi) + (1 - Sj) * Usi) -
      (Q * Usq + (1 - Q) * (T * Ubi + (1 - T) * Uwi)) := by
    unfold expectedUtility; ring
  rw [key]
  push_cast at hB hD ⊢
  constructor <;> linarith [hB.1, hB.2, hD.1, hD.2]

/-- (b): the robust expected utility lies in [-4, 4] unconditionally. -/
theorem expectedUtilityRobust_bounds (Sj P Q T Usi Ufi Usq Ubi Uwi : ℝ) :
    -((4 : ℕ) : ℝ) ≤ expectedUtilityRobust Sj P Q T Usi Ufi Usq Ubi Uwi ∧
      expectedUtilityRobust Sj P Q T Usi Ufi Usq Ubi Uwi ≤ ((4 : ℕ) : ℝ) := by
  unfold expectedUtilityRobust clampSalience clampProbability
  exact expectedUtility_bounds (clampProb_mem Sj).1 (clampProb_mem Sj).2
    (clampProb_mem P).1 (clampProb_mem P).2 (clampProb_mem Q).1 (clampProb_mem Q).2
    (clampProb_mem T).1 (clampProb_mem T).2 (clampRange_mem Usi) (clampRange_mem Ufi)
    (clampRange_mem Usq) (clampRange_mem Ubi) (clampRange_mem Uwi)

/-- (c): the full robust pipeline lands in [-4, 4] with no hypotheses. -/
theorem robustPipelineEU_bounds {n : ℕ} (p : Profile n) (span : ℝ)
    (S Pext : Fin n → ℝ) (i j : Fin n) (μ r : ℝ) :
    -((4 : ℕ) : ℝ) ≤ robustPipelineEU p span S Pext i j μ r ∧
      robustPipelineEU p span S Pext i j μ r ≤ ((4 : ℕ) : ℝ) := by
  unfold robustPipelineEU
  simp only
  have hsj := clampProb_mem (p.sal j)
  have hP := probSuccessRobust_mem_Icc p i j
  have hQ := probStatusQuoRobust_mem_Icc S Pext i j
  have hT := probPositiveChange_zero_or_one (p.pos i) (p.pos j) μ
  have hT' : 0 ≤ probPositiveChange (p.pos i) (p.pos j) μ ∧
      probPositiveChange (p.pos i) (p.pos j) μ ≤ 1 := by
    rcases hT with h | h <;> rw [h] <;> norm_num
  have hu := robust_utilities_bounds (normDistRobust (p.pos i) (p.pos j) span) r
    (p.pos i) (p.pos j) μ span
  exact expectedUtility_bounds hsj.1 hsj.2 hP.1 hP.2 hQ.1 hQ.2 hT'.1 hT'.2
    hu.1 hu.2.1 hu.2.2.1 hu.2.2.2.1 hu.2.2.2.2

/-! ## X7. Boundary cases: explicit guards and stronger results -/

/-- X7: the empty profile, with no players. -/
def emptyProfile : Profile 0 where
  pos := Fin.elim0
  cap := Fin.elim0
  sal := Fin.elim0
  cap_nonneg := fun i => i.elim0
  sal_nonneg := fun i => i.elim0
  sal_le_one := fun i => i.elim0

/-- X7: the absolute-support sum of the empty profile is 0. -/
theorem absSupportSum_emptyProfile (i j : Fin 0) : absSupportSum emptyProfile i j = 0 := by
  unfold absSupportSum
  simp

/-- X7: on the empty profile the refined success probability is 0 in both directions. -/
theorem probSuccess_emptyProfile (i j : Fin 0) : probSuccess emptyProfile i j = 0 := by
  unfold probSuccess
  simp

/-- X7: on the empty profile the robust success probability is 1/2 in both directions. -/
theorem probSuccessRobust_emptyProfile (i j : Fin 0) :
    probSuccessRobust emptyProfile i j = 1 / ((2 : ℕ) : ℝ) :=
  probSuccessRobust_zero_denom _ _ _ (absSupportSum_emptyProfile i j)

/-- X7: for distinct players at the same position, the robust probability is 1/2. -/
theorem probSuccessRobust_of_pos_eq {n : ℕ} (p : Profile n) (i j : Fin n)
    (h : p.pos i = p.pos j) :
    probSuccessRobust p i j = 1 / ((2 : ℕ) : ℝ) :=
  probSuccessRobust_zero_denom p i j (absSupportSum_eq_zero_of_pos_eq p i j h)

/-- X7: when all voting weights are zero, the robust probability is 1/2. -/
theorem probSuccessRobust_of_weights_zero {n : ℕ} (p : Profile n) (i j : Fin n)
    (h : ∀ k, p.weight k = 0) :
    probSuccessRobust p i j = 1 / ((2 : ℕ) : ℝ) :=
  probSuccessRobust_zero_denom p i j (absSupportSum_eq_zero_of_weights_zero p i j h)

/-- X7, stronger: when all voting weights are zero, all players have the same weighted L¹ cost. -/
theorem weightedL1_eq_of_weights_zero {n : ℕ} (p : Profile n) (h : ∀ k, p.weight k = 0)
    (y z : ℝ) : weightedL1 p y = weightedL1 p z := by
  unfold weightedL1
  simp [h]

/-- X7: when all voting weights are zero, every position is a weighted median. -/
theorem isWeightedMedian_of_weights_zero {n : ℕ} (p : Profile n) (h : ∀ k, p.weight k = 0)
    (μ : ℝ) : IsWeightedMedian p μ := by
  unfold IsWeightedMedian
  simp [h, Profile.totalWeight]

/-- X7: when all voting weights are zero, the unnormalized vote is 0 for every pair of positions. -/
theorem unnormPairwiseVote_of_weights_zero {n : ℕ} (p : Profile n) (h : ∀ k, p.weight k = 0)
    (y z : ℝ) : unnormPairwiseVote p y z = 0 := by
  unfold unnormPairwiseVote
  simp [h]

/-- X7, stronger: when all voting weights are zero, the robust total support of every player is 0, for every span. -/
theorem totalSupportRobust_of_weights_zero {n : ℕ} (p : Profile n) (h : ∀ k, p.weight k = 0)
    (span : ℝ) (j : Fin n) : totalSupportRobust p span j = 0 := by
  unfold totalSupportRobust pairwiseVoteRobust
  simp [unnormPairwiseVote_of_weights_zero p h]

/-- X7: when no third party remains (at most two players), the robust status-quo probability is 1. -/
theorem probStatusQuoRobust_no_third_party {n : ℕ} (S P : Fin n → ℝ) (i j : Fin n)
    (h : Finset.univ.filter (fun k => k ≠ i ∧ k ≠ j) = ∅) :
    probStatusQuoRobust S P i j = 1 := by
  unfold probStatusQuoRobust
  rw [h, Finset.prod_empty]

/-- X7, stronger: the robust risk score lies in [-1, 1] unconditionally, and equals 0 (risk neutral) when S_max ≤ S_min. -/
theorem riskScoreRobust_of_degenerate {Sact Smax Smin : ℝ} (h : Smax ≤ Smin) :
    riskScoreRobust Sact Smax Smin = 0 := by
  unfold riskScoreRobust
  rw [ite_eq_left h]

/-- X7: the robust perceived expected utility (Eq. 3) from robust pieces, with the utilities evaluated at the robust risk factor of the perceived score. -/
noncomputable def perceivedExpectedUtilityRobust {n : ℕ} (p : Profile n) (span : ℝ)
    (S Pext : Fin n → ℝ) (i j : Fin n) (μ Rji : ℝ) : ℝ :=
  let d := normDistRobust (p.pos i) (p.pos j) span
  let r := riskFactorRobust Rji
  expectedUtility (clampSalience (p.sal j)) (probSuccessRobust p i j)
    (probStatusQuoRobust S Pext i j) (probPositiveChange (p.pos i) (p.pos j) μ)
    (utilSuccessRobust d r) (utilFailRobust d r) (utilStatusQuoRobust r)
    (utilBetterRobust (p.pos i) (p.pos j) μ span r)
    (utilWorseRobust (p.pos i) (p.pos j) μ span r)

/-- X7 (c): the robust perceived expected utility lies in [-4, 4] with no hypotheses. -/
theorem perceivedExpectedUtilityRobust_bounds {n : ℕ} (p : Profile n) (span : ℝ)
    (S Pext : Fin n → ℝ) (i j : Fin n) (μ Rji : ℝ) :
    -((4 : ℕ) : ℝ) ≤ perceivedExpectedUtilityRobust p span S Pext i j μ Rji ∧
      perceivedExpectedUtilityRobust p span S Pext i j μ Rji ≤ ((4 : ℕ) : ℝ) :=
  robustPipelineEU_bounds p span S Pext i j μ (riskFactorRobust Rji)

end Bargaining
\end{lstlisting}

\clearpage
\section{Library Root}\label{library-root}

The root import barrel Bargaining.lean re-exports the seven modules of the library.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section6-d4802f33a2.png}
\caption{Declaration dependency graph for Library Root}
\end{figure}

\subsection{Library root}\label{library-root-1}

Root import barrel re-exporting all seven modules of the Preana library (Basic, Probabilities, ExpectedUtility, RiskLearning, CaseStudies, Extensions, and Decisions).

This file introduces no additional mathematical declarations (it is the root import barrel re-exporting all seven library modules).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/rahimi-eftekhari-2014/blob/main/Bargaining.lean}{Bargaining.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Bargaining.Basic
public import Bargaining.Probabilities
public import Bargaining.ExpectedUtility
public import Bargaining.RiskLearning
public import Bargaining.CaseStudies
public import Bargaining.Extensions
public import Bargaining.Decisions

@[expose] public section
\end{lstlisting}

\clearpage
\section{References}\label{references}

\nocite{*}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}